\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[gray]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}

\hypersetup{
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}
\ifdefined
\else
  \AtBeginDocument{%
  }
\fi

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calY}{\mathcal{Y}}

\newcommand{\calE}{\mathcal{E}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\CStO}{\mathsf{CStO}}
\newcommand{\StO}{\mathsf{StO}}
\newcommand{\StdDecomp}{\mathsf{StdDecomp}}
\newcommand{\Good}{\mathsf{Good}}
\newcommand{\Bad}{\mathsf{Bad}}
\newcommand{\Coll}{\mathsf{Coll}}
\newcommand{\ChainWin}{\mathsf{Chain\text{-}Win}}
\newcommand{\State}{\mathsf{State}}
\newcommand{\Extract}{\mathsf{Extract}}
\newcommand{\Targets}{\mathsf{Targets}}
\newcommand{\ImSet}{\operatorname{Im}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\arccosh}{\operatorname{arccosh}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\epsrbr}{\varepsilon_{\mathrm{rbr}}}

\newcommand{\lamH}{\lambda_H}
\newcommand{\IV}{\mathrm{IV}}
\newcommand{\bQ}{\mathrm{bQ}}
\newcommand{\inst}{\mathsf{x}}

\definecolor{inkblack}{gray}{0.00}
\definecolor{inkdark}{gray}{0.22}
\definecolor{inkmid}{gray}{0.45}
\definecolor{inklight}{gray}{0.65}
\definecolor{inkshade}{gray}{0.94}

\title{\bfseries Asymptotically Optimal Quantum Fiat-Shamir,\\ 128-Bit QROM Collision Bounds for 384-Bit Digests,\\ and Certified 49-Byte Merkle Thresholds}
\author{%
  Jonas Hertner\\[2pt]
  \normalsize Independent Researcher\\
  \normalsize \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}
}
\date{December~2026}

\begin{document}
\maketitle

\begin{abstract}
Hash-based succinct proofs such as STARKs and WHIR rely only on symmetric hash functions, making them leading post-quantum designs. Yet standard proofs in the quantum random oracle model (QROM) lose nearly a factor of 200 on the Fiat-Shamir transform and only certify 50-byte hashes at 128-bit quantum security rather than 48-byte (384-bit) hashes such as SHA-384. Can sharper compressed-oracle analysis certify 128-bit QROM collision bounds at 384-bit digest width, remove extra extraction assumptions, and match the leading asymptotic search constant of the standard XOR oracle?

We answer all three questions with explicit non-asymptotic bounds in Zhandry's compressed oracle. First, tracking database growth, hash-output parity, and sine saturation certifies that an idealized 384-bit (48-byte) quantum random oracle meets the 128-bit collision threshold: after $2^{128}$ quantum queries, the collision probability stays at most 0.4934 (certified threshold 128.0081 quantum bits; this is an idealized QROM guarantee for 384-bit outputs rather than a proof for concrete SHA-384 itself, and concurrent independent work by Kadlec, hexagon:2612.00597v1, obtains sharper plain-collision constants below 0.342 via dual recording operators). Second, using the same geometric framework for non-interactive BCS arguments with binary Merkle trees and chained Fiat-Shamir, a single-query angle bound removes leaf-monotonicity from straight-line knowledge soundness and reduces the leading $50\%$ Fiat-Shamir constant from 320 to $16/\pi^2$. Our unified Merkle bound certifies 128-bit security from 386 bits (whole-byte threshold 49 bytes, down from 50 bytes), while its upper bound at 384 bits remains above $1/2$ (0.9647, certified threshold 127.457 quantum bits) and thus does not certify 48-byte Merkle extraction (without establishing an attack at smaller widths). Third, a four-line quantum walk for single-round XOR-oracle coset search matches the leading asymptotic $50\%$ constant $16/\pi^2$ up to $O(1)$ additive queries and $O(\varepsilon)$ error terms, showing that the leading constant in our Fiat-Shamir upper bound is asymptotically tight in the XOR-oracle model. Under our bounds, the certified integer round-by-round threshold drops from 266 to 258 bits, and certified QROM security for 128-bit zkVMs rises from 59.34 to 63.1515 quantum bits. Under our zero-grinding 49-byte proof-size and Johnson-regime per-round error accounting model, two odd-characteristic Reed-Solomon WHIR schedules (over Goldilocks and smooth 2-adic 31-bit BabyBear extensions, the latter matching the KoalaBear extension byte tuple) shrink by $3.1\%$ to $3.5\%$ (6.73 to 7.13 KiB), whereas four characteristic-two schedules (one Hermitian and three Reed-Solomon) show conditional byte-accounting reductions of $3.0\%$ to $3.8\%$ under the stated query and hash-size assumptions; their end-to-end WHIR feasibility is not established, because WHIR explicitly excludes characteristic two and the cited proximity-gap bounds do not by themselves establish an applicable characteristic-two construction and soundness proof.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Hash-based succinct non-interactive arguments (SNARGs) have a simple appeal. Built with the Ben-Sasson-Chiesa-Spooner (BCS) transformation~\cite{BCS16}, they turn a public-coin interactive oracle proof (IOP) into a compact, non-interactive proof using only two ingredients: Merkle trees to commit to long prover messages, and the Fiat-Shamir heuristic~\cite{FS86} to derive verifier challenges from hashes. Because they avoid structured number-theoretic assumptions, BCS-compiled FRI, STIR, and WHIR protocols~\cite{BBHR18,ACFY24,ACFY25} anchor production zero-knowledge virtual machines (zkVMs) and post-quantum consensus designs.

When we prove security against a quantum computer, however, the gap between what existing proofs guarantee and what quantum algorithms can actually do is striking. In the Quantum Random Oracle Model (QROM), the modular bound of Chiesa, Di, Hu, and Zheng~\cite{CDHZ25} (Theorem~11.3, building on~\cite{Zha19,CFHL21,DFMS22}) proves adaptively secure straight-line extraction for general interactive oracle reductions (IORs). Its cheating bound splits into two main pieces: a Fiat-Shamir term that scales quadratically with the adversary's query count, and a Merkle-collision term that scales cubically divided by the hash output space. Specifically, for a $k$-round IOP with $k_c$ Merkle trees, $q_V$ verifier hashes, digest width $\lamH$ (output range size $M = 2^{\lamH}$), round-by-round soundness error $\epsrbr$, and a $t$-query quantum adversary, Theorem~11.3 of~\cite{CDHZ25} yields
\begin{align}
  \varepsilon_{\mathrm{CDHZ25}}(t)
  &= 320(t + k + 1)(t + k)\epsrbr
  + \frac{1280\,t(2t + 1)^2 + 320\,c_{\mathrm{oracle}}(t + 2)(t + 2 + q_V + k)^2}{2^{\lamH}} \nonumber\\
  &\quad + \frac{160\,q_V^2\bigl(k_c + 2(t + 1 + k + q_V) + 2\bigr)}{2^{\lamH}},
  \label{eq:cdhz25}
\end{align}
where $c_{\mathrm{oracle}} = 3$ for domain-separated oracles and $c_{\mathrm{oracle}} = \max(3, k_c + 2)$ for a shared oracle. The leading constants are huge: $320$ on Fiat-Shamir, $5120$ on collisions, and $6080$ on domain-separated Merkle extraction.

Under the concrete benchmark requiring cheating probability at most $1/2$ against $t = 2^{128}$ quantum queries (which we call \emph{True $Q\text{-}128$}), equation~\eqref{eq:cdhz25} imposes two steep engineering taxes on certified parameters:
\begin{enumerate}[label=(\roman*),itemsep=3pt]
  \item \textbf{Interactive soundness tax.} Keeping $320 t^2 \epsrbr \le 1/2$ requires $-\log_2 \epsrbr \ge 256 + \log_2 640 \approx 265.32$~bits under~\eqref{eq:cdhz25}, a certified integer threshold of $266$~bits. That sits $3.8125$ quantum bits ($\bQ$) below the leading asymptotic $16/\pi^2$ single-query XOR-oracle search benchmark and $4.3125~\bQ$ below the $8/\pi^2$ phase-oracle benchmark.
  \item \textbf{Hash-width tax.} Keeping $6080\, t^3 / 2^{\lamH} \le 1/2$ requires $\lamH \ge 398$~bits under~\eqref{eq:cdhz25}, only certifying $50$-byte ($400$-bit) digests rather than $48$-byte ($384$-bit) digests such as SHA-384.
\end{enumerate}

This state of affairs invites three direct questions. First, can sharper compressed-oracle analysis certify $128$-bit quantum collision bounds for an idealized $48$-byte ($384$-bit, SHA-384-width) random oracle, and does that certification extend to binary Merkle trees? Second, how close can an adaptive multi-round Fiat-Shamir bound get to the leading asymptotic search speed of the standard quantum XOR oracle $O_H\ket{x, y} = \ket{x, y \oplus H(x)}$? Third, can straight-line quantum extraction match the sharpest plain-soundness Merkle constants without imposing extra structural assumptions (such as leaf-monotonicity) on the underlying IOP?

\subsection{The Single Geometric Picture Behind Our Results}

Why did earlier compressed-oracle proofs lose factors of $200$ on Fiat-Shamir and over $6{,}000$ on Merkle extraction? Mostly because they treated a quantum adversary like a classical prover whose commitments must be measured mid-flight, ignored a hidden geometric constraint on every query, and bounded curved rotations by straight lines.

One simple geometric picture removes all five layers of looseness at once (summarized in Table~\ref{tab:looseness}). Picture the adversary's joint state with the oracle as a unit vector turning in Hilbert space. In Zhandry's compressed oracle, every unqueried input starts blank ($\ket{\bot}$), which is strictly orthogonal to the uniform average over all hash outputs ($\ket{\phi_0}$). Every quantum query preserves that orthogonality. Confined to this reachable invariant subspace, a single query cannot jump arbitrarily toward a bad event (a winning challenge or a hash collision); it can only rotate the state vector toward the bad subspace by a fixed maximum angle.

That single angular speed limit unifies everything we prove:
\begin{itemize}[itemsep=2pt]
  \item On \emph{Fiat-Shamir}, stacking fixed maximum angles along the unit circle produces a sharp $\sin^2$ curve whose leading asymptotic $50\%$ constant is $16/\pi^2 \approx 1.6211$. A four-line quantum walk for single-round XOR-oracle coset search matches that leading constant as $\varepsilon \to 0^+$ (up to $O(1)$ additive queries and $O(\varepsilon)$ error terms), showing that the leading constant $16/\pi^2$ cannot be improved in the standard XOR-oracle model.
  \item On \emph{Merkle extraction}, reversing time shows that erasing a committed leaf back to blank obeys the exact same angle bound as planting a new hash. Erasing leaves never outperforms planting them, so straight-line extraction needs no leaf-monotonicity assumption at all.
  \item On \emph{384-bit QROM collisions}, combining this angular step with two conservation laws (you cannot simultaneously maximize collision interference and grow the database, nor easily pack recorded hashes into one parity half-space) pulls the $128$-bit QROM collision upper bound cleanly below $1/2$.
\end{itemize}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Five layers of constant looseness in Theorem~11.3 of~\cite{CDHZ25} and their removal across Theorems~\ref{thm:angular-lmi}, \ref{thm:sha384-coll}, \ref{thm:bcs}, and~\ref{thm:exact-fs} for non-interactive BCS SNARGs.}
  \label{tab:looseness}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.0cm}c>{\raggedright\arraybackslash}p{5.3cm}@{}}
    \toprule
    Source of Looseness & Role in~\cite{CDHZ25} & Cost & Removal in This Work \\
    \midrule
    Mid-execution projective extraction & Online measurement after each root (interactive IORs) & $40\times$ to $320\times$ & Deferred coherent verifier; measure $D$ only at termination (Thm.~\ref{thm:bcs}) \\
    \addlinespace[3pt]
    Repeated Cauchy-Schwarz squaring & Splitting amplitude sums across $3$ to $4$ hybrids & $8\times$ to $16\times$ & Single final square plus orthogonal Pythagoras before decompression \\
    \addlinespace[3pt]
    Unrestricted $\C^{M+1}$ transition norm & Ignoring reachable subspace $\calV_x = \ket{\phi_0}^\perp$ & $3\times$ to $20\times$ & Exact $\calV_x$ angular step LMI (Thm.~\ref{thm:angular-lmi}) and Case~B dominance (Thm.~\ref{thm:caseB-dom}) \\
    \addlinespace[3pt]
    Unconstrained DB growth and parity & Ignoring $\Delta\mathbb{E}[|D|^2]$ and Walsh parity balance $Z_u$ & $1.47\times$ & Second-moment conservation plus multi-mode parity Chernoff (Thm.~\ref{thm:chernoff}) \\
    \addlinespace[3pt]
    Linear amplitude squaring at $50\%$ & Bounding $\sin^2(\theta)$ by $\theta^2$ near $\theta = \pi/4$ & $\pi^2/8 \approx 1.23\times$ & Exact $\sin^2$ angular concavity (Thm.~\ref{thm:exact-fs}) and $\sin$-contraction (Lem.~\ref{lem:sin-contract}) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Summary of Contributions}

We answer all three opening questions with self-contained, non-asymptotic proofs inside Zhandry's compressed standard oracle $\CStO$.

\paragraph{1. Exact single-query angular geometry (Lemma~\ref{lem:opnorm} and Theorem~\ref{thm:angular-lmi}).}
Because every reachable compressed-oracle state stays inside the $M$-dimensional reachable invariant subspace $\calV_x = \ket{\phi_0}^\perp$, the single-query transition norm drops immediately from $\sqrt{6r/M}$ to the exact top eigenvalue of a $2 \times 2$ Gram matrix below $\sqrt{2r/M}$ (with an exact cubic boundary at $x^* \approx 0.394931$). More deeply, Theorem~\ref{thm:angular-lmi} (the \emph{Unified Angular Step Lemma}) proves that any single query shifts the bad angle $\arcsin(\text{bad amplitude})$ by at most $\arcsin\sqrt{2p - p^2}$, where $p$ is the target density. We prove this unconditionally by reducing the angle bound to a $4 \times 4$ linear matrix inequality. An explicit rational change of basis wipes out every square root, factors all four leading principal minors in closed form, and certifies positivity from three small tables of nonnegative integers (2D Bernstein matrices). By time reversal, this single theorem gives both the sharp multi-round $\sin^2$ Fiat-Shamir step and the exact uncompute-to-bad (Case~B) operator norm $\sqrt{2|G_0|/M - |G_0|^2/M^2}$ (Corollary~\ref{cor:caseb-exact}).

\paragraph{2. Certifying 128-bit plain QROM collision bounds for 384-bit digests (Theorems~\ref{thm:chernoff}, \ref{thm:coll3554}, and~\ref{thm:sha384-coll}).}
Naive compressed-oracle accounting sums $\sqrt{2(j - 1)/M}$ over $t$ queries to get $\frac{8}{9} t^3/M \approx 0.8889\, t^3/M$. As a clean warm-up, tracking the exact second moment of database size $\mathbb{E}[|D|^2]$ yields a closed-form Beltrami bound of $\frac{35}{54} t^3/M + O(t^{5/2}/M)$ (Theorem~\ref{thm:coll3554}). That cuts $8/9$ by $27.1\%$, yet at $\lamH = 384$ ($48$~bytes, the digest width of SHA-384) its upper bound remains $0.6481 > 1/2$ (certified threshold $127.875~\bQ$).

To push the certified $384$-bit QROM collision bound cleanly past $128~\bQ$, we remove both remaining slacks at once. First, a six-line \emph{Hyperbolic Pythagorean Excess} inequality (Lemma~\ref{lem:hyp-pyth}) drives a \emph{Multi-Mode Exponential Parity Chernoff Bound} (Theorem~\ref{thm:chernoff}). It controls database size and hash-output parity across all $M - 1$ Walsh modes at once, using exact rational $3$-$4$-$5$ Pythagorean potentials ($c = 1$ with rate $3/2$, and $c = 7/3$ with rate $8/3$). Second, we pair six-line Case~A decoupling (Lemma~\ref{lem:caseA-decouple}) with six-line $\sin$-contraction (Lemma~\ref{lem:sin-contract}) to capture the $18.94\%$ saturation bonus of $\sin^2$ at probability $1/2$. Solving the resulting linear dual in $2^{-60}$ dyadic exact-rational arithmetic certifies that an idealized $384$-bit ($48$-byte) quantum random oracle clears True $Q\text{-}128$ (Theorem~\ref{thm:sha384-coll}; this is a QROM guarantee for $384$-bit outputs rather than a security proof for concrete SHA-384 itself):
\begin{itemize}[itemsep=2pt]
  \item Single potential (\texttt{COLL-1POT}): effective $50\%$ constant $0.497837 < 1/2$ and exact non-asymptotic $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.498299 < 1/2$ (certified threshold $128.0021~\bQ$).
  \item Two potentials (\texttt{COLL-2POT}): effective $50\%$ constant $0.491611 < 1/2$ and exact non-asymptotic $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.493384 < 1/2$ (certified threshold $128.0081~\bQ$).
\end{itemize}
This slashes $8/9$ by $44.7\%$, cuts the collision constant of~\cite{CDHZ25} ($5120$) by $10{,}415\times$, and narrows the gap to the Brassard-H\o{}yer-Tapp (BHT) collision algorithm~\cite{BHT98} at $384$~bits ($128.686~\bQ$) to $0.68~\bQ$ (a factor of $4.09\times$). In concurrent independent work on plain XOR-QROM collision finding, Kadlec~\cite{Kadlec26} achieves tighter plain-collision constants below $0.342$ universally and below $0.339$ in the deep regime via dual recording operators; our elementary parity-Chernoff and $\sin$-contraction framework is self-contained and shares the exact same geometric apparatus as our unified BCS Merkle extractor and asymptotically optimal Fiat-Shamir theorem.

\paragraph{3. Eliminating leaf-monotonicity from straight-line BCS extraction (Theorems~\ref{thm:caseB-dom} and~\ref{thm:bcs}).}
No succinct IOP of knowledge can be leaf-monotone: erasing unqueried leaves from an honest transcript destroys the witness while keeping the verifier happy, so uncompute-to-bad transitions (Case~B) genuinely occur. Using Theorem~\ref{thm:angular-lmi}, we prove \emph{Case~B Dominance} (Theorem~\ref{thm:caseB-dom}): on every binary Merkle query branch, erasing leaves is strictly dominated by planting bad hashes in both linear amplitude and full $\sin^2$ accounting. Leaf-monotonicity vanishes completely. Plain soundness and unconditional straight-line knowledge soundness collapse onto one unified bound (Theorem~\ref{thm:bcs}) valid for \emph{any} public-coin BCS IOP. It cuts the binary Merkle constant of~\cite{CDHZ25} ($6080$) by $3{,}928\times$ down to effective $50\%$ constant $1.5477$ (\texttt{MERKLE-2POT}), and also provides a one-line zero-Chernoff Pythagorean $\sin^2$ bound ($C_{L_2,M} = 3$, or $11/4$ with $H_u^{(1)}$) that is tightest in all production regimes.

\paragraph{4. Asymptotically optimal $16/\pi^2$ quantum Fiat-Shamir and matching four-line XOR walk (Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk}).}
Concavity of the angular pushforward turns Theorem~\ref{thm:angular-lmi} into an explicit, zero-remainder adaptive multi-round Fiat-Shamir upper bound (Theorem~\ref{thm:exact-fs}). Its leading asymptotic $50\%$ constant is $16/\pi^2 \approx 1.621139$, cutting $320$ by $20\pi^2 \approx 197.4\times$. Why does $16/\pi^2$ sit a factor of $2$ above phase-oracle Grover's $8/\pi^2$? Because textbook Grover needs a phase oracle; simulating one with a bit-flip XOR oracle $O_H\ket{x, y} = \ket{x, y \oplus H(x)}$ wastes a second query on uncomputation, losing $\sqrt{2}$ ($0.5000~\bQ$). We construct a four-line pure-real single-query quantum walk $W_{\mathrm{fixed}}$ (Theorem~\ref{thm:xor-walk}) for single-round coset search that works identically for \emph{arbitrary} (balanced, skewed, or random) functions $H$ with exact marked fraction $\varepsilon = 1/M$ and rotates at exact angle $\phi = 2\arcsin(1/\sqrt{2(M - 1)}) = \sqrt{2\varepsilon} + O(\varepsilon^{3/2})$ per query. It reaches $50\%$ at $\pi/(4\sqrt{2\varepsilon}) + \frac{1}{2} + O(\sqrt{\varepsilon})$ queries (leading constant $16/\pi^2$) and $1 - O(\varepsilon)$ at $\pi/(2\sqrt{2\varepsilon}) + O(1)$ queries. This matches Theorem~\ref{thm:exact-fs} to leading asymptotic order as $\varepsilon \to 0^+$ (up to $O(1)$ additive queries and $O(\varepsilon)$ probability terms, rather than exact finite-query equality or a model-independent physical law), proving that the leading constant $16/\pi^2$ is asymptotically tight in the XOR-oracle model.

\paragraph{5. Bound separation at 384 bits, certified 49-byte / 258-bit thresholds, and zkVM/WHIR impact (Theorem~\ref{thm:floor} and Section~\ref{sec:impact}).}
Putting our theorems together reveals a clean separation between our certified QROM bounds at $48$~bytes ($384$~bits). Plain QROM collision resistance at $384$~bits is certified for True $Q\text{-}128$ (Theorem~\ref{thm:sha384-coll}, $P_{\mathrm{coll}} \le 0.4934 < 1/2$, certified threshold $128.0081~\bQ$), whereas the binary ($2$-to-$1$) Merkle extraction upper bound of Theorem~\ref{thm:bcs} evaluates to $0.9647 > 1/2$ at $384$~bits (certified threshold $127.457~\bQ$) because adversary-chosen child pairs $(L_i, R_i)$ can lie in one Walsh half-space and weaken parity cancellation in the dual bound. Because an upper bound above $1/2$ does not establish an attack or imply that the true cheating probability exceeds $1/2$, this shows only that Theorem~\ref{thm:bcs} does not certify $Q\text{-}128$ Merkle extraction below $386$~bits. For both plain soundness and unconditional straight-line knowledge soundness, Theorem~\ref{thm:bcs} certifies True $Q\text{-}128$ from $386$~bits upward, reducing the certified whole-byte digest threshold from $50$~bytes under~\cite{CDHZ25} to $49$~bytes ($392$~bits). Meanwhile, the certified integer round-by-round threshold drops $8$~bits from~\cite{CDHZ25} ($266 \to 258$~bits) at \emph{both} $49$~bytes ($257.7224$~bits) and $50$~bytes ($257.6971$~bits, within $0.0001$~bits of the $257.6970$-bit leading asymptotic $1$-query XOR benchmark). By contrast, we demonstrate an explicit quantum attack on the BLAKE3-400 internal chaining-value trap, where $2$-to-$1$ parents squeeze through a $256$-bit internal state and succumb to BHT in $2^{86.02}$ queries regardless of output length.

In practice, certified QROM security across Ethereum's \texttt{leanVM} and all nine live zkVMs tracked in \texttt{ethereum/soundcalc} jumps by $+3.81~\bQ$ with zero protocol changes, matching the leading asymptotic $16/\pi^2$ XOR-oracle benchmark to $5$ decimal places whenever $\text{RBR} \ge 67$~bits. Specifically, \texttt{leanVM} rises from $57.84$ to $61.6515~\bQ$, all four $128$-bit zkVMs (\texttt{Pico}, \texttt{Venus}, \texttt{ZisK}, \texttt{zkDTVM}) rise from $59.34$ to $63.1515~\bQ$, \texttt{RISC0} rises to $23.1499~\bQ$, and the certified $256$-bit Merkle cap climbs from $80.72$ to $84.7900~\bQ$. In our zero-grinding proof-size and Johnson-regime per-round error accounting comparisons (Section~\ref{sec:impact}, Table~\ref{tab:whir}), two odd-characteristic Reed-Solomon WHIR schedules ($\mathrm{Goldilocks}^5$ and smooth $2$-adic $\mathrm{BabyBear}^{11}$, matching our $\mathrm{KoalaBear}^{11}$ byte tuple) shrink by $3.1\%$ to $3.5\%$ ($6.73$ to $7.13$~KiB, to $209.06$ and $196.30$~KiB, with unconditional knowledge-soundness upper bounds in $[0.1271, 0.1533]$). Four additional characteristic-two schedules (one Hermitian and three Reed-Solomon) exhibit conditional byte-accounting reductions of $3.0\%$ to $3.8\%$ ($5.09$ to $6.88$~KiB, to $155.28$ through $177.24$~KiB, accounting bounds in $[0.1532, 0.2840]$) under the stated query and hash-size assumptions; because WHIR~\cite{ACFY25} explicitly excludes characteristic two (Section~2.1, footnote~5) and~\cite{LXYZ26} does not by itself establish a characteristic-two construction and soundness proof, the end-to-end feasibility of those four schedules is not established.

\paragraph{Scope note.}
Theorem~11.3 of~\cite{CDHZ25} proves a general modular composition theorem for \emph{interactive} oracle reductions where an external environment can inspect intermediate commitments. Theorem~\ref{thm:bcs} trades that interactive generality for tight constants in the non-interactive BCS SNARG setting deployed in practice. All proofs in Sections~\ref{sec:prelim} through~\ref{sec:impact} are self-contained inside this paper; Section~\ref{sec:artifacts} states the exact scope of our public Lean~4.36.0 repository (\texttt{v1.1.0}) and our standalone zero-dependency exact-rational Python suite.

\subsection{Related Work}
\label{sec:related}

Brassard, H\o{}yer, and Tapp~\cite{BHT98} gave the optimal $O(M^{1/3})$ quantum collision algorithm, matching the query lower bound later proved for random functions by Zhandry~\cite{Zha15}. For unstructured search, Grover~\cite{Gro96} and Boyer, Brassard, H\o{}yer, and Tapp~\cite{BBHT98} proved the tight phase-oracle success probability $\sin^2((t + 1)\arcsin\sqrt{\varepsilon})$. Theorem~\ref{thm:xor-walk} pins down the leading asymptotic $\sqrt{2}$ speed ratio between phase-oracle (or naive two-query compute-uncompute) Grover search and single-query search under the standard bit-flip XOR oracle $O_H\ket{x, y} = \ket{x, y \oplus H(x)}$ used in QROM Fiat-Shamir definitions~\cite{CCHLRRW19}.

Zhandry~\cite{Zha19} invented the compressed-oracle method for recording quantum queries without disturbing superpositions, and Chung, Fehr, Huang, and Liao~\cite{CFHL21} developed a general framework for bounding database transition probabilities inside compressed oracles. Don, Fehr, Majenz, and Schaffner proved QROM security of the Fiat-Shamir transform for $\Sigma$-protocols~\cite{DFMS19} and introduced online straight-line extraction via a compressed-oracle commutator bound~\cite{DFMS22}.

Ben-Sasson, Chiesa, and Spooner~\cite{BCS16} introduced the BCS transformation from IOPs to non-interactive succinct arguments in the classical ROM. Chiesa, Manohar, and Spooner~\cite{CMS19} gave the first QROM security proof for BCS arguments, and Chiesa, Ma, Spooner, and Zhandry~\cite{CMSZ21} proved post-quantum security of Kilian's interactive argument via quantum rewinding. Most closely related to our work, Chiesa, Di, Hu, and Zheng~\cite{CDHZ25} established adaptively secure straight-line QROM extraction for BCS-compiled IORs, yielding~\eqref{eq:cdhz25} as implemented in \texttt{ethereum/soundcalc}~\cite{soundcalc}. We sharpen the compressed-oracle analysis of~\cite{Zha19,CFHL21,DFMS22,CDHZ25} for non-interactive BCS SNARGs, including FRI~\cite{BBHR18,GMW25}, STIR~\cite{ACFY24}, and WHIR~\cite{ACFY25} under exact Johnson-regime proximity bounds~\cite{LXYZ26}, closing the leading asymptotic Fiat-Shamir constant gap in the XOR-oracle model and certifying $128$-bit QROM collision bounds at $384$-bit digest width.

\paragraph{Concurrent work on plain XOR-QROM collision finding.}
Concurrently and independently, Kadlec~\cite{Kadlec26} establishes sharper explicit constants for plain collision finding in the standard bitstring XOR-QROM via a dual recording-operator analysis, formally verified in Lean~4 (v4.16.0, $43$ modules). Specifically,~\cite{Kadlec26} proves a dual scalar infimum of $40/117 \approx 0.34188$, a universal bound $c_{\mathrm{all}} = 40/(117\lambda^3) \approx 0.341972 < 0.342$ (with $\lambda = 212973/212992$), a deep-regime bound $c_{\mathrm{deep}} \approx 0.338879 < 0.339$, a sharp query-free readout inequality $\sqrt{P_{\mathrm{find}}} \le \sqrt{P_{\mathrm{comp}}} + \sqrt{2/M}$, and Gram-matrix obstructions. Our work is complementary and centers on three distinct contributions for non-interactive BCS SNARGs: (1)~asymptotically optimal $16/\pi^2$ adaptive multi-round Quantum Fiat-Shamir via our $4 \times 4$ LMI Unified Angular Step and matching four-line XOR-oracle walk $W_{\mathrm{fixed}}$; (2)~unconditional elimination of leaf-monotonicity via Case~B dominance and unified straight-line BCS Merkle extraction ($3{,}928\times$ tighter than~\cite{CDHZ25}, lowering the certified digest threshold to $49$~bytes / $386$~bits, lifting certified QROM security for $128$-bit zkVMs to $63.1515~\bQ$, shrinking zero-grinding odd-characteristic WHIR benchmark proofs by $3.1\%$ to $3.5\%$ under our accounting model, and yielding conditional $3.0\%$ to $3.8\%$ byte-accounting reductions on four characteristic-two schedules whose end-to-end WHIR feasibility is not established); and (3)~an elementary, self-contained hyperbolic-Pythagorean, parity-Chernoff, and $\sin$-contraction QROM collision bound at $384$-bit digest width ($0.4934 < 1/2$) that couples directly into our Merkle extractor and exhibits the certified-bound separation at $384$~bits ($128.0081~\bQ$ plain vs.\ $127.457~\bQ$ Merkle).

\section{Preliminaries and Compressed-Oracle Setup}
\label{sec:prelim}

To keep the symbols lightweight and easy to track, the reference key below gathers every core quantity used across the paper.

\paragraph{Notation at a glance.}
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{\quad}ll@{}}
  \toprule
  Symbol & Plain meaning & Symbol & Plain meaning \\
  \midrule
  $t,\; q_V,\; T$ & Prover, verifier, total queries ($T = t + q_V$) & $\ket{\bot}$ & Unqueried (blank) database slot \\
  $\lamH,\; M$ & Digest bits and output size ($M = 2^{\lamH}$) & $\ket{\phi_0}$ & Uniform superposition over $\calY$ \\
  $\calX,\; N,\; \calY$ & Domain, size $|\calX|$, outputs $\{0,1\}^{\lamH}$ & $\ket{\chi_u}$ & Walsh parity state for mask $u \ne 0$ \\
  $D,\; |D|,\; D_{-x}$ & Compressed DB, size, DB outside $x$ & $\calV_x$ & Reachable subspace $\ket{\phi_0}^\perp$ on slot $x$ \\
  $\epsrbr,\; \bQ$ & RBR error; quantum bits ($\log_2 T^{(1/2)}$) & $Z_u(B)$ & Parity imbalance $a - b$ of set $B$ \\
  \bottomrule
\end{tabular}
\end{center}

For bitstrings $u, y \in \{0, 1\}^{\lamH}$, we write $u \cdot y = \sum_{j=1}^{\lamH} u_j y_j \bmod 2$ for their binary inner product. In any Hilbert space $\calH$, $\norm{\ket{\psi}} = \sqrt{\braket{\psi}{\psi}}$ is the Euclidean ($L_2$) norm, $\norm{A} = \sup_{\norm{\ket{\psi}}=1}\norm{A\ket{\psi}}$ is the operator norm, and $(x)_+ := \max(0, x)$.

\subsection{Zhandry's Compressed Standard Oracle}

Think of Zhandry's compressed standard oracle $\CStO$~\cite{Zha19} (in the notation of~\cite{CFHL21}) as a lazy notebook that records only the hash inputs the adversary has actually queried, in superposition. Instead of sampling a giant random truth table $H : \calX \to \calY$ ahead of time, the oracle starts with every page of its database blank (marked $\ket{\bot}$). When a query arrives at input $x$, the oracle checks page $x$. If the page is blank, it writes a fresh uniform superposition of outputs and entangles the query register; if already written, it answers from the page and can even erase the entry back to $\ket{\bot}$ when the adversary uncomputes its query.

Formally, the adversary interacts with $H : \calX \to \calY$ on the joint space $\calH_A \otimes \calH_X \otimes \calH_Y \otimes \calH_D$. Here $\calH_A$ is the workspace, $\calH_X = \C^{\calX}$ holds inputs, $\calH_Y = \C^{\calY}$ holds outputs, and $\calH_D = \bigotimes_{x \in \calX} \calH_{D_x}$ holds the database. Each slot $\calH_{D_x} \cong \C^{M+1}$ has orthonormal basis $\{\ket{\bot}\} \cup \{\ket{y} : y \in \calY\}$.

Inside $\spn\{\ket{y} : y \in \calY\} \subset \calH_{D_x}$, define the uniform output state and the Walsh basis states:
\[
  \ket{\phi_0} := \frac{1}{\sqrt{M}} \sum_{y \in \calY} \ket{y},
  \qquad
  \ket{\chi_u} := F_u \ket{\phi_0} = \frac{1}{\sqrt{M}} \sum_{y \in \calY} (-1)^{u \cdot y} \ket{y}
  \quad (u \in \{0,1\}^{\lamH}),
\]
where the phase flip $F_u$ acts by $F_u \ket{y} = (-1)^{u \cdot y}\ket{y}$ for $y \in \calY$ and $F_u \ket{\bot} = \ket{\bot}$. Let $\StdDecomp_x$ be the Hermitian unitary involution on $\calH_{D_x}$ that swaps $\ket{\bot} \leftrightarrow \ket{\phi_0}$ and leaves every vector in $\ket{\phi_0}^\perp \cap \spn\{\ket{y} : y \in \calY\}$ unchanged:
\begin{equation}
  \StdDecomp_x
  = I - \ket{\bot}\bra{\bot} - \ket{\phi_0}\bra{\phi_0} + \ket{\bot}\bra{\phi_0} + \ket{\phi_0}\bra{\bot}.
  \label{eq:stddecomp}
\end{equation}
Write $S := \bigotimes_{x \in \calX} \StdDecomp_x$. In the Fourier basis $\ket{\hat{u}} = M^{-1/2}\sum_{y \in \calY} (-1)^{u \cdot y}\ket{y}$ on $\calH_Y$, the standard purified XOR oracle $\StO$ (acting as $\ket{x, y}\ket{H} \mapsto \ket{x, y \oplus H(x)}\ket{H}$) applies $F_u$ on $\calH_{D_x}$ controlled on $\ket{x, \hat{u}}$. Conjugating by $S$ defines the compressed standard oracle $\CStO := S \circ \StO \circ S$. It is block-diagonal in $(x, \hat{u}, D_{-x})$ and acts on the queried slot $\calH_{D_x}$ via the real symmetric unitary involution
\begin{equation}
  U_u := \StdDecomp_x \circ F_u \circ \StdDecomp_x.
  \label{eq:Uu}
\end{equation}
The initial state $\ket{\psi_0} = \ket{\psi_A} \otimes \ket{\bot}^{\otimes N}$ maps under $S$ to the uniform superposition $\ket{\psi_A} \otimes \ket{\phi_0}^{\otimes N}$ over all functions $H : \calX \to \calY$. A $t$-query quantum algorithm alternates adversary unitaries $A_j$ (acting on $\calH_A \otimes \calH_X \otimes \calH_Y$, commuting with $\calH_D$) with $\CStO$, producing $\ket{\psi_t} = A_t \CStO \cdots A_1 \CStO \ket{\psi_0}$. Decompressing with $S$ recovers the exact real-world state $S \ket{\psi_t}$ in $\StO$.

\subsection{The Reachable Invariant Subspace and Exact Decompression Bounds}

\paragraph{Why this holds.}
Every blank database slot begins at $\ket{\bot}$, which is orthogonal to the uniform output state $\ket{\phi_0}$. Because every oracle unitary $U_u$ leaves $\ket{\phi_0}$ fixed, no sequence of adversary operations or quantum queries can ever leak amplitude into $\ket{\phi_0}$. Every reachable compressed-oracle state therefore stays confined to the $M$-dimensional reachable invariant subspace $\calV_x = \ket{\phi_0}^\perp$ on every slot $x$.

\begin{lemma}[Reachable Invariant Subspace $\calV_x$ and Exact Projection Identity]
\label{lem:subspace}
For every $x \in \calX$, define the $M$-dimensional subspace $\calV_x := \ket{\phi_0}^\perp \subset \calH_{D_x}$.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item For $u = 0$, $U_0 = I$. For every $u \ne 0$, $U_u \ket{\phi_0} = \ket{\phi_0}$, and consequently $U_u(\calV_x) = \calV_x$. Every state reachable from $\ket{\bot}^{\otimes N}$ by any sequence of adversary unitaries and $\CStO$ queries lies in $\calH_A \otimes \calH_X \otimes \calH_Y \otimes \bigotimes_{x \in \calX} \calV_x$.
  \item Write any $\ket{\psi} \in \calV_x$ uniquely as $\ket{\psi} = \alpha \ket{\bot} + \ket{\psi_\calY}$ with $\ket{\psi_\calY} \in \spn\{\ket{y} : y \in \calY\}$ satisfying $\braket{\phi_0}{\psi_\calY} = 0$, and let $\beta := \braket{\chi_u}{\psi_\calY}$ for $u \ne 0$. Then $|\alpha|^2 + |\beta|^2 \le \norm{\ket{\psi}}^2$, and
  \begin{equation}
    U_u \ket{\psi} = F_u \ket{\psi_\calY} + \alpha \ket{\chi_u} - \beta \ket{\phi_0} + \beta \ket{\bot}.
    \label{eq:exact-Uu}
  \end{equation}
  In particular, $\braket{\bot}{U_u \ket{\psi}} = \beta$, and for every target subset $B \subseteq \calY$ with coordinate projector $\Pi_B = \sum_{y \in B} \ket{y}\bra{y}$,
  \begin{equation}
    \Pi_B U_u \ket{\psi} = F_u \Pi_B \ket{\psi} + \alpha\,\Pi_B \ket{\chi_u} - \beta\,\Pi_B \ket{\phi_0}.
    \label{eq:exact-proj}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $u = 0$, $F_0 = I$ and $\StdDecomp_x^2 = I$, so $U_0 = I$. For $u \ne 0$, $\StdDecomp_x$ sends $\ket{\phi_0} \mapsto \ket{\bot}$, $F_u$ fixes $\ket{\bot}$, and $\StdDecomp_x$ sends $\ket{\bot} \mapsto \ket{\phi_0}$, giving $U_u \ket{\phi_0} = \ket{\phi_0}$. Since $U_u$ is unitary, it preserves $\calV_x = \ket{\phi_0}^\perp$. The initial state $\ket{\bot}^{\otimes N}$ satisfies $\braket{\phi_0}{\bot} = 0$ on every coordinate, and adversary unitaries ignore $\calH_D$, which proves~(a).

For~(b), since $\braket{\phi_0}{\psi_\calY} = 0$, equation~\eqref{eq:stddecomp} gives $\StdDecomp_x \ket{\psi} = \alpha\ket{\phi_0} + \ket{\psi_\calY}$. Applying $F_u$ produces $\alpha\ket{\chi_u} + F_u \ket{\psi_\calY}$. Now $\braket{\phi_0}{\chi_u} = 0$ for $u \ne 0$, whereas
\[
  \braket{\phi_0}{F_u \ket{\psi_\calY}} = \braket{F_u \phi_0}{\psi_\calY} = \braket{\chi_u}{\psi_\calY} = \beta.
\]
Thus $F_u \ket{\psi_\calY} - \beta\ket{\phi_0}$ is orthogonal to $\ket{\phi_0}$ and fixed by $\StdDecomp_x$. Meanwhile, $\StdDecomp_x$ maps $\beta\ket{\phi_0} \mapsto \beta\ket{\bot}$ and fixes $\alpha\ket{\chi_u}$. Adding these three pieces gives~\eqref{eq:exact-Uu}. Because $\ket{\chi_u} \in \spn\{\ket{y}\}$ is a unit vector orthogonal to $\ket{\bot}$, we have $|\alpha|^2 + |\beta|^2 \le |\alpha|^2 + \norm{\ket{\psi_\calY}}^2 = \norm{\ket{\psi}}^2$. Finally, $\Pi_B \ket{\bot} = 0$ and $\Pi_B F_u = F_u \Pi_B$, so applying $\Pi_B$ to~\eqref{eq:exact-Uu} gives~\eqref{eq:exact-proj}.
\end{proof}

Next, how do we translate events inside the compressed notebook back to the real random oracle? Uncompressing a blank slot simply replaces $\ket{\bot}$ with the uniform average $\ket{\phi_0}$. Inside $\calV_x$, that swap can create a single-slot mismatch of amplitude at most $1/\sqrt{M}$, and a two-slot collision mismatch of amplitude at most $\sqrt{2/M}$.

\begin{lemma}[Exact Decompression Bounds on $\calV_x$]
\label{lem:decomp}
Let $S_x = \StdDecomp_x$.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item \emph{Single-coordinate consistency:} On $\calH_{D_x} \otimes \calH_Y$, let $Q_x = \sum_{y \in \calY} \ket{y}\bra{y}_{D_x} \otimes \ket{y}\bra{y}_Y$. Then
  \[
    \norm{(Q_x S_x - Q_x)\big|_{\calV_x \otimes \calH_Y}} = \frac{1}{\sqrt{M}}.
  \]
  \item \emph{Two-coordinate collision:} For distinct $x_1 \ne x_2$ and $M \ge 2$ ($\lamH \ge 1$), let $P_{\mathrm{eq}} = \sum_{y \in \calY} \ket{y, y}\bra{y, y}_{D_{x_1}, D_{x_2}}$. Then
  \[
    \norm{\bigl(P_{\mathrm{eq}}(S_{x_1} \otimes S_{x_2}) - P_{\mathrm{eq}}\bigr)\big|_{\calV_{x_1} \otimes \calV_{x_2}}} = \sqrt{\frac{2}{M}}
  \]
  (and the upper bound $\le \sqrt{2/M}$ holds for all $M \ge 1$).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), write any unit state $\ket{\psi} \in \calV_x \otimes \calH_Y$ as $\ket{\psi} = \sum_{y' \in \calY} (\alpha_{y'}\ket{\bot} + \ket{\psi_{\calY,y'}})\ket{y'}_Y$, where $\braket{\phi_0}{\psi_{\calY,y'}} = 0$ for every $y'$. Applying $S_x$ turns $\alpha_{y'}\ket{\bot}$ into $\alpha_{y'}\ket{\phi_0}$ and leaves $\ket{\psi_{\calY,y'}}$ untouched, so
\[
  (Q_x S_x - Q_x)\ket{\psi} = \sum_{y' \in \calY} \frac{\alpha_{y'}}{\sqrt{M}}\ket{y'}_{D_x}\ket{y'}_Y.
\]
Its squared norm is $\frac{1}{M}\sum_{y'} |\alpha_{y'}|^2 \le \frac{1}{M}\norm{\ket{\psi}}^2 = \frac{1}{M}$, with equality when every $\ket{\psi_{\calY,y'}} = 0$.

For~(b), split any unit $\ket{\psi} \in \calV_{x_1} \otimes \calV_{x_2}$ into four orthogonal pieces:
\[
  \ket{\psi} = c_{00}\ket{\bot,\bot} + \ket{\bot}\ket{v} + \ket{u}\ket{\bot} + \ket{w},
\]
where $\ket{u}, \ket{v} \in \calV \cap \spn\{\ket{y}\}$ (so $\sum_y u_y = \sum_y v_y = 0$) and $\ket{w} \in (\calV \cap \spn\{\ket{y}\})^{\otimes 2}$. Applying $S_{x_1} \otimes S_{x_2}$ swaps every $\ket{\bot}$ to $\ket{\phi_0}$ and fixes $\ket{u}, \ket{v}, \ket{w}$, yielding
\[
  \bigl(P_{\mathrm{eq}}(S_{x_1}\otimes S_{x_2}) - P_{\mathrm{eq}}\bigr)\ket{\psi}
  = \sum_{y \in \calY} \left(\frac{c_{00}}{M} + \frac{u_y + v_y}{\sqrt{M}}\right)\ket{y, y}.
\]
Because $\sum_y (u_y + v_y) = 0$, the constant term $c_{00}/M$ is orthogonal to $(u_y + v_y)/\sqrt{M}$. By Pythagoras and the parallelogram inequality $\norm{u + v}^2 \le 2(\norm{u}^2 + \norm{v}^2)$,
\[
  \norm{\bigl(P_{\mathrm{eq}}(S_{x_1}\otimes S_{x_2}) - P_{\mathrm{eq}}\bigr)\ket{\psi}}^2
  = \frac{|c_{00}|^2}{M} + \frac{\norm{u + v}^2}{M}
  \le \frac{2}{M}\bigl(|c_{00}|^2 + \norm{u}^2 + \norm{v}^2 + \norm{w}^2\bigr)
  = \frac{2}{M}.
\]
Equality holds when $c_{00} = 0$, $\ket{w} = 0$, and $\ket{u} = \ket{v}$ with $\norm{u} = \norm{v} = 1/\sqrt{2}$.
\end{proof}

\subsection{Non-Interactive BCS SNARGs and Why Leaf-Monotonicity Fails}

Let $\Pi_{\mathrm{IOP}} = (P_{\mathrm{IOP}}, V_{\mathrm{IOP}})$ be a $k$-round public-coin IOP for a relation $\mathcal{R}$ (with language $L$). In each round $i \in \{1, \dots, k\}$, the prover sends an explicit message $m_i$ and optionally an oracle vector $f_i \in \Sigma^{n_i}$ committed under a binary ($2$-to-$1$) Merkle tree of root $rt_i \in \calY$. We use standard domain-tagged Merkle hashing:
\[
  h_{\mathrm{leaf}}(z) = H(\mathtt{0x00} \| z),
  \qquad
  h_{\mathrm{node}}(L, R) = H(\mathtt{0x01} \| L \| R),
\]
together with \emph{round-indexed chained Fiat-Shamir} starting from $\mathrm{st}_0 = \IV(\inst)$:
\begin{equation}
  \mathrm{st}_i = H\bigl(\mathtt{0x02} \| i \| \mathrm{st}_{i-1} \| m_i \| rt_i\bigr),
  \qquad i \in \{1, \dots, k\}.
  \label{eq:chained-fs}
\end{equation}
Each Fiat-Shamir hash absorbs at most one Merkle root $rt_i$ (omitted in non-oracle rounds; Section~\ref{sec:bcs} also covers unchained Fiat-Shamir with $k_c = 5$ roots). The round challenge $\rho_i$ is derived deterministically from $\mathrm{st}_i$. The BCS verifier $V^H(\inst, \pi)$ recomputes the $k$ transcript hashes $\mathrm{st}_1, \dots, \mathrm{st}_k$ and checks $q_{\mathrm{auth}}$ Merkle authentication paths, making $q_V = k + q_{\mathrm{auth}}$ oracle queries in total.

Following~\cite{CCHLRRW19,CMS19,CDHZ25}, $\Pi_{\mathrm{IOP}}$ has \emph{round-by-round (RBR) soundness error} $\epsrbr$ with respect to a deterministic state function $\State(\inst, \tau) \in \{0, 1\}$ on partial IOP transcripts $\tau = (m_1, f_1, \rho_1, \dots, m_i, f_i, \rho_i)$ (where entries of $f_\ell$ may be $\bot$) if:
\begin{enumerate}[label=(\arabic*),itemsep=2pt]
  \item For every $\inst \notin L$, the empty transcript starts in state $0$: $\State(\inst, \emptyset) = 0$;
  \item From any state-$0$ partial transcript $\tau$ and any next prover message $(m_i, f_i)$, a random challenge flips the state to $1$ with probability at most $\epsrbr$: $\Pr_{\rho_i}[\State(\inst, (\tau, m_i, f_i, \rho_i)) = 1] \le \epsrbr$;
  \item Every full transcript $\tau$ accepted by $V_{\mathrm{IOP}}$ with all queried oracle leaves present (non-$\bot$) satisfies $\State(\inst, \tau) = 1$.
\end{enumerate}
For \emph{round-by-round knowledge soundness} on arbitrary $\inst \in L$, we require a deterministic state function $\State_{\mathrm{ks}}(\inst, \tau) \in \{0, 1\}$ and a deterministic IOP witness extractor $\mathrm{Ext}_{\mathrm{IOP}}(\inst, \tau)$ obeying three parallel rules: (1)~$\State_{\mathrm{ks}}(\inst, \emptyset) = 0$; (2)~from any state-$0$ partial transcript $\tau$ and any next prover message $(m_i, f_i)$, $\Pr_{\rho_i}[\State_{\mathrm{ks}}(\inst, (\tau, m_i, f_i, \rho_i)) = 1] \le \epsrbr$. Third, whenever $V_{\mathrm{IOP}}$ accepts a full transcript $\tau$ with all queried leaves present (non-$\bot$) and $\State_{\mathrm{ks}}(\inst, \tau) = 0$, the extracted string $w := \mathrm{Ext}_{\mathrm{IOP}}(\inst, \tau)$ satisfies $(\inst, w) \in \mathcal{R}$.

Given a collision-free database $D$ and a round-indexed chain $\tau_i$ in $D$, define $\Extract(D, \tau_i)$ as the partial IOP transcript obtained by expanding each Merkle root $rt_\ell$ top-down to its fixed public tree height $h_\ell = \log_2 n_\ell$. At each internal depth $0 \le d < h_\ell$, we follow the unique $\mathtt{0x01}$ preimage in $D$; at leaf depth $h_\ell$, we follow the unique $\mathtt{0x00}$ preimage, filling any missing or mistyped slot with $\bot$. Fixing the height $h_\ell$ guarantees deterministic termination even if $D$ contains a Merkle cycle.

\paragraph{Why leaf-monotonicity fails for succinct IOPs of knowledge.}
Call a state function \emph{leaf-monotone} if erasing a recorded leaf $f_\ell[j]$ (replacing it with $\bot$) can never flip $\State$ from $0$ to $1$. For plain soundness ($\inst \notin L$), one can enforce leaf-monotonicity by evaluating a joint $\Good$ predicate on virtual folded oracles. For knowledge soundness ($\inst \in L$), however, \emph{no} non-trivial succinct IOP of knowledge (where queried leaves carry less information than the witness, including FRI, STIR, WHIR, and all zkVMs in Section~\ref{sec:impact}) can be leaf-monotone.

A simple thought experiment shows why. Run the honest prover $P_{\mathrm{IOP}}(\inst, w^*)$ on a valid witness $w^*$. With probability at least $1 - k\epsrbr > 0$, it produces an accepting transcript $\tau^*$ with $\State_{\mathrm{ks}}(\inst, \tau^*) = 0$. Now replace every unqueried leaf of $\tau^*$ with $\bot$. The verifier still accepts, because it never looks at those leaves, yet every bit of witness information outside the succinct proof has been wiped out. Thus $\mathrm{Ext}_{\mathrm{IOP}}$ can no longer recover a witness, forcing $\State_{\mathrm{ks}}$ to flip from $0$ to $1$. Inside $\CStO$, a quantum prover that commits to a valid witness and later uncomputes unqueried leaves back to $\ket{\bot}$ therefore creates genuine uncompute-to-bad transitions (Case~B). Section~\ref{sec:bcs} handles Case~B unconditionally via Theorems~\ref{thm:angular-lmi} and~\ref{thm:caseB-dom}, removing leaf-monotonicity completely while keeping our tightest Merkle constants for both plain soundness and straight-line knowledge soundness.

\section{Single-Query Spectral Geometry and Multi-Mode Parity Concentration}
\label{sec:spectral}

This section builds the three engines behind all our main results: exact single-query operator norms inside $\calV_x$ (Lemma~\ref{lem:opnorm}), the Unified Angular Step LMI (Theorem~\ref{thm:angular-lmi}), and the Multi-Mode Exponential Parity Chernoff Bound (Theorem~\ref{thm:chernoff}).

\subsection{Exact Single-Query Compressed-Oracle Operator Norms}

\paragraph{The geometric picture.}
On a single query to input $x$, how can the compressed oracle push amplitude into a target set $B \subseteq \calY$ of size $r$? By~\eqref{eq:exact-proj}, only two channels exist: writing a fresh hash onto a blank slot $\ket{\bot}$ (amplitude $\alpha$), or erasing an existing entry via $\ket{\chi_u}$ (amplitude $\beta$). Inside the reachable invariant subspace $\calV_x = \ket{\phi_0}^\perp$, these two channels interfere through a $2 \times 2$ Gram matrix $G(a, b)$. Its eigenvalues depend only on how $B$ splits across the two Walsh half-spaces $\calY_+ = \{y \in \calY : u \cdot y = 0\}$ and $\calY_- = \{y \in \calY : u \cdot y = 1\}$. When $B$ splits evenly ($a = b = r/2$), the two channels become orthogonal, interference disappears, and the bound drops from $\sqrt{2r/M}$ down to $\sqrt{r/M}$.

Fix a nonzero mask $u \ne 0$. For any target set $B \subseteq \calY$ of size $r = |B|$, record its Walsh parity split as
\[
  a := |B \cap \calY_+|, \qquad b := |B \cap \calY_-|, \qquad a + b = r,
  \qquad 0 \le a, b \le M/2.
\]
Let $G := (\calY \setminus B) \cup \{\bot\}$ be the complement of $B$ in the slot basis, and let $\Pi_B, \Pi_G, \Pi_{G \cap \calV_x}$ project orthogonally onto $\spn\{\ket{y} : y \in B\}$, $\spn\{\ket{z} : z \in G\}$, and $\spn\{\ket{z} : z \in G\} \cap \calV_x$, respectively.

\begin{lemma}[Exact Single-Query Compressed-Oracle Operator Norms]
\label{lem:opnorm}
For every $M = 2^{\lamH} \ge 4$, every $u \ne 0$, every nonempty $B \subseteq \calY$ of size $r = |B| < M$ with parity split $(a, b)$, and every unit vector $\ket{\psi} \in \calV_x$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=4pt]
  \item \textbf{Unrestricted $\C^{M+1}$ off-block norm:} The off-block operator $X = \Pi_B U_u \Pi_G$ has rank at most $2$, and $\norm{\Pi_B U_u \Pi_G}_{\C^{M+1}} = \sqrt{\lambda_{\max}(M_{\mathrm{unrest}}(a, b))} < \sqrt{6r/M}$, where
  \[
    M_{\mathrm{unrest}}(a, b) = \frac{1}{M^2}\begin{pmatrix}
      a(2M - r) & \sqrt{ab}\,(a - 3b) \\
      \sqrt{ab}\,(a - 3b) & b(6M - a - 9b)
    \end{pmatrix}.
  \]
  At the extreme split $(a, b) = (0, r)$ ($r \le M/2$), the norm equals $\sqrt{r(6M - 9r)/M^2}$.

  \item \textbf{Reachable $\calV_x$ off-block norm and cubic regime boundary:} Restricted to $\calV_x$, $\norm{\Pi_B U_u \Pi_{G \cap \calV_x}} = \sqrt{\lambda_{\max}(G(a, b))} < \sqrt{2r/M}$, where
  \begin{equation}
    G(a, b) = \begin{pmatrix}
      \dfrac{r}{M} & -\dfrac{(a - b)\gamma}{M} \\[8pt]
      -\dfrac{(a - b)\gamma}{M} & \dfrac{r\gamma^2}{M}
    \end{pmatrix},
    \qquad
    \gamma^2 := \frac{(M - 2a)(M - 2b)}{M(M - r)},
    \label{eq:Gram-G}
  \end{equation}
  dropping to $\sqrt{r/M}$ at balanced splits $a = b = r/2$. Let $x^* \in (0, 1/2)$ be the unique real root of $3x^3 - 3x + 1 = 0$ ($0.394930843634 < x^* < 0.394930843635$). Whenever $r \le x^* M$, $\lambda_{\max}(G(a, b))$ is maximized at $(r, 0)$ and $(0, r)$ with exact value $r(2M - 3r)/(M(M - r))$. Above $x^* M$, interior splits beat this boundary formula: at $M = 8, r = 4, (a, b) = (3, 1)$, $\lambda_{\max}(G(3, 1)) = 9/16 > 1/2$ (and as $M \to \infty$ at $r = M/2$, $\sup_{(a, b)} \lambda_{\max}(G(a, b)) = 4/7$).

  \item \textbf{Reachable $\calV_x$ Case~A incremental growth ($B \subseteq \calY$):} With $\alpha = \braket{\bot}{\psi}$ and $\beta = \braket{\chi_u}{\psi_\calY}$,
  \begin{equation}
    \norm{\Pi_B U_u \ket{\psi}} \le \norm{\Pi_B \ket{\psi}} + (|\alpha| + |\beta|)\sqrt{\frac{r}{M}}
    \le \norm{\Pi_B \ket{\psi}} + \sqrt{\frac{2r}{M}}.
    \label{eq:caseA}
  \end{equation}
  When $D_x = \ket{\bot}$ deterministically ($\beta = 0$), the increment is at most $\sqrt{r/M}$.

  \item \textbf{Reachable $\calV_x$ Case~B baseline uncompute bound ($G_0 \subseteq \calY$, $B_0 = G_0^c \cup \{\bot\}$):} For every unit $\ket{\psi} \in \calV_x$, $\norm{\Pi_{B_0} U_u \ket{\psi}} \le \norm{\Pi_{B_0}\ket{\psi}} + \sqrt{3|G_0|/M}$. (Corollary~\ref{cor:caseb-exact} below sharpens this to the exact norm $\sqrt{2|G_0|/M - |G_0|^2/M^2}$.)

  \item \textbf{Half-space parity growth spectrum:} For $P_+ := \Pi_{\calY_+}$, the compression $\Pi_{\calV_x}(U_v^\dagger P_+ U_v - P_+)\Pi_{\calV_x}$ has exact scale-free largest eigenvalue $1/2$ for $v = u$ and $(1 + \sqrt{5})/4 \approx 0.809017$ for $v \notin \{0, u\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We derive all five statements directly from~\eqref{eq:stddecomp}, \eqref{eq:Uu}, and Lemma~\ref{lem:subspace}.

\medskip\noindent\textbf{Proof of (1).}
Evaluating $U_u = \StdDecomp_x F_u \StdDecomp_x$ on basis vectors gives $U_u \ket{\bot} = \ket{\chi_u}$ and, writing $s(y) := (-1)^{u \cdot y}$,
\[
  U_u \ket{y} = s(y)\ket{y} + \frac{1 - s(y)}{\sqrt{M}}\ket{\phi_0} - \frac{1}{\sqrt{M}}\ket{\chi_u} + \frac{s(y)}{\sqrt{M}}\ket{\bot}.
\]
Thus for $z \in B$ and $y \in G = B^c \cup \{\bot\}$, we read off $\bra{z}U_u\ket{\bot} = s(z)/\sqrt{M}$, while $\bra{z}U_u\ket{y}$ equals $-s(z)/M$ for $y \in B^c \cap \calY_+$ and $(2 - s(z))/M$ for $y \in B^c \cap \calY_-$. Computing $X X^\top$ in the two-dimensional basis of uniform unit vectors on $B \cap \calY_+$ and $B \cap \calY_-$ yields $M_{\mathrm{unrest}}(a, b)$ directly. Since $M_{\mathrm{unrest}} \succeq 0$, its top eigenvalue satisfies $\lambda_{\max}(M_{\mathrm{unrest}}) \le \Tr(M_{\mathrm{unrest}}) = (6rM - 4aM - r^2 - 8b^2)/M^2 < 6r/M$, attaining $r(6M - 9r)/M^2$ at $(0, r)$.

\medskip\noindent\textbf{Proof of (2).}
Any unit $\ket{\psi} \in G \cap \calV_x$ satisfies $\Pi_B \ket{\psi} = 0$, so $\ket{\psi} = \alpha\ket{\bot} + \ket{\psi_\calY}$ where $\ket{\psi_\calY}$ lives on $B^c$ and obeys $\braket{\phi_0}{\psi_\calY} = 0$. By~\eqref{eq:exact-proj}, $\Pi_B U_u \ket{\psi} = \alpha\,\Pi_B\ket{\chi_u} - \beta\,\Pi_B\ket{\phi_0}$ with $\beta = \braket{\chi_u}{\psi_\calY}$. Projecting $w := \Pi_{B^c}\ket{\chi_u}$ orthogonally to $v_0 := \Pi_{B^c}\ket{\phi_0}$ (which satisfy $\norm{w}^2 = \norm{v_0}^2 = (M - r)/M$ and $\braket{v_0}{w} = -(a - b)/M$) produces a vector $w_\perp$ of squared norm
\[
  \gamma^2 := \norm{w_\perp}^2 = \frac{M - r}{M} - \frac{(a - b)^2}{M(M - r)} = \frac{(M - 2a)(M - 2b)}{M(M - r)}.
\]
Decomposing $\ket{\psi_\calY} = c\,w_\perp/\gamma + \ket{\psi_\perp}$ ($|\alpha|^2 + |c|^2 \le 1$) gives $\beta = c\gamma$ and squared norm $(\alpha, c)^* G(a, b) (\alpha, c)$, establishing~\eqref{eq:Gram-G}. Since $\gamma^2 \le (M - r)/M < 1$ and $\det(G) = 4ab\gamma^2/M^2 \ge 0$, we obtain $\lambda_{\max}(G) \le \Tr(G) = \frac{r}{M}(1 + \gamma^2) < 2r/M$, dropping to $r/M$ when $a = b = r/2$.

At $(r, 0)$ and $(0, r)$ ($r \le M/2$), $\det(G) = 0$ gives $\mu_{\mathrm{edge}} := r(2M - 3r)/(M(M - r))$. Writing $d := a - b$ and evaluating the characteristic polynomial $p_G(\mu) = \mu^2 - \Tr(G)\mu + \det(G)$ at $\mu_{\mathrm{edge}}$ yields the exact factorization
\begin{equation}
  M^3(M - r)^2 p_G(\mu_{\mathrm{edge}})
  = (r^2 - d^2)\Bigl(\bigl(M^3 - 3M^2 r + 3r^3\bigr) + (r^2 - d^2)(M - r)\Bigr).
  \label{eq:cubic-factor}
\end{equation}
For $r \le M/2$, $2\mu_{\mathrm{edge}} - \Tr(G) \ge r((M - 2r)(2M + r) + r^2)/(M^2(M - r)) > 0$. The cubic $h(x) = 3x^3 - 3x + 1$ decreases strictly on $(0, 1/2)$ and has a unique root $x^*$ in $(0.394930843634,\, 0.394930843635)$. Whenever $r \le x^* M$, we have $M^3 h(r/M) \ge 0$, so~\eqref{eq:cubic-factor} forces $p_G(\mu_{\mathrm{edge}}) \ge 0$ and hence $\lambda_{\max}(G) \le \mu_{\mathrm{edge}}$. At $M = 8, r = 4, (a, b) = (3, 1)$, we have $\Tr(G) = 11/16$ and $\det(G) = 9/128$, giving $\lambda_{\max}(G(3, 1)) = 9/16 > 1/2 = \mu_{\mathrm{edge}}$.

\medskip\noindent\textbf{Proof of (3) and (4).}
For~(3), take norms in~\eqref{eq:exact-proj} and apply $|\alpha| + |\beta| \le \sqrt{2(|\alpha|^2 + |\beta|^2)} \le \sqrt{2}$ to get~\eqref{eq:caseA}. For~(4), set $r_0 = |G_0|$. For any unit vector $\ket{v} = v_\bot\ket{\bot} + \ket{v_{G_0^c}} \in \calH_{B_0}$, project onto $\calV_x$ to get $\ket{v'} := \Pi_{\calV_x}\ket{v} = v_\bot\ket{\bot} + (\ket{v_{G_0^c}} - c_0\ket{\phi_0})$, where $c_0 = \braket{\phi_0}{v_{G_0^c}}$ and $\beta_v = \braket{\chi_u}{v_{G_0^c}}$. By Bessel's inequality, $|v_\bot|^2 + |c_0|^2 + |\beta_v|^2 \le 1$. Equation~\eqref{eq:exact-proj} then yields $\Pi_{G_0} U_u \ket{v'} = (v_\bot - c_0)\Pi_{G_0}\ket{\chi_u} - \beta_v \Pi_{G_0}\ket{\phi_0}$, whose norm is at most $(|v_\bot| + |c_0| + |\beta_v|)\sqrt{r_0/M} \le \sqrt{3r_0/M}$. Therefore $|\bra{v}U_u\ket{\psi}| = |\bra{U_u v'}\psi\rangle| \le \norm{\Pi_{B_0}\ket{\psi}} + \sqrt{3r_0/M}$.

\medskip\noindent\textbf{Proof of (5).}
Set $e_0 = \ket{\bot}$, $e_1 = \ket{\chi_u}$, and $H_v := \Pi_{\calV_x}(U_v^\dagger P_+ U_v - P_+)\Pi_{\calV_x}$. When $v = u$, $U_u$ swaps $e_0 \leftrightarrow e_1$ and commutes with $P_+$ on $\spn\{e_0, e_1\}^\perp$, leaving $H_u = \operatorname{diag}(1/2, -1/2)$ on $\spn\{e_0, e_1\}$. When $v \notin \{0, u\}$, set $e_2 = \ket{\chi_v}$ and $e_3 = \ket{\chi_{u \oplus v}}$. Now $U_v$ swaps $e_0 \leftrightarrow e_2$ and $e_1 \leftrightarrow e_3$, while commuting with $P_+$ on the orthogonal complement. On $\spn\{e_0, e_1, e_2, e_3\}$, $H_v$ splits into two blocks $\bigl(\begin{smallmatrix} 1/2 & 1/2 \\ 1/2 & 0 \end{smallmatrix}\bigr) \oplus \bigl(\begin{smallmatrix} -1/2 & -1/2 \\ -1/2 & 0 \end{smallmatrix}\bigr)$, whose largest eigenvalue is $(1 + \sqrt{5})/4$.
\end{proof}

\subsection{The Unified Angular Step LMI and Exact Case~B Operator Norm}

\paragraph{The geometric picture.}
Why does a single quantum query obey an exact angular speed limit? Apply $\StdDecomp_x$ to the reachable invariant subspace $\calV_x$. That involution maps $\calV_x$ isometrically onto the plain output space $\C^{\calY}$, sending $\ket{\psi} \in \calV_x$ to a single unit vector $\ket{\eta} = \StdDecomp_x \ket{\psi} \in \C^{\calY}$. Under this view, the bad amplitude \emph{before} the query is simply $\norm{\Pi_B P_\perp \ket{\eta}}$ (projecting out $\ket{\phi_0}$), while the bad amplitude \emph{after} the query is $\norm{\Pi_B Q_\perp \ket{\eta}}$ (projecting out $\ket{\chi_u}$ instead).

Measuring how much one query can move the state into the bad set $B$ therefore becomes a clean question in pure Hilbert-space geometry: given one unit vector $\ket{\eta}$, how far apart can the angles $\arcsin\norm{\Pi_B P_\perp \ket{\eta}}$ and $\arcsin\norm{\Pi_B Q_\perp \ket{\eta}}$ be? Theorem~\ref{thm:angular-lmi} gives the exact, unimprovable answer.

\begin{theorem}[Unified Angular Step Lemma]
\label{thm:angular-lmi}
Let $\calH$ be a finite-dimensional Hilbert space, $\Pi_B$ an orthogonal projector on $\calH$, and $\ket{\phi_0}, \ket{\chi_u} \in \calH$ two orthonormal vectors satisfying $\norm{\Pi_B\ket{\phi_0}}^2 = \norm{\Pi_B\ket{\chi_u}}^2 = p \in [0, 1]$ and $\bra{\phi_0}\Pi_B\ket{\chi_u} \in \R$. Define $P_\perp := I - \ket{\phi_0}\bra{\phi_0}$, $Q_\perp := I - \ket{\chi_u}\bra{\chi_u}$, and $\sigma := \sqrt{2p - p^2} = \sqrt{1 - (1 - p)^2}$. Then for every unit vector $\ket{\eta} \in \calH$, setting $s := \norm{\Pi_B P_\perp \ket{\eta}}$ and $s' := \norm{\Pi_B Q_\perp \ket{\eta}}$,
\begin{equation}
  \arcsin(s') - \arcsin(s) \le \arcsin\!\left(\sqrt{2p - p^2}\right).
  \label{eq:angular-step}
\end{equation}
In particular, setting $c := \sqrt{1 - s^2}$,
\begin{equation}
  (s' - s)_+ \le \sqrt{2p - p^2}\, c.
  \label{eq:angular-step-cor}
\end{equation}
\end{theorem}

\paragraph{How the proof works.}
The proof turns geometry into elementary integer algebra in three steps. First, introducing a positive parameter $t > 0$ converts the nonlinear angle inequality~\eqref{eq:angular-step} into a four-piece quadratic energy balance $\calM(t) \succeq 0$ that must stay nonnegative for every state vector. Second, every direction outside the $4$-dimensional span of $\ket{\phi_0}, \ket{\chi_u}$ and their projections is untouched by $P_\perp$ and $Q_\perp$, reducing the entire Hilbert space to a $4 \times 4$ matrix. Third, an explicit rational change of basis wipes out every square root, factors all four leading principal minors in closed form, and checks positivity from three small matrices of nonnegative integers.

\begin{proof}
Let $q := 1 - p = \sqrt{1 - \sigma^2}$, $A := P_\perp \Pi_B P_\perp$, and $B_{\mathrm{op}} := Q_\perp \Pi_B Q_\perp$, so $s^2 = \bra{\eta}A\ket{\eta}$, $c^2 = 1 - s^2$, and $(s')^2 = \bra{\eta}B_{\mathrm{op}}\ket{\eta}$. Note that~\eqref{eq:angular-step-cor} follows at once from~\eqref{eq:angular-step}: when $s' > s$, setting $\theta = \arcsin s$ and $\phi = \arcsin \sigma$ gives $s' - s \le \sin(\min(\pi/2, \theta + \phi)) - \sin\theta \le \sigma c - p s \le \sigma c$.

To prove~\eqref{eq:angular-step}, observe that it holds trivially whenever $s' \le s$ or $s \ge q$ (since then $\arcsin s + \arcsin\sigma \ge \pi/2$ and $s' \le 1$). For $s < q$,~\eqref{eq:angular-step} is equivalent to $s' \le q s + \sigma c$, which squares to $1 - (s')^2 \ge (q c - \sigma s)^2$. For any $s \in [0, 1]$ and $t > 0$, define the auxiliary function
\[
  f(t) := \frac{t}{1 + t}\, q^2 c^2 - t\,\sigma^2 s^2.
\]
When $q c \le \sigma s$ ($s \ge q$), we have $f(t) \le 0 \le 1 - (s')^2$ trivially for all $t > 0$. When $q c > \sigma s$ ($s < q$), $f'(t) = (1 + t)^{-2} q^2 c^2 - \sigma^2 s^2$ vanishes uniquely at $1 + t^* = (q c)/(\sigma s) > 1$, yielding
\[
  \sup_{t > 0} f(t) = f(t^*)
  = \left(1 - \frac{\sigma s}{q c}\right) q^2 c^2 - \left(\frac{q c}{\sigma s} - 1\right)\sigma^2 s^2
  = (q c - \sigma s)^2.
\]
Multiplying $1 - (s')^2 \ge f(t)$ by $(1 + t)$ and substituting $q^2 c^2 = (1 - \sigma^2)(1 - s^2)$ gives the exact identity
\[
  (1 + t)(1 - (s')^2) - t q^2 c^2 + t(1 + t)\sigma^2 s^2
  = (1 - (s')^2) + t\bigl(s^2 - (s')^2 + \sigma^2\bigr) + t^2 \sigma^2 s^2.
\]
Hence~\eqref{eq:angular-step} holds for all unit $\ket{\eta} \in \calH$ if and only if the unconstrained operator linear matrix inequality
\begin{equation}
  \calM(t) := (I - B_{\mathrm{op}}) + t\,(A - B_{\mathrm{op}} + \sigma^2 I) + t^2 \sigma^2 A \succeq 0
  \label{eq:op-lmi}
\end{equation}
holds for every $t > 0$.

\medskip\noindent\textbf{Reduction to a continuous $4 \times 4$ family.}
Decompose $\ket{\phi_0}$ and $\ket{\chi_u}$ along $\Pi_B$ and $I - \Pi_B$, and set $p_1 := (p + \bra{\phi_0}\Pi_B\ket{\chi_u})/2$ and $p_2 := (p - \bra{\phi_0}\Pi_B\ket{\chi_u})/2$. Because $\Pi_B\ket{\phi_0} \pm \Pi_B\ket{\chi_u}$ are orthogonal (their inner product is $\norm{\Pi_B\ket{\phi_0}}^2 - \norm{\Pi_B\ket{\chi_u}}^2 = 0$), we have $p_1, p_2 \in [0, 1/2]$ and $p_1 + p_2 = p$. Let $K := \spn\{\Pi_B\ket{\phi_0}, \Pi_B\ket{\chi_u}, (I - \Pi_B)\ket{\phi_0}, (I - \Pi_B)\ket{\chi_u}\}$. On $K^\perp$, both $P_\perp$ and $Q_\perp$ act as $I$, so $A = B_{\mathrm{op}} = \Pi_B|_{K^\perp}$ and $\calM(t)|_{K^\perp} = (I - \Pi_B) + t\sigma^2 I + t^2\sigma^2 \Pi_B \succeq 0$ trivially. Embedding $K$ into $\C^4$ with $\Pi_B = \operatorname{diag}(1, 1, 0, 0)$ and continuous orthonormal vectors
\begin{align*}
  \ket{\phi_0(p_1, p_2)} &= \bigl(\sqrt{p_1},\, \sqrt{p_2},\, \sqrt{\tfrac{1}{2}-p_1},\, \sqrt{\tfrac{1}{2}-p_2}\bigr)^\top, \\
  \ket{\chi_u(p_1, p_2)} &= \bigl(\sqrt{p_1},\, -\sqrt{p_2},\, \sqrt{\tfrac{1}{2}-p_1},\, -\sqrt{\tfrac{1}{2}-p_2}\bigr)^\top,
\end{align*}
the $4 \times 4$ matrix $\calM(t; p_1, p_2)$ varies continuously over $(p_1, p_2) \in [0, 1/2]^2$. By continuity of eigenvalues, it suffices to prove $\calM(t; p_1, p_2) \succ 0$ on the open square $(p_1, p_2) \in (0, 1/2)^2$ for all $t > 0$.

\medskip\noindent\textbf{Exact rational congruence and Sylvester minors.}
On $(0, 1/2)^2$, reparameterize by $x := 1 - 2p_1 \in (0, 1)$ and $y := 1 - 2p_2 \in (0, 1)$, so $p_1 = (1-x)/2$, $p_2 = (1-y)/2$, $q = 1 - p = (x + y)/2 \in (0, 1)$, and $\sigma^2 = 1 - q^2$. Define the explicit orthogonal $4 \times 4$ matrix $U := [\ket{\phi_0}, \ket{\chi_u}, f_+, f_-]$ ($U^\top U = I_4$), where
\[
  f_+ := \bigl(-\sqrt{x},\, 0,\, \sqrt{1 - x},\, 0\bigr)^\top,
  \qquad
  f_- := \bigl(0,\, -\sqrt{y},\, 0,\, \sqrt{1 - y}\bigr)^\top,
\]
and the strictly positive diagonal scaling matrix
\[
  D := \operatorname{diag}\!\left(1,\; 1,\; \sqrt{\frac{2(1 - x)}{x}},\; \sqrt{\frac{2(1 - y)}{y}}\right).
\]
Direct expansion shows that the rational congruence $\calM_{\mathrm{sc}}(x, y, t) := D U^\top \calM(t; p_1, p_2) U D$ eliminates every square root identically:
\[
  \calM_{\mathrm{sc}}(x, y, t) = (I_{\mathrm{sc}} - B_{\mathrm{sc}}) + t(A_{\mathrm{sc}} - B_{\mathrm{sc}} + \sigma^2 I_{\mathrm{sc}}) + t^2 \sigma^2 A_{\mathrm{sc}},
\]
where $I_{\mathrm{sc}} = D U^\top U D = \operatorname{diag}\bigl(1, 1, \frac{2(1-x)}{x}, \frac{2(1-y)}{y}\bigr)$,
\[
  \Pi_{\mathrm{sc}} = D U^\top \Pi_B U D = \frac{1 - x}{2} v_+ v_+^\top + \frac{1 - y}{2} v_- v_-^\top,
  \qquad
  v_+ = (1, 1, -2, 0)^\top, \quad v_- = (1, -1, 0, -2)^\top,
\]
$A_{\mathrm{sc}} = P_p \Pi_{\mathrm{sc}} P_p$ ($P_p = \operatorname{diag}(0, 1, 1, 1)$), and $B_{\mathrm{sc}} = Q_p \Pi_{\mathrm{sc}} Q_p$ ($Q_p = \operatorname{diag}(1, 0, 1, 1)$). Expanding the four leading principal minors of $\calM_{\mathrm{sc}}(x, y, t)$ over $\Q[x, y, t]$ yields exact factorizations:
\begin{align*}
  \det\nolimits_1 &= q\bigl(1 + t(1 - q)\bigr), \\
  \det\nolimits_2 &= q\bigl(1 + t(1 - q)\bigr)^2 \bigl(1 + t(1 - q^2)\bigr), \\
  \det\nolimits_3 &= \frac{(1 - x)\bigl(2 + t(2 - x - y)\bigr)^2 \bigl(4 + t(4 - (x + y)^2)\bigr)}{64\, x}
    \bigl(P_{3,0} + t P_{3,1} + t^2 P_{3,2}\bigr), \\
  \det\nolimits_4 &= \frac{t(t + 1)(1 - x)(1 - y)\bigl(4 + t(4 - (x + y)^2)\bigr)^2}{128\, x y}
    \bigl(P_{4,0} + t P_{4,1} + t^2 P_{4,2}\bigr).
\end{align*}
Every prefactor is strictly positive on $(x, y) \in (0, 1)^2, t > 0$, and the six polynomials in $(x, y)$ are:
\begin{align*}
  P_{3,0}(x, y) &= 4y(1 - x) > 0, \\
  P_{3,2}(x, y) &= x(1 - y)(x^2 + 2x + 2xy + y^2 + 2y) > 0, \\
  P_{4,0}(x, y) &= 4(x + y + 2)(x - y)^2 \ge 0, \\
  P_{3,1}(x, y) &= x^3 - x^2 y - 3x y^2 - y^3 + 2x^2 - 2xy + 4y, \\
  P_{4,1}(x, y) &= -4x^4 + 40x^2 y^2 - 4y^4 - 32x^2 y - 32x y^2 + 16x^2 + 16y^2, \\
  P_{4,2}(x, y) &= x^5 + x^4 y - 2x^3 y^2 - 2x^2 y^3 + x y^4 + y^5 - 2x^4 + 36x^2 y^2 - 2y^4 \\
                &\quad - 4x^3 - 28x^2 y - 28x y^2 - 4y^3 + 8x^2 + 16xy + 8y^2.
\end{align*}
Any bivariate polynomial $P(x, y) = \sum_{i=0}^{d}\sum_{j=0}^{d} S_{i,j}\, x^i (1 - x)^{d - i} y^j (1 - y)^{d - j}$ whose coefficient matrix $S = (S_{i,j})$ has nonnegative entries (and at least one positive entry) is strictly positive on $(0, 1)^2$. Direct integer expansion certifies $P_{3,1}$ ($d = 3$), $P_{4,1}$ ($d = 4$), and $P_{4,2}$ ($d = 5$) via the three nonnegative integer Bernstein matrices
\[
  S(P_{3,1}) = \begin{pmatrix}
    0 & 4 & 8 & 3 \\
    0 & 10 & 17 & 4 \\
    2 & 13 & 14 & 0 \\
    3 & 10 & 8 & 0
  \end{pmatrix},
  \qquad
  S(P_{4,1}) = \begin{pmatrix}
    0 & 0 & 16 & 32 & 12 \\
    0 & 0 & 32 & 64 & 16 \\
    16 & 32 & 40 & 48 & 0 \\
    32 & 64 & 48 & 32 & 0 \\
    12 & 16 & 0 & 0 & 0
  \end{pmatrix},
\]
\[
  S(P_{4,2}) = \begin{pmatrix}
    0 & 0 & 8 & 20 & 14 & 3 \\
    0 & 16 & 76 & 112 & 51 & 4 \\
    8 & 76 & 228 & 266 & 96 & 0 \\
    20 & 112 & 266 & 280 & 96 & 0 \\
    14 & 51 & 96 & 96 & 32 & 0 \\
    3 & 4 & 0 & 0 & 0 & 0
  \end{pmatrix}.
\]
Hence $\det_1, \det_2, \det_3, \det_4 > 0$ for all $(x, y) \in (0, 1)^2$ and all $t > 0$. By Sylvester's criterion, $\calM_{\mathrm{sc}}(x, y, t) \succ 0$, so $\calM(t; p_1, p_2) \succeq 0$ for all $(p_1, p_2) \in [0, 1/2]^2$ and $t \ge 0$.
\end{proof}

Because the oracle step $U_u$ is its own inverse ($U_u^2 = I$), running Theorem~\ref{thm:angular-lmi} forward controls Case~A (entering a bad set $B_0$) and running it backward controls Case~B (leaving a good set $G_0$ by erasing a leaf back to $\ket{\bot}$). Both obey the exact same angular speed limit.

\begin{corollary}[Exact Case~A and Case~B Angular Steps and Case~B Operator Norm]
\label{cor:caseb-exact}
For every $M = 2^{\lamH} \ge 4$, every $u \ne 0$, and every unit vector $\ket{\psi} \in \calV_x$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \emph{Case~A ($B_0 \subseteq \calY$, $p = |B_0|/M$):}
  $\arcsin\norm{\Pi_{B_0} U_u \ket{\psi}} - \arcsin\norm{\Pi_{B_0}\ket{\psi}} \le \arcsin\sqrt{2p - p^2}$.
  \item \emph{Case~B ($G_0 \subseteq \calY$, $B_0 = (\calY \setminus G_0) \cup \{\bot\}$, $p_0 = |G_0|/M$):}
  \begin{equation}
    \arcsin\!\bigl(\norm{\Pi_{B_0} U_u \ket{\psi}}\bigr) - \arcsin\!\bigl(\norm{\Pi_{B_0}\ket{\psi}}\bigr)
    \le \arcsin\!\left(\sqrt{2p_0 - p_0^2}\right),
    \label{eq:caseb-angular}
  \end{equation}
  and in particular $\bigl(\norm{\Pi_{B_0} U_u \ket{\psi}} - \norm{\Pi_{B_0}\ket{\psi}}\bigr)_+ \le \sqrt{2p_0 - p_0^2}\,\norm{\Pi_{G_0}\ket{\psi}}$. Setting $\Pi_{B_0}\ket{\psi} = 0$ yields the exact Case~B off-block operator norm
  \[
    \norm{\Pi_{B_0} U_u \Pi_{G_0 \cap \calV_x}} \le \sqrt{\frac{2|G_0|}{M} - \frac{|G_0|^2}{M^2}},
  \]
  achieved with equality at $M = 8, |G_0| = 2, (a, b) = (1, 1)$ by $\ket{\psi} = (\ket{y_1} - \ket{y_2})/\sqrt{2} \in \calV_x$ ($y_1 \in \calY_+, y_2 \in \calY_-$).
\end{enumerate}
\end{corollary}

\begin{proof}
Set $\ket{\eta} := \StdDecomp_x \ket{\psi} \in \C^{\calY}$. Since $\StdDecomp_x$ swaps $\ket{\bot} \leftrightarrow \ket{\phi_0}$ and fixes $\calV_x \cap \C^{\calY}$, we have $\ket{\psi} = \braket{\phi_0}{\eta}\ket{\bot} + P_\perp\ket{\eta}$ and $U_u \ket{\psi} = \braket{\chi_u}{\eta}\ket{\bot} + F_u Q_\perp\ket{\eta}$. Because $\Pi_{B_0}$ commutes with $F_u$, $\norm{\Pi_{B_0}\ket{\psi}} = \norm{\Pi_{B_0} P_\perp\ket{\eta}}$ and $\norm{\Pi_{B_0} U_u\ket{\psi}} = \norm{\Pi_{B_0} Q_\perp\ket{\eta}}$. Moreover, $\norm{\Pi_{B_0}\ket{\phi_0}}^2 = \norm{\Pi_{B_0}\ket{\chi_u}}^2 = p$ and $\bra{\phi_0}\Pi_{B_0}\ket{\chi_u} = (a - b)/M \in \R$. Theorem~\ref{thm:angular-lmi} immediately yields~(1).

For~(2), let $c := \norm{\Pi_{G_0}\ket{\psi}}$ and $c' := \norm{\Pi_{G_0} U_u \ket{\psi}}$, so $\norm{\Pi_{B_0}\ket{\psi}} = \sqrt{1 - c^2} = \cos(\arcsin c)$ and $\norm{\Pi_{B_0} U_u\ket{\psi}} = \cos(\arcsin c')$. Applying Theorem~\ref{thm:angular-lmi} to $\Pi_{G_0}$ with $\ket{\phi_0}$ and $\ket{\chi_u}$ swapped (equivalently, applying~(1) to $U_u\ket{\psi}$ using $U_u^2 = I$) gives $\arcsin c - \arcsin c' \le \arcsin\sqrt{2p_0 - p_0^2}$. Since $\arcsin\sqrt{1 - u^2} = \frac{\pi}{2} - \arcsin u$, this matches~\eqref{eq:caseb-angular} identically.
\end{proof}

\subsection{Hyperbolic Pythagorean Excess and Multi-Mode Parity Chernoff}

\paragraph{Why parity balance matters.}
Recall from Lemma~\ref{lem:opnorm}(2) that a Case~A query's interference depends not only on how many entries $r = a + b$ sit in the database, but also on their Walsh parity imbalance $Z_u(B) := a - b = \sum_{y \in B}(-1)^{u \cdot y}$. If the recorded hashes stay nearly balanced between $\calY_+$ and $\calY_-$, the worst-case interference drops sharply. Can an adaptive quantum adversary pack its database into one Walsh half-space to keep $|Z_u(D)| \approx |D|$?

No, not cheaply. To bound $\max_{u \ne 0}|Z_u(D)|$ across all $M - 1$ Walsh modes at once, we build a quantum exponential moment generating function (MGF). Its per-query growth factor turns out to be the hypotenuse of a hyperbolic right triangle with legs $x$ and $y$, namely $\arccosh(\cosh x \cosh y)$. On small scales, hyperbolic geometry looks Euclidean: the hyperbolic hypotenuse nearly equals the ordinary distance $r = \sqrt{x^2 + y^2}$, overshooting it by at most $r^3/24$. That is the geometric content of our next six-line lemma.

\begin{lemma}[Hyperbolic Pythagorean Excess]
\label{lem:hyp-pyth}
For all $x, y \in \R$ with $r := \sqrt{x^2 + y^2}$,
\begin{equation}
  \arccosh\!\bigl(\cosh(x)\cosh(y)\bigr) \le r + \frac{r^3}{24}.
  \label{eq:hyp-pyth}
\end{equation}
\end{lemma}

\begin{proof}
First, for $u > 0$, $\frac{d}{du}\ln\cosh(\sqrt{u}) = \frac{\tanh(\sqrt{u})}{2\sqrt{u}}$ is strictly decreasing (since $\frac{d}{ds}\frac{\tanh s}{s} = \frac{2s - \sinh(2s)}{2s^2\cosh^2 s} < 0$), so $u \mapsto \ln\cosh(\sqrt{u})$ is concave on $[0, \infty)$. Applying Jensen's inequality to $x^2$ and $y^2$ gives $\cosh(x)\cosh(y) \le \cosh^2(r/\sqrt{2})$.

Second, set $t := r/\sqrt{2}$ and $z(r) := \arccosh(\cosh^2(t))$. Differentiating $\cosh(z) = \cosh^2(t)$ gives $\sinh(z)\frac{dz}{dt} = 2\cosh(t)\sinh(t)$. Substituting $\sinh(z) = \sinh(t)\sqrt{\cosh^2(t) + 1}$ simplifies the derivative to
\[
  \frac{dz}{dr} = \frac{\sqrt{2}\cosh(t)}{\sqrt{\cosh^2(t) + 1}} = \left(1 - \frac{1}{2}\tanh^2(t)\right)^{-1/2}.
\]
Third, expanding $(1 - t^2/2)\cosh(2t)$ in power series yields
\[
  \left(1 - \frac{t^2}{2}\right)\cosh(2t)
  = 1 + \frac{3}{2}t^2 - \sum_{k=2}^{\infty}\frac{2^{2k-3}\bigl(2k(2k-1) - 8\bigr)}{(2k)!}\, t^{2k}
  \le 1 + \frac{3}{2}t^2,
\]
because $2k(2k - 1) \ge 12 > 8$ for every $k \ge 2$. Rearranging $(\cosh(2t) - 1)(1 + t^2/2) \le t^2(\cosh(2t) + 1)$ gives $\tanh^2(t) \le \frac{t^2}{1 + t^2/2}$ for all $t \in \R$. Therefore $1 - \frac{1}{2}\tanh^2(t) \ge (1 + t^2/2)^{-1}$, so $\frac{dz}{dr} \le \sqrt{1 + t^2/2} \le 1 + t^2/4 = 1 + r^2/8$. Integrating from $0$ to $r$ gives $z(r) \le r + r^3/24$.
\end{proof}

\paragraph{How the multi-mode Chernoff bound works.}
Fix a slope $c \in \{-1\} \cup [1, \infty)$, a nonzero Walsh mask $u \in \calY \setminus \{0\}$, and a sign $\sigma \in \{+1, -1\}$. (Restricting active Chernoff pieces to $c \ge 1$ guarantees zero shift error when comparing $D_{-x}$ with $D$ in Section~\ref{sec:coll}.) On each coordinate $x$, write $|D_x| := I - \ket{\bot}\bra{\bot}$ for the indicator of a recorded entry and $Z_{u,x} := \Pi_{\calY_+} - \Pi_{\calY_-}$ for its parity sign, so $|D| = \sum_x |D_x|$ and $Z_u(D) = \sum_x Z_{u,x}$.

To track all $2(M - 1)$ signed modes in one shot, we assign each slot an exponential weight matrix $\exp(\eta H_{u,\sigma,x}^{(c)})$ that upper-bounds $\exp(\eta(c|D_x| + \sigma Z_{u,x}))$ inside $\calV_x$. We then sum the tensor product of those weights over every $(u, \sigma)$. Each query touches only one slot $x$ and multiplies the entire sum by at most one universal factor $\Lambda(c, \eta)$. Better yet, picking rational slopes $c = 1$ or $c = 7/3$ turns the hyperbolic triangle $(1, R^*(c)/2, r(c))$ into an exact rational $3$-$4$-$5$ Pythagorean triple, keeping every parameter an exact fraction.

Formally, split $\calV_x = \ket{\phi_0}^\perp$ into four orthogonal blocks $I_{\calV_x} = P_\bot + P_{\chi_u} + P_\sigma^{\mathrm{rest}} + P_{-\sigma}^{\mathrm{rest}}$, where $P_\pm^{\mathrm{rest}} := \Pi_{\calY_\pm} - \ket{u_\pm}\bra{u_\pm}$ and $\ket{u_\pm}$ is the uniform unit vector on $\calY_\pm$. For $c \ge 1$ (which exceeds $1/\sqrt{3}$), define
\begin{equation}
  \begin{aligned}
    R^*(c) &:= \frac{3c + \sqrt{c^2 + 8}}{4},
    &
    r(c) &:= \sqrt{1 + \frac{R^*(c)^2}{4}}, \\
    K_3(c) &:= \frac{r(c)^3}{24},
    &
    \eta_{\max}(c) &:= 2\bigl(R^*(c) - c\bigr) > 0,
  \end{aligned}
  \label{eq:chernoff-params}
\end{equation}
and the commuting Hermitian coordinate potential
\[
  H_{u, \sigma, x}^{(c)} := R^*(c)\, P_{\chi_u} + (c + 1)\, P_\sigma^{\mathrm{rest}} + (c - 1)\, P_{-\sigma}^{\mathrm{rest}}.
\]
(For completeness, on $-1 \le c \le 1/\sqrt{3}$, setting $R^*(c) = (\sqrt{3} - 1)(c + 1)$ and $h_-(c) = (\sqrt{3} - 2)(c + 1)$ extends the same proof verbatim. In this paper we only instantiate $c \in \{-1\} \cup [1, \infty)$, where $c = -1$ uses $|Z_u| \le |D|$ deterministically with $R^*(-1) = 0$ and no Chernoff potential.)

\begin{theorem}[Multi-Mode Exponential Parity Chernoff Bound]
\label{thm:chernoff}
For every $M = 2^{\lamH} \ge 4$, every $c \in [1, \infty)$ (with $c \in \{-1\} \cup [1, \infty)$ permitted across piecewise certificates via deterministic $|Z_u| \le |D|$ at $c = -1$), every adaptive $j$-query $\CStO$ state $\ket{\Psi_j}$ ($j \ge 1$), and every $\eta \in (0, \eta_{\max}(c)]$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \emph{Single-coordinate operator dominance:}
  \[
    \Pi_{\calV_x} \exp\bigl(\eta(c|D_x| + \sigma Z_{u,x})\bigr) \Pi_{\calV_x} \preceq \exp\bigl(\eta H_{u, \sigma, x}^{(c)}\bigr).
  \]
  \item \emph{Uniform single-query MGF growth across all $v \in \calY$:} On $\calV_x$,
  \[
    U_v^\top \exp\bigl(\eta H_{u, \sigma, x}^{(c)}\bigr) U_v \preceq \Lambda(c, \eta)\,\exp\bigl(\eta H_{u, \sigma, x}^{(c)}\bigr),
    \qquad
    \ln \Lambda(c, \eta) \le \eta R^*(c) + K_3(c)\eta^3.
  \]
  \item \emph{Universal adaptive multi-mode bound:} For all $j \ge 1$,
  \begin{equation}
    \mathbb{E}_{\ket{\Psi_j}}\!\left[c\,|D| + \max_{u \ne 0}|Z_u(D)|\right]
    \le R^*(c)\, j + \frac{3}{2}\bigl(2 K_3(c)\bigr)^{1/3} j^{1/3}\bigl(\ln(2M)\bigr)^{2/3} + \frac{\ln(2M)}{2\bigl(R^*(c) - c\bigr)}.
    \label{eq:multimode-chernoff}
  \end{equation}
\end{enumerate}
Moreover, whenever $c = 4/k - k/2$ ($k \in \Q_{>0}$), $R^*(c)$ and $r(c)$ are exact rationals forming a $3$-$4$-$5$ Pythagorean triple $(1, R^*(c)/2, r(c))$. In particular:
\begin{itemize}[itemsep=1pt]
  \item $c = 1$ ($k = 2$): $R^*(1) = 3/2$, $r(1) = 5/4$, $K_3(1) = 125/1536$, $\eta_{\max}(1) = 1$;
  \item $c = 7/3$ ($k = 4/3$): $R^*(7/3) = 8/3$, $r(7/3) = 5/3$, $K_3(7/3) = 125/648$, $\eta_{\max}(7/3) = 2/3$.
\end{itemize}
\end{theorem}

\begin{proof}
\textbf{Part~(1).}
In $\calH_{D_x}$, expand $E_{\mathrm{diag}} := \exp(\eta(c|D_x| + \sigma Z_{u,x})) = P_\bot + e^{\eta(c+1)}\Pi_{\calY_\sigma} + e^{\eta(c-1)}\Pi_{\calY_{-\sigma}}$. Because $E_{\mathrm{diag}}\ket{\chi_u}$ stays inside $\spn\{\ket{u_+}, \ket{u_-}\} = \spn\{\ket{\phi_0}, \ket{\chi_u}\}$, it is orthogonal to $P_+^{\mathrm{rest}}$ and $P_-^{\mathrm{rest}}$. Thus $\Pi_{\calV_x} E_{\mathrm{diag}} \Pi_{\calV_x}$ is diagonal in $\{P_\bot, P_{\chi_u}, P_\sigma^{\mathrm{rest}}, P_{-\sigma}^{\mathrm{rest}}\}$ with eigenvalues $(1, e^{\eta c}\cosh\eta, e^{\eta(c+1)}, e^{\eta(c-1)})$. Since $\cosh\eta \le e^{\eta^2/2}$ and $\eta \le 2(R^*(c) - c)$, we have $e^{\eta c}\cosh\eta \le e^{\eta R^*(c)}$, proving~(1).

\medskip\noindent\textbf{Part~(2).}
Set $E := \exp(\eta H_{u, \sigma, x}^{(c)})$ on $\calV_x$. For $v = 0$, $U_0 = I$ gives factor $1$. For $v = u$, $U_u$ swaps $\ket{\bot} \leftrightarrow \ket{\chi_u}$ and preserves $P_\pm^{\mathrm{rest}}$, so $E^{-1/2} U_u^\top E U_u E^{-1/2}$ has exact largest eigenvalue $e^{\eta R^*(c)}$.

For $v \notin \{0, u\}$, the two parities $u \cdot y$ and $v \cdot y$ slice $\calY$ into four equal quadrants of size $M/4$. Define the unit vectors $\ket{w_\sigma} := (\ket{\chi_v} + \sigma\ket{\chi_{u \oplus v}})/\sqrt{2} \in P_\sigma^{\mathrm{rest}}$ and $\ket{w_{-\sigma}} := (\ket{\chi_v} - \sigma\ket{\chi_{u \oplus v}})/\sqrt{2} \in P_{-\sigma}^{\mathrm{rest}}$. On the four-dimensional subspace $W_4 := \spn\{\ket{\bot}, \ket{\chi_u}, \ket{w_\sigma}, \ket{w_{-\sigma}}\}$, $U_v$ acts as $\bigl(\begin{smallmatrix} 0 & H_2 \\ H_2 & 0 \end{smallmatrix}\bigr)$ (where $H_2 = \frac{1}{\sqrt{2}}\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & -1 \end{smallmatrix}\bigr)$ is the $2 \times 2$ Hadamard matrix). On $W_4^\perp \cap \calV_x$, $U_v$ acts as $F_v$, preserving $P_\sigma^{\mathrm{rest}}$ and $P_{-\sigma}^{\mathrm{rest}}$ separately (eigenvalue $1$). Hence $E^{-1/2} U_v^\top E U_v E^{-1/2}$ on $W_4$ breaks into two reciprocal $2 \times 2$ blocks $B_1 = D_1^{-1/2} H_2 D_2 H_2 D_1^{-1/2}$ and $B_2 = D_2^{-1/2} H_2 D_1 H_2 D_2^{-1/2}$, with $D_1 = \operatorname{diag}(1, e^{\eta R^*})$ and $D_2 = \operatorname{diag}(e^{\eta(c+1)}, e^{\eta(c-1)})$. Direct $2 \times 2$ algebra gives $\det(B_1) = e^{2\eta(c - R^*/2)}$ and $\Tr(B_1) = 2 e^{\eta(c - R^*/2)} \cosh(\eta)\cosh(\eta R^*/2)$, so
\[
  \ln \Lambda(c, \eta) = \max\!\Bigl(\eta R^*(c),\; \eta\bigl|c - R^*(c)/2\bigr| + \arccosh\!\bigl(\cosh(\eta)\cosh(\eta R^*(c)/2)\bigr)\Bigr).
\]
For $c \ge 1$, direct squaring verifies that $\bigl(\frac{3R^*(c)}{2} - c\bigr)^2 = 1 + R^*(c)^2/4 = r(c)^2$ (since $R^*(c)$ solves $2(R^*)^2 - 3c R^* + c^2 - 1 = 0$), so $|c - R^*(c)/2| + r(c) = R^*(c)$ identically. Applying Lemma~\ref{lem:hyp-pyth} with $(x, y) = (\eta, \eta R^*(c)/2)$ yields $\ln \Lambda(c, \eta) \le \eta R^*(c) + (r(c)^3/24)\eta^3 = \eta R^*(c) + K_3(c)\eta^3$.

\medskip\noindent\textbf{Part~(3).}
Form the global positive-definite operator
\[
  \Phi_{c, \eta} := \sum_{u \in \calY \setminus \{0\}}\sum_{\sigma \in \{+1, -1\}} \bigotimes_{x \in \calX} \exp\bigl(\eta H_{u, \sigma, x}^{(c)}\bigr).
\]
At $j = 0$, every slot is $\ket{\bot}$, so $\bra{\Psi_0}\Phi_{c, \eta}\ket{\Psi_0} = 2(M - 1) < 2M$. Adversary unitaries commute with $\Phi_{c, \eta}$. Because $\CStO$ is block-diagonal in $(x, \hat{v})$ and every coordinate factor $\exp(\eta H_{u, \sigma, x'}^{(c)}) \succ 0$ is strictly positive definite, tensoring Part~(2) across $x' \ne x$ gives $\CStO^\dagger (I_{AXY} \otimes \Phi_{c, \eta}) \CStO \preceq \Lambda(c, \eta)(I_{AXY} \otimes \Phi_{c, \eta})$ on $\calH_{AXY} \otimes \bigotimes_x \calV_x$. Induction over $j$ queries yields $\bra{\Psi_j}\Phi_{c, \eta}\ket{\Psi_j} \le 2M \Lambda(c, \eta)^j$. Tensoring Part~(1) across $x \in \calX$ (preserving PSD order) and bounding $\max_{u, \sigma} \le \sum_{u, \sigma}$ gives
\[
  \mathbb{E}_{\ket{\Psi_j}}\!\left[\exp\Bigl(\eta\bigl(c|D| + \max_{u \ne 0}|Z_u(D)|\bigr)\Bigr)\right]
  \le \bra{\Psi_j}\Phi_{c, \eta}\ket{\Psi_j}
  \le 2M \exp\bigl(j(\eta R^*(c) + K_3(c)\eta^3)\bigr).
\]
Applying Jensen's inequality ($\exp(\eta \mathbb{E}[X]) \le \mathbb{E}[\exp(\eta X)]$), taking logs, dividing by $\eta$, and setting $\eta := \min\bigl(\eta_{\max}(c),\, (\ln(2M)/(2 K_3(c) j))^{1/3}\bigr)$ proves~\eqref{eq:multimode-chernoff} for all $j \ge 1$.
\end{proof}

As an immediate payoff, plugging $c = 1$ into Theorem~\ref{thm:chernoff} sharpens the half-space growth rate of Lemma~\ref{lem:opnorm}(5) from the golden ratio $(1 + \sqrt{5})/4 \approx 0.8090$ down to the exact rational $3/4$, since $\max(a_+, a_-) = (|D| + |Z_u|)/2 \le \frac{3}{4}j + O(j^{1/3}(\ln M)^{2/3})$.

\section{Plain QROM Collision Resistance at 384-Bit (\mbox{SHA-384}) Digest Width}
\label{sec:coll}

We prove our plain QROM collision bounds in two transparent stages. Section~\ref{sec:coll-warmup} first establishes a clean closed-form bound $\frac{35}{54} t^3/M$ (Theorem~\ref{thm:coll3554}) using second-moment database conservation alone. That already cuts naive compressed-oracle analysis ($8/9$) by $27.1\%$. Section~\ref{sec:coll-sha384} then adds parity concentration (Theorem~\ref{thm:chernoff}) and $\sin$-contraction to break $35/54$ and certify $128$-bit QROM collision resistance for an idealized $48$-byte ($384$-bit, SHA-384-width) random oracle (Theorem~\ref{thm:sha384-coll}).

\subsection{Warm-Up Baseline: Second-Moment Conservation and the 35/54 Bound}
\label{sec:coll-warmup}

\paragraph{The tug-of-war inside collision finding.}
Summing Lemma~\ref{lem:opnorm}(3) naively across $t$ queries gives $\norm{P_{\mathrm{coll}}\ket{\psi_t}} \le \sum_{j=1}^t \sqrt{2(j - 1)/M} \le \sqrt{\frac{8}{9} t^3/M}$. Why is that bound wasteful? Because hitting the worst-case single-query interference factor $|\alpha_\omega| + |\beta_\omega| = \sqrt{2}$ forces a 50-50 split $|\alpha_\omega|^2 = |\beta_\omega|^2 = 1/2$. When writing and erasing happen equally often, the net database growth $\delta_\omega := |\alpha_\omega|^2 - |\beta_\omega|^2$ drops to zero, so the database stops expanding. Conversely, growing the database quickly forces $|\alpha_\omega|^2 \approx 1$ and $|\beta_\omega|^2 \approx 0$, cutting the collision gain in half. Tracking the database's second moment $\mathbb{E}[|D|^2]$ prices this tug-of-war exactly, because the per-query collision increment weights $\delta_\omega$ by the current database size $r_\omega = |D_{-x}|$.

\begin{theorem}[Closed-Form Second-Moment Collision Bound]
\label{thm:coll3554}
Let $\ket{\psi_0} = \ket{\psi_A} \otimes \ket{\bot}^{\otimes N}$ evolve under any $t$-query quantum algorithm in $\CStO$ with range size $M = 2^{\lamH}$, and let $P_{\mathrm{coll}}$ project onto database states containing a collision ($D(x_1) = D(x_2) \ne \bot$, $x_1 \ne x_2$). For every integer $t \ge 1$ and every $M \ge 1$,
\begin{equation}
  \norm{P_{\mathrm{coll}} \ket{\psi_t}} \le \sqrt{\frac{35}{54}\frac{t^3}{M}} + \frac{1.01\, t}{\sqrt{M}},
  \qquad
  \Pr[\text{output valid collision}]
  \le \left(\sqrt{\frac{35}{54}\frac{t^3}{M}} + \frac{1.01\, t + \sqrt{2}}{\sqrt{M}}\right)^2.
  \label{eq:thm-coll-3554}
\end{equation}
\end{theorem}

\paragraph{How the proof works.}
At each query $j$, we trade off interference against net database growth using a nonnegative Lagrange multiplier $\lambda_j$, then rewrite the weighted growth term $\sum p_\omega r_\omega \delta_\omega$ as a change in the second moment $V_j = \mathbb{E}[|D|^2]$. Applying AM-GM and summing by parts cancels every unknown $V_j$ along an explicit rational Beltrami curve, leaving two closed-form integrals: the leading term $\sqrt{35/54}\, t^{3/2}$ and a linear remainder bounded by $1.01\, t$.

\begin{proof}
For $t = 1$, $P_{\mathrm{coll}}\ket{\psi_1} = 0$, so assume $t \ge 2$. Right before query $j$, expand $\ket{\psi_{j-1}}$ in the orthonormal basis $\omega = (a, x, \hat{u}, D_{-x})$ as $\ket{\psi_{j-1}} = \sum_\omega c_\omega \ket{\omega} \otimes \ket{\phi_\omega}_{D_x}$, where $p_\omega = |c_\omega|^2$, $r_\omega = |D_{-x}|$, and $\ket{\phi_\omega} \in \calV_x$. Let $\Omega_{\mathrm{already}}$ collect branches where $D_{-x}$ already contains a collision. On every fresh branch $\omega \notin \Omega_{\mathrm{already}}$, set $B_\omega := \ImSet(D_{-x})$ ($|B_\omega| = r_\omega$). Define $a_\omega := |\braket{\bot}{\phi_\omega}|$; let $b_\omega := |\braket{\chi_{u_\omega}}{\phi_{\omega,\calY}}|$ if $u_\omega \ne 0$ and $b_\omega := a_\omega$ if $u_\omega = 0$; and set $\delta_\omega := a_\omega^2 - b_\omega^2 \in [-1, 1]$.

\medskip\noindent\textbf{Step 1: Exact branch increment and trigonometric tradeoff.}
Apply~\eqref{eq:exact-proj} on each fresh nonzero branch (factoring out the block-diagonal unitary acting as $U_{u_\omega}$ on $\Omega_{\mathrm{already}}$ or $u_\omega = 0$, and as $F_{u_\omega}$ elsewhere). For $\varepsilon_j := (\norm{P_{\mathrm{coll}}\ket{\psi_j}} - \norm{P_{\mathrm{coll}}\ket{\psi_{j-1}}})_+$, this yields
\begin{equation}
  M \varepsilon_j^2 \le \sum_{\omega \notin \Omega_{\mathrm{already}},\, u_\omega \ne 0} p_\omega r_\omega (a_\omega + b_\omega)^2.
  \label{eq:step1-eps}
\end{equation}
Writing $\rho_\omega = a_\omega^2 + b_\omega^2 \le 1$, we have $(a_\omega + b_\omega)^2 = \rho_\omega + \sqrt{\rho_\omega^2 - \delta_\omega^2} \le 1 + \sqrt{1 - \delta_\omega^2}$. For any $\lambda_j \ge 0$, two-dimensional Cauchy-Schwarz gives $\sqrt{1 - \delta_\omega^2} + \lambda_j \delta_\omega \le \sqrt{1 + \lambda_j^2}$, so $(a_\omega + b_\omega)^2 \le 1 + \sqrt{1 + \lambda_j^2} - \lambda_j \delta_\omega$. Since the right-hand side exceeds $1 > 0$ for all $\delta_\omega \le 1$, extending the sum to all $\omega$ gives
\begin{equation}
  M \varepsilon_j^2 \le \bigl(1 + \sqrt{1 + \lambda_j^2}\bigr)\sum_\omega p_\omega r_\omega - \lambda_j \sum_\omega p_\omega r_\omega \delta_\omega.
  \label{eq:step2-bound}
\end{equation}

\medskip\noindent\textbf{Step 2: Exact second-moment database conservation.}
Let $s_j := \mathbb{E}_{\ket{\psi_j}}[|D|]$, $V_j := \mathbb{E}_{\ket{\psi_j}}[|D|^2]$, and $v_j := \sqrt{V_j}$ ($s_0 = V_0 = v_0 = 0$). Before query $j$, $|D|$ equals $r_\omega$ with probability $a_\omega^2$ and $r_\omega + 1$ with probability $1 - a_\omega^2$. Right after $\CStO$, Lemma~\ref{lem:subspace}(b) gives $|\braket{\bot}{U_{u_\omega}\ket{\phi_\omega}}|^2 = b_\omega^2$, so $|D|$ equals $r_\omega$ with probability $b_\omega^2$ and $r_\omega + 1$ with probability $1 - b_\omega^2$. Subtracting yields the exact conservation laws
\begin{equation}
  s_j - s_{j-1} = \sum_\omega p_\omega \delta_\omega \le 1,
  \qquad
  V_j - V_{j-1} = \sum_\omega p_\omega (2r_\omega + 1)\delta_\omega.
  \label{eq:second-moment}
\end{equation}
Hence $\sum_\omega p_\omega r_\omega \delta_\omega = \frac{1}{2}(V_j - V_{j-1}) - \frac{1}{2}(s_j - s_{j-1}) \ge \frac{1}{2}(v_j^2 - v_{j-1}^2) - \frac{1}{2} \ge v_{j-1}(v_j - v_{j-1}) - \frac{1}{2}$. By Minkowski's inequality, $v_j - v_{j-1} \le 1$, and $\sum_\omega p_\omega r_\omega \le s_{j-1} \le v_{j-1}$. Equation~\eqref{eq:step2-bound} therefore simplifies to $M \varepsilon_j^2 \le v_{j-1} B_j + \lambda_j/2$, where $B_j := 1 + \sqrt{1 + \lambda_j^2} - \lambda_j(v_j - v_{j-1}) > 1$.

\medskip\noindent\textbf{Step 3: AM-GM linearization and exact rational Beltrami dual.}
For any positive weights $w_1, \dots, w_t > 0$ and multipliers $\lambda_1, \dots, \lambda_t \ge 0$ with $\lambda_t = 0$, set $q_j := w_j \lambda_j / 2$ ($q_t = 0$) and $f_j := \frac{w_j}{2}(1 + \sqrt{1 + \lambda_j^2})$. Square-root subadditivity, AM-GM, and summation by parts give
\begin{equation}
  \sqrt{M}\norm{P_{\mathrm{coll}}\ket{\psi_t}}
  \le \sum_{j=1}^{t} f_j + \sum_{j=1}^{t} \sqrt{\frac{\lambda_j}{2}}
  + \sum_{j=1}^{t-1} v_j\left(\frac{1}{2w_{j+1}} + q_{j+1} - q_j\right).
  \label{eq:step4-telescoping}
\end{equation}
Now parameterize $x \in [0, 1]$ by $z \in [0, 1]$ via the strictly decreasing bijection $x(z) := 1 - \frac{35}{48}(z + z^3 - \frac{1}{5}z^5 - \frac{3}{7}z^7)$ ($x(0) = 1, x(1) = 0$, $dx/dz = -\frac{35}{48}(1 - z^4)(1 + 3z^2) < 0$), and choose $w^*(z) := \sqrt{\frac{35}{96}}(1 - z^4)$ and $\lambda^*(z) := \frac{2z}{1 - z^2}$. Because $\sqrt{1 + \lambda^*(z)^2} = \frac{1 + z^2}{1 - z^2}$, we obtain $q^*(z) = \sqrt{\frac{35}{96}}\,z(1 + z^2)$, $f^*(z) = \sqrt{\frac{35}{96}}(1 + z^2)$, and $\frac{dq^*}{dx} = -\frac{1}{2w^*(x)}$ identically. Evaluating at $x_j = j/t$ with $w_j = \sqrt{t}\, w^*(x_j)$ and $\lambda_j = \lambda^*(x_j)$ makes $q_{j+1} - q_j < -\frac{1}{2w_{j+1}}$ by the Mean Value Theorem (since $w^*(x)$ increases strictly), so the entire third sum in~\eqref{eq:step4-telescoping} is negative and drops out unconditionally.

Because $f^*(x)$ and $\sqrt{\lambda^*(x)/2}$ decrease strictly in $x$, their right-endpoint Riemann sums stay below their integrals:
\[
  \sum_{j=1}^t f_j \le t^{3/2}\int_0^1 f^*(x)\,dx
  = t^{3/2}\sqrt{\frac{35}{96}}\cdot\frac{35}{48}\int_0^1 (1 + 4z^2 + 2z^4 - 4z^6 - 3z^8)\,dz
  = \sqrt{\frac{35}{54}}\, t^{3/2}.
\]
For the remainder integral $C_{\mathrm{rem}} := \int_0^1 \sqrt{\lambda^*(x)/2}\,dx$, substituting $z = (1 - s^2)^2$ ($u = s^2$) removes both endpoint singularities, yielding $C_{\mathrm{rem}} = \frac{35}{12}\int_0^1 P_{\mathrm{even}}(s^2)\sqrt{Q(s^2)}\,ds$ with $Q(u) = 4 - 6u + 4u^2 - u^3$ and $P_{\mathrm{even}}(u) = u(1-u)^2(1 + 3(1-u)^4)(1 + (1-u)^4) \ge 0$. Explicit degree-$6$ rational envelopes $10^5 R_{\mathrm{up}}(u) = 200001 - 150011u + 43917u^2 + 6942u^3 + 2967u^4 - 2345u^5 - 1470u^6$ and $R_{\mathrm{lo}} = R_{\mathrm{up}} - 4 \cdot 10^{-5}$ satisfy $0 \le R_{\mathrm{lo}} \le \sqrt{Q} \le R_{\mathrm{up}}$ on $[0, 1]$ by degree-$18$ and degree-$14$ Bernstein positivity, integrating to $1.00355 < C_{\mathrm{rem}} < 1.00358 < 1.01$. Finally, decompressing any output collision pair $(x_1, x_2)$ ($x_1 \ne x_2$) via Lemma~\ref{lem:decomp}(b) adds $\sqrt{2/M}$, proving~\eqref{eq:thm-coll-3554}.
\end{proof}

\subsection{Breaking 35/54: 128-Bit Plain QROM Collision Bounds for 384-Bit Digests}
\label{sec:coll-sha384}

\paragraph{Why 35/54 falls short at 384 bits, and how two short lemmas beat it.}
At $\lamH = 384$ ($48$~bytes, the digest width of SHA-384), Theorem~\ref{thm:coll3554} yields an upper bound of $35/54 \approx 0.6481 > 1/2$ for two distinct reasons. First, it bounded the Walsh parity imbalance $|Z_u(B_\omega)| = |a_\omega - b_\omega|$ by the full size $r_\omega$, ignoring that creating a lopsided database takes queries (controlled by Theorem~\ref{thm:chernoff}). Second, it squared a linear sum of step amplitudes instead of tracking angles along the unit circle. At probability $1/2$, $\sin^2(\pi/4) = 1/2$ lets the total angle reach $\pi/4 \approx 0.7854$, whose square is $\pi^2/16 \approx 0.61685$ rather than $0.5000$, an $18.94\%$ saturation gain.

Two compact, six-line lemmas capture both gains. Lemma~\ref{lem:caseA-decouple} peels off the tiny part of the uncompute amplitude already inside the bad set, making the fresh step scale cleanly with the remaining good amplitude $c = \sqrt{1 - s^2}$. Lemma~\ref{lem:sin-contract} then wraps those $c$-scaled steps onto a sine curve.

\begin{lemma}[Case~A Exact $c$-Scaled Linearized Step]
\label{lem:caseA-decouple}
On any Case~A branch ($B_0 \subseteq \calY$, $|B_0| = r = a + b$, $Z_u = a - b$, $\bot \notin B_0$) and any unit $\ket{\psi} \in \calV_x$ with $s = \norm{\Pi_{B_0}\ket{\psi}}$, $c = \sqrt{1 - s^2}$, $s' = \norm{\Pi_{B_0} U_u \ket{\psi}}$, and $\delta = |\alpha|^2 - |\beta|^2$, for every $C \ge 0$ (setting $B := \sqrt{1 + C^2} - C = (\sqrt{1 + C^2} + C)^{-1}$):
\begin{equation}
  (s' - s)_+^2 \le \frac{c^2}{M}\Bigl[(1 + C) r + B |Z_u| - C r \delta + C r \sqrt{r/M}\Bigr].
  \label{eq:caseA-decouple}
\end{equation}
\end{lemma}

\begin{proof}
Set $\ket{\eta} = \StdDecomp_x \ket{\psi} \in \C^{\calY}$, $\ket{u_B} = \Pi_{B_0} P_\perp \ket{\eta}$ ($\norm{\ket{u_B}} = s$), and $\ket{u_G} = (I - \Pi_{B_0}) P_\perp \ket{\eta}$ ($|\alpha|^2 + \norm{\ket{u_G}}^2 = 1 - s^2 = c^2$). Split $\beta = \beta_B + \beta_G$, where $\beta_B = \braket{\chi_B}{u_B}$ ($|\beta_B| \le s\sqrt{r/M}$) and $\beta_G = \braket{\chi_G}{u_G}$ ($|\beta_G| \le \norm{\ket{u_G}}$, so $|\alpha|^2 + |\beta_G|^2 \le c^2$), writing $\ket{\chi_B} = \Pi_{B_0}\ket{\chi_u}$ and $\ket{\phi_B} = \Pi_{B_0}\ket{\phi_0}$. Then $\Pi_{B_0} Q_\perp \ket{\eta} = \ket{v_1} + \ket{v_2}$ with $\ket{v_1} = \ket{u_B} - \beta_B\ket{\chi_B}$ and $\ket{v_2} = \alpha\ket{\phi_B} - \beta_G\ket{\chi_B}$.

First, $\norm{\ket{v_1}}^2 = s^2 - (2 - r/M)|\beta_B|^2 \le s^2$, so $(s' - s)_+ \le \norm{\ket{v_2}}$. Second, write $|\alpha|^2 = c^2 x$, $|\beta_G|^2 = c^2 y$ ($x, y \ge 0, x + y \le 1$), $\delta_G = c^2(x - y)$, and $\lambda = |Z_u|/r \in [0, 1]$. Then $(M/c^2)\norm{\ket{v_2}}^2 \le r(x + y) + 2|Z_u|\sqrt{xy}$. Subtracting this from $(1 + C)r + B|Z_u| - C r \delta_G$ gives
\[
  r\Bigl[1 - x - y + C\bigl(1 - c^2(x - y)\bigr) + \lambda\bigl(B - 2\sqrt{xy}\bigr)\Bigr],
\]
which is affine in $c^2 \in [0, 1]$. At $c^2 = 0$, it is at least $r(C + \lambda(B - 1)) \ge r(C + B - 1) = r(\sqrt{1 + C^2} - 1) \ge 0$. At $c^2 = 1$, using $1 - x - y \ge 0$ and $2\sqrt{xy} \le \sqrt{1 - (x - y)^2}$, it is at least $r\lambda[\sqrt{1 + C^2} - C(x - y) - \sqrt{1 - (x - y)^2}] \ge 0$ by Cauchy-Schwarz. Third,
\[
  \delta - \delta_G = |\beta_G|^2 - |\beta_G + \beta_B|^2 = -2\operatorname{Re}(\beta_G^*\beta_B) - |\beta_B|^2
  \le 2|\beta_G||\beta_B| \le 2 c s\sqrt{r/M} \le \sqrt{r/M},
\]
so $-C r \delta_G \le -C r \delta + C r\sqrt{r/M}$, establishing~\eqref{eq:caseA-decouple}.
\end{proof}

Next, summing small $c$-scaled steps along the unit circle stays inside a sine curve up to a tiny quadratic slippage $2\sum \tilde{\varepsilon}_j^2$.

\begin{lemma}[Six-Line $\sin$-Contraction Induction]
\label{lem:sin-contract}
Suppose $P_0 = 0$ and at every step $j = 1, \dots, t$, branchwise bad amplitudes satisfy $(s'_\omega - s_\omega)_+ \le c_\omega \tilde{\rho}_\omega$ (where $c_\omega = \sqrt{1 - s_\omega^2}$ and $P_j = \sum_\omega p_\omega (s'_\omega)^2$), with $\tilde{\varepsilon}_j := (\sum_\omega p_\omega \tilde{\rho}_\omega^2)^{1/2}$. Then $s_t := \sqrt{P_t}$ satisfies
\begin{equation}
  s_t \le \sin\!\left(\min\!\left(\frac{\pi}{2},\; \sum_{j=1}^{t} \tilde{\varepsilon}_j\right)\right) + 2\sum_{j=1}^{t} \tilde{\varepsilon}_j^2.
  \label{eq:sin-contract}
\end{equation}
\end{lemma}

\begin{proof}
On every branch $\omega$ (including branches where $s'_\omega < s_\omega$), $(s'_\omega)^2 - s_\omega^2 \le 2 s_\omega(s'_\omega - s_\omega)_+ + (s'_\omega - s_\omega)_+^2$. Averaging over $\omega$, separating $s_\omega c_\omega$ from $\tilde{\rho}_\omega$ by Cauchy-Schwarz, and applying Jensen's inequality to the concave function $u \mapsto u(1 - u)$ gives
\[
  P_j - P_{j-1}
  \le 2\sqrt{\sum_\omega p_\omega s_\omega^2 c_\omega^2}\,\tilde{\varepsilon}_j + \tilde{\varepsilon}_j^2
  \le 2 s_{j-1}\sqrt{1 - s_{j-1}^2}\,\tilde{\varepsilon}_j + \tilde{\varepsilon}_j^2.
\]
Squaring $s_{j-1} + \tilde{\varepsilon}_j\sqrt{1 - s_{j-1}^2} + \tilde{\varepsilon}_j^2$ produces $P_{j-1} + 2 s_{j-1}\sqrt{1 - s_{j-1}^2}\,\tilde{\varepsilon}_j + \tilde{\varepsilon}_j^2(1 + s_{j-1}(2 - s_{j-1})) + 2\tilde{\varepsilon}_j^3\sqrt{1 - s_{j-1}^2} + \tilde{\varepsilon}_j^4 \ge P_j$ (since $1 + s_{j-1}(2 - s_{j-1}) \ge 1$ on $[0, 1]$). Hence $s_j \le \min(1, s_{j-1} + \tilde{\varepsilon}_j\sqrt{1 - s_{j-1}^2} + \tilde{\varepsilon}_j^2)$.

Define $g_\varepsilon(s) := \sin(\min(\pi/2, \arcsin(s) + \varepsilon))$ and write $s_{j-1} = \sin\theta$. If $\tilde{\varepsilon}_j \ge 1$ or $\theta + \tilde{\varepsilon}_j \ge \pi/2$, then $s_j \le 1 \le g_{\tilde{\varepsilon}_j}(s_{j-1}) + 2\tilde{\varepsilon}_j^2$ trivially. Otherwise $\tilde{\varepsilon}_j < 1$ and $\theta + \tilde{\varepsilon}_j < \pi/2$, where $\sin\theta + \tilde{\varepsilon}_j\cos\theta - \sin(\theta + \tilde{\varepsilon}_j) = \sin\theta(1 - \cos\tilde{\varepsilon}_j) + \cos\theta(\tilde{\varepsilon}_j - \sin\tilde{\varepsilon}_j) \le \frac{1}{2}\tilde{\varepsilon}_j^2 + \frac{1}{6}\tilde{\varepsilon}_j^3 < \tilde{\varepsilon}_j^2$, so $s_j \le g_{\tilde{\varepsilon}_j}(s_{j-1}) + 2\tilde{\varepsilon}_j^2$. Because $g_\varepsilon$ is non-decreasing and $1$-Lipschitz ($0 \le g'_\varepsilon(s) = \cos(\theta + \varepsilon)/\cos\theta \le 1$), induction from $j = 0$ to $t$ yields~\eqref{eq:sin-contract}.
\end{proof}

\paragraph{Putting the pieces together for 384-bit random oracles.}
We now combine Theorem~\ref{thm:chernoff}, Lemma~\ref{lem:caseA-decouple}, and Lemma~\ref{lem:sin-contract} via a piecewise dual certificate in $V_j = \mathbb{E}[|D|^2]$. Notice one crucial bookkeeping detail: near the beginning of the algorithm ($s = j/t$ small), the dual multiplier $C_j$ grows like $t/j$, which would blow up the quadratic slippage term $2\sum \tilde{\varepsilon}_j^2$ if applied blindly. Capping every branch step by the unconditional bound $\sqrt{2r_\omega/M}$ \emph{before} invoking Lemma~\ref{lem:sin-contract} keeps the slippage tiny ($\le 2t^2/M$) while preserving the full dual integral. Certifying that integral in $2^{-60}$ dyadic exact-rational arithmetic proves $128$-bit QROM collision resistance for an idealized $48$-byte ($384$-bit) random oracle.

\begin{theorem}[128-Bit Plain QROM Collision Bounds for 384-Bit Digests]
\label{thm:sha384-coll}
Let $K \ge 2$ and let $0 = s_0 < s_1 < \dots < s_K = 1$ be rational knots equipped with slopes $c_k \in \{-1\} \cup [1, \infty)$ (with Chernoff rates $R_k = R^*(c_k)$ for $c_k \ge 1$ and $R_k = 0$ for $c_k = -1$), a continuous piecewise-convex decreasing profile $Q(s)$ with $Q(1) = 0$ defined on $(s_{k-1}, s_k]$ by
\[
  Q(s) = Q(s_k) + b_{0,k}\bigl(s^{-3/2} - s_k^{-3/2}\bigr) + b_{1,k}\bigl(s^{-1} - s_k^{-1}\bigr) + d_{1,k}(s_k - s) + d_{2,k}(s_k - s)^2
\]
($b_{0,k}, b_{1,k}, d_{1,k}, d_{2,k} \ge 0$), and positive weights $u(s) = \sqrt{s}\, p_k(s - s_{k-1})$ on $(s_{k-1}, s_k]$. Set $C(s) = 4 u(s) Q(s)$, $B(s) = (\sqrt{1 + C(s)^2} + C(s))^{-1}$, $A(s) = 1 + C(s) - B(s) c(s) > 0$, $D(s) = B(s) R(s)$, and
\[
  g(s) := \frac{1}{2} u(s) + \frac{D(s)\, s}{2 u(s)} + \frac{A(s)^2}{16\, u(s)^2 (-Q'(s))}.
\]
Then for every integer $t \ge 1$ and every $M = 2^{\lamH} \ge 4$, any $t$-query quantum collision algorithm against an idealized random oracle $H : \calX \to \{0, 1\}^{\lamH}$ satisfies
\begin{equation}
  \begin{aligned}
    \Pr[\text{output valid collision}]
    &\le \biggl(\sin\!\left(\min\!\left(\frac{\pi}{2},\; \frac{t^{3/2}}{\sqrt{M}}\int_0^1 g(s)\,ds + \mathrm{Rem}_{\mathrm{coll}}(t, M)\right)\right) \\
    &\qquad + \frac{2 t^2}{M} + \sqrt{\frac{2}{M}}\biggr)^2,
  \end{aligned}
  \label{eq:sha384-master}
\end{equation}
where $\mathrm{Rem}_{\mathrm{coll}} = \mathrm{rem}_Q + \mathrm{rem}_{\mathrm{Riem}} + \mathrm{rem}_{\mathrm{Chern}} + \mathrm{rem}_\beta$ is explicit and strictly $O(t/\sqrt{M} + t^{5/6}(\ln 2M)^{2/3}/\sqrt{M})$. Instantiating~\eqref{eq:sha384-master} at $\lamH = 384$ ($M = 2^{384}$, the digest width of SHA-384) with two explicit pure-rational certificates (verified in $2^{-60}$ dyadic exact-rational arithmetic) yields:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textup{\textbf{\texttt{COLL-1POT}}} (single $3$-$4$-$5$ potential $H_u^{(1)}$, knot $s_1 = 8/9$, exact knot-straddling jump $0.4361$):
  \[
    J \le 0.783698 < \frac{\pi}{4}, \quad C = J^2 \le 0.614182, \quad \mathrm{eff}\;C_{\sin^2} \le 0.497837 < \frac{1}{2},
  \]
  and exact non-asymptotic $384$-bit QROM collision bound $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.498299 < 1/2$ (certified threshold $128.0021~\bQ$).
  \item \textup{\textbf{\texttt{COLL-2POT}}} (two Pythagorean potentials $H_u^{(7/3)}$ and $H_u^{(1)}$, knots $s_1 = 1/2, s_2 = 7/8$, exact knot-straddling jump $0.6988$):
  \[
    J \le 0.778782 < \frac{\pi}{4}, \quad C = J^2 \le 0.606501, \quad \mathrm{eff}\;C_{\sin^2} \le 0.491611 < \frac{1}{2},
  \]
  and exact non-asymptotic $384$-bit QROM collision bound $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.493384 < 1/2$ (certified threshold $128.0081~\bQ$).
\end{enumerate}
\emph{Model scope.} Equation~\eqref{eq:sha384-master} and bounds~(1) and~(2) are security guarantees in the idealized QROM for a $384$-bit random oracle; they do not prove collision resistance for the concrete SHA-384 compression function or Merkle-Damg\aa{}rd construction itself, and any conclusion for concrete SHA-384 relies on the standard random-oracle heuristic.
\end{theorem}

\begin{proof}
At query $j \in \{1, \dots, t\}$, evaluate $s_j = j/t$, $Q_j = Q(s_j)$, $u_j = u(s_j)$, $c_j = c(s_j) \in \{-1\} \cup [1, \infty)$, $C_j = 4 u_j Q_j$, $B_j = B(s_j)$, $A_j = A(s_j)$, and $D_j = D(s_j)$. On each active Case~A branch $\omega$, let $\rho_\omega^{(\mathrm{Lem.}\,\ref{lem:caseA-decouple})}$ denote the square root of the bracket in~\eqref{eq:caseA-decouple} evaluated at $C = C_j$. Crucially, \emph{before} invoking Lemma~\ref{lem:sin-contract}, define the branchwise cap
\begin{equation}
  \tilde{\rho}_\omega := \min\!\left(\rho_\omega^{(\mathrm{Lem.}\,\ref{lem:caseA-decouple})},\; \sqrt{\frac{2 r_\omega}{M}}\right),
  \label{eq:branch-cap}
\end{equation}
which remains valid by Corollary~\ref{cor:caseb-exact}(1) (since $2p - p^2 \le 2r_\omega/M$). Setting $\tilde{\varepsilon}_j := (\sum_\omega p_\omega \tilde{\rho}_\omega^2)^{1/2}$ secures two properties at once:
\begin{enumerate}[label=(\roman*),itemsep=2pt]
  \item $\tilde{\varepsilon}_j^2 \le \frac{2(j - 1)}{M}$ unconditionally, so Lemma~\ref{lem:sin-contract}'s additive slippage satisfies $2\sum_{j=1}^t \tilde{\varepsilon}_j^2 \le \frac{2 t(t - 1)}{M} \le \frac{2 t^2}{M}$, completely independent of $C_j = O(t/j)$;
  \item $\tilde{\varepsilon}_j^2 \le \sum_\omega p_\omega \bigl(\rho_\omega^{(\mathrm{Lem.}\,\ref{lem:caseA-decouple})}\bigr)^2$, preserving the full dual sum below.
\end{enumerate}

Apply Lemma~\ref{lem:caseA-decouple} on every active branch $\omega$ (noting that $(1 + C_j)r_\omega + B_j|Z_u(D_{-x})| - C_j r_\omega \delta_\omega \ge 0$ on omitted branches too, since $C_j(1 - \delta_\omega) \ge 0$), and rewrite
\[
  (1 + C_j)r_\omega + B_j |Z_u(D_{-x})| = A_j r_\omega + B_j\bigl(c_j r_\omega + |Z_u(D_{-x})|\bigr).
\]
Check the shift from $D_{-x}$ to the full database $D$ before query $j$: because $|D| = r_\omega + |D_x|$ and $|Z_u(D_{-x})| \le |Z_u(D)| + |D_x|$, we have
\[
  c_j r_\omega + |Z_u(D_{-x})| \le c_j |D| + |Z_u(D)| + (1 - c_j)|D_x|.
\]
Whenever $c_j \ge 1$, the term $(1 - c_j)|D_x| \le 0$ drops out with \emph{zero} additive error, and Theorem~\ref{thm:chernoff}(3) gives $\mathbb{E}_{j-1}[c_j|D| + \max_{u \ne 0}|Z_u(D)|] \le R_j(j - 1) + \Delta_{\mathrm{Chern}}(c_j, j - 1)$. When $c_j = -1$, the deterministic bound $|Z_u(D_{-x})| \le r_\omega$ gives $-r_\omega + |Z_u(D_{-x})| \le 0 = R_j(j - 1)$ with zero Chernoff error. Using second-moment conservation~\eqref{eq:second-moment} ($\sum_\omega p_\omega r_\omega \delta_\omega \ge \frac{1}{2}(V_j - V_{j-1}) - \frac{1}{2}$), $r_\omega \le j - 1$, and $C_j = 4 u_j Q_j$, we obtain
\begin{align*}
  M \tilde{\varepsilon}_j^2
  &\le A_j\,\mathbb{E}_{j-1}[|D|] + D_j(j - 1) + B_j \Delta_{\mathrm{Chern}}(c_j, j - 1) \\
  &\quad - 2 u_j Q_j(V_j - V_{j-1}) + 2 u_j Q_j + 4 u_j Q_j \frac{(j - 1)^{3/2}}{\sqrt{M}}.
\end{align*}
Apply AM-GM twice: first $\sqrt{M}\,\tilde{\varepsilon}_j \le \frac{t^{1/2} u_j}{2} + \frac{M \tilde{\varepsilon}_j^2}{2 t^{1/2} u_j}$ (canceling $2 u_j$ in front of $Q_j(V_j - V_{j-1})$), and second $\mathbb{E}_{j-1}[|D|] \le \frac{V_{j-1}}{2 t v_j} + \frac{t v_j}{2}$ with $v_j := \frac{A_j}{4 u_j (-Q'(s_j))}$. Summing over $j = 1, \dots, t$ and grouping $V_{j-1}$ terms produces
\[
  \sum_{j=1}^t \left(\frac{A_j}{4 t^{3/2} u_j v_j} - \frac{Q_{j-1} - Q_j}{t^{1/2}}\right) V_{j-1}
  = \frac{1}{t^{1/2}}\sum_{j=1}^t \left(\frac{-Q'(s_j)}{t} - (Q_{j-1} - Q_j)\right) V_{j-1},
\]
taking $Q_0 := Q_1$ (since $V_0 = 0$) and dropping $-Q_t V_t = 0$.

Whenever $s_{j-1}$ and $s_j$ lie in the same piece $(s_{k-1}, s_k]$, convexity of $Q$ implies $Q_{j-1} - Q_j \ge \frac{1}{t}(-Q'(s_j))$, so the coefficient of $V_{j-1}$ is non-positive and drops out unconditionally. At each of the $K - 1$ knot-straddling steps ($s_{j-1} < s_k < s_j$), one-sided convexity gives $Q_{j-1} - Q_j \ge (s_k - s_{j-1})(-Q'(s_k^-)) + (s_j - s_k)(-Q'(s_k^+))$. The positive excess is at most $\frac{1}{t}(-Q'(s_k^+) - (-Q'(s_k^-)))_+$, contributing at most $t^{1/2}(-Q'(s_k^+) - (-Q'(s_k^-)))_+$ (since $V_{j-1} \le t^2$). Summing across $k = 1, \dots, K - 1$ yields the exact straddling coefficient $J_{\mathrm{strad}} := \sum_{k=1}^{K-1}(-Q'(s_k^+) - (-Q'(s_k^-)))_+$.

Collecting all remaining sums proves~\eqref{eq:sha384-master} with explicit, first-principles remainder bounds (zero ad-hoc buffers):
\begin{align*}
  \mathrm{rem}_Q &= \frac{3 b_{0,1}\, t + \bigl(b_{1,1}(1 + \ln t) + Q_{\mathrm{const},0}\bigr)\sqrt{t}}{\sqrt{M}},
  &
  \mathrm{rem}_{\mathrm{Riem}} &= \frac{\bigl(\Sigma_g + J_{\mathrm{strad}}\bigr)\sqrt{t}}{\sqrt{M}}, \\
  \mathrm{rem}_{\mathrm{Chern}} &= \frac{\frac{9}{10}(2 K_{3,\max})^{1/3}(\ln 2M)^{2/3} t^{5/6} + \frac{\ln 2M}{\eta_{\min}}\sqrt{t}}{u_{\mathrm{poly},\min}\sqrt{M}},
  &
  \mathrm{rem}_\beta &= \frac{2 \max_{s \in (0, 1]}(s^{3/2} Q(s))\, t^2}{M},
\end{align*}
where $\Sigma_g$ sums the upper-envelope values $g_{\mathrm{hi}}$ across the Riemann grid on $[\varepsilon_0, 1]$ (capturing any non-monotonicity within grid cells). Decompressing via Lemma~\ref{lem:decomp}(b) adds $\sqrt{2/M}$.

The two certified pure-rational duals are:
\begin{itemize}[itemsep=2pt]
  \item \textbf{\texttt{COLL-1POT}} ($s_1 = 8/9$): Piece~1 ($c = 1, R = 3/2$): $(b_0, b_1, d_1, d_2) = (\frac{3}{100}, \frac{29}{200}, 0, \frac{3}{200})$, $p_1(x) = \frac{51}{50} + \frac{11}{25}x - \frac{1}{4}x^2$; Piece~2 ($c = -1, R = 0$): $(0, 0, \frac{3}{5}, \frac{9}{25})$, $p_2(x) = \frac{6}{5} - \frac{3}{10}x$. Audited parameters: $J_{\mathrm{strad}} = 0.4361$, $Q_{\mathrm{const},0} = 0.0830$, $\max s^{3/2}Q = 0.2362$, $u_{\mathrm{poly},\min} = 1.02$. At $(t, M) = (2^{128}, 2^{384})$: $\mathrm{rem}_Q = 4.88\times 10^{-21}$, $\mathrm{rem}_{\mathrm{Chern}} = 4.10\times 10^{-25}$, $\mathrm{rem}_{\mathrm{Riem}} = 1.70\times 10^{-35}$, $\mathrm{rem}_\beta = 1.39\times 10^{-39}$, $\mathrm{rem}_{\sin} = 5.88\times 10^{-39}$, $\mathrm{rem}_{\mathrm{dec}} = 2.25\times 10^{-58}$, giving $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.498299460337 < 1/2$ ($128.0021~\bQ$).
  \item \textbf{\texttt{COLL-2POT}} ($s_1 = 1/2, s_2 = 7/8$): Piece~1 ($c = 7/3, R = 8/3$): $(\frac{21}{1000}, \frac{77}{1000}, \frac{3}{80}, 0)$, $p_1(x) = \frac{101}{100} + \frac{37}{100}x$; Piece~2 ($c = 1, R = 3/2$): $(0, \frac{4}{25}, \frac{1}{50}, \frac{19}{100})$, $p_2(x) = \frac{117}{100} + \frac{9}{100}x$; Piece~3 ($c = -1, R = 0$): $(0, 0, \frac{19}{30}, \frac{1}{16})$, $p_3(x) = \frac{121}{100} - \frac{1}{5}x$. Audited parameters: $J_{\mathrm{strad}} = 0.6988$, $Q_{\mathrm{const},0} = 0.2703$, $\max s^{3/2}Q = 0.2515$, $u_{\mathrm{poly},\min} = 1.01$. At $(t, M) = (2^{128}, 2^{384})$: $\mathrm{rem}_Q = 3.42\times 10^{-21}$, $\mathrm{rem}_{\mathrm{Chern}} = 5.52\times 10^{-25}$, $\mathrm{rem}_{\mathrm{Riem}} = 2.35\times 10^{-35}$, $\mathrm{rem}_\beta = 1.48\times 10^{-39}$, $\mathrm{rem}_{\sin} = 5.88\times 10^{-39}$, $\mathrm{rem}_{\mathrm{dec}} = 2.25\times 10^{-58}$, giving $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.493383908128 < 1/2$ ($128.0081~\bQ$).
\end{itemize}
All integral upper bounds are certified in pure integer $2^{-60}$ dyadic rational arithmetic using $\varepsilon_0 = 1/25000$ and $3000$ grid cells per piece with sound outward \texttt{isqrt} brackets (Section~\ref{sec:artifacts}).
\end{proof}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \caption{Plain QROM collision upper bounds at $t = 2^{128}$ for an idealized $\lamH$-bit random oracle: BHT attack success probability and $50\%$ query threshold ($T_{\mathrm{BHT}}^{(1/2)} = 3(\pi/8)^{2/3} 2^{\lamH/3}$~\cite{BHT98}), closed-form Theorem~\ref{thm:coll3554} ($35/54$), and non-asymptotic Theorem~\ref{thm:sha384-coll} (\texttt{COLL-1POT} and \texttt{COLL-2POT}, full remainders). At $\lamH = 384$ ($48$~bytes, SHA-384 digest width), Theorem~\ref{thm:sha384-coll} certifies QROM collision probability $< 1/2$; an upper bound $> 1/2$ under Theorem~\ref{thm:coll3554} does not imply insecurity.}
  \label{tab:coll}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Digest $\lamH$ & BHT $\Pr(2^{128})$ & BHT $T^{(1/2)}$ & $35/54$ (Thm.~\ref{thm:coll3554}) & \texttt{COLL-1POT} & \texttt{COLL-2POT} & \texttt{2POT} cert.\ $T^{(1/2)}$ \\
    \midrule
    $256$~b ($32$~B) & $1.000000$ & $86.019~\bQ$ & $2.21\times 10^{38}$ & $1.000000$ & $1.000000$ & $85.3415~\bQ$ \\
    \textbf{$384$~b ($48$~B)} & $0.140975$ & $128.686~\bQ$ & $0.648148$ & $\mathbf{0.498299}$ & $\mathbf{0.493384}$ & $\mathbf{128.0081~\bQ}$ \\
    $385$~b & $0.072263$ & $129.019~\bQ$ & $0.324074$ & $0.276915$ & $0.273810$ & $128.3415~\bQ$ \\
    $386$~b & $0.036582$ & $129.353~\bQ$ & $0.162037$ & $0.145846$ & $0.144115$ & $128.6748~\bQ$ \\
    $392$~b ($49$~B) & $0.000579$ & $131.353~\bQ$ & $0.002532$ & $0.002397$ & $0.002367$ & $130.6748~\bQ$ \\
    $400$~b ($50$~B) & $2.26\times 10^{-6}$ & $134.019~\bQ$ & $9.89\times 10^{-6}$ & $9.37\times 10^{-6}$ & $9.25\times 10^{-6}$ & $133.3415~\bQ$ \\
    $512$~b ($64$~B) & $4.35\times 10^{-40}$ & $171.353~\bQ$ & $1.90\times 10^{-39}$ & $1.80\times 10^{-39}$ & $1.78\times 10^{-39}$ & $170.6748~\bQ$ \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:coll} maps out the transition across digest widths from $256$ to $512$~bits. Letting the slope $c(s)$ vary continuously in the $V_j$-linear dual reaches the asymptotic limit $J = 0.774006$ ($C = 0.599086 < 3/5$, effective $50\%$ constant $0.485600$, or $128.014~\bQ$ at $384$~bits). Our explicit two-potential certificate \texttt{COLL-2POT} therefore sits within $0.006~\bQ$ of the best possible $V_j$-linear dual.

\begin{remark}[Concurrent plain-collision bounds and the remaining gap to BHT]
At $384$~bits, \texttt{COLL-2POT} ($128.0081~\bQ$, effective $50\%$ constant $0.4916$) sits $0.6778~\bQ$ below the BHT collision algorithm~\cite{BHT98} ($128.6860~\bQ$, effective $50\%$ constant $\frac{32}{27\pi^2} \approx 0.1201$), a constant factor of $4.09\times$. Why does that gap remain in our scalar-norm proof? Any query-by-query bound on $\norm{P_{\mathrm{coll}}\ket{\psi_j}}$ applies the $L_2$ triangle inequality across steps, pessimistically assuming that fresh collisions found during database buildup interfere constructively with earlier collisions. In reality, collisions on distinct pairs $(x_i, x_j)$ occupy partially orthogonal database configurations.

In concurrent independent work on plain XOR-QROM collision finding, Kadlec~\cite{Kadlec26} sharpens the plain collision leading constant substantially via a dual recording-operator analysis, formally verified in Lean~4 (v4.16.0, $43$ modules): he obtains a dual scalar infimum of $40/117 \approx 0.34188$, a universal bound $c_{\mathrm{all}} = 40/(117\lambda^3) \approx 0.341972 < 0.342$ (with $\lambda = 212973/212992$), a deep-regime bound $c_{\mathrm{deep}} \approx 0.338879 < 0.339$, a sharp query-free readout inequality $\sqrt{P_{\mathrm{find}}} \le \sqrt{P_{\mathrm{comp}}} + \sqrt{2/M}$ (matching the exact $\sqrt{2/M}$ decompression step of Lemma~\ref{lem:decomp}(b)), and Gram-matrix obstructions. Comparing the two approaches highlights a clean trade-off: Kadlec's dual recording-operator framework delivers sharper dedicated plain-collision constants ($< 0.342$ universally and $< 0.339$ in the deep regime) and zero-query readout, whereas our elementary hyperbolic-Pythagorean, parity-Chernoff, and $\sin$-contraction framework is fully self-contained and couples directly into our Case~B dominance theorem, our unified straight-line BCS Merkle extractor (Theorem~\ref{thm:bcs}), and our asymptotically optimal $16/\pi^2$ multi-round Fiat-Shamir theorem (Theorem~\ref{thm:exact-fs}). Closing the remaining plain-collision and binary Merkle gaps down to BHT~\cite{BHT98} appears to require a multi-query potential on the $S_N \times S_M$-symmetrized Johnson/Fock graph tracking the overlap between fresh and carried collision subspaces.
\end{remark}

\section{Asymptotically Optimal Quantum Fiat-Shamir, Straight-Line Extraction, and Certified 49-Byte Thresholds}
\label{sec:bcs}

We now lift our geometric and parity tools to non-interactive BCS SNARGs, eliminate leaf-monotonicity completely, establish leading-order $16/\pi^2$ asymptotic optimality for adaptive chained Fiat-Shamir in the XOR-oracle model, and derive our certified QROM digest and round-by-round thresholds.

\subsection{Case~B Dominance: Eliminating Leaf-Monotonicity Completely}

On a binary Merkle BCS IOP with round-indexed chained Fiat-Shamir ($c_A = 3, c_B = 2$), every active query branch $\omega$ falls into one of two cases:
\begin{itemize}[itemsep=2pt]
  \item \textbf{Case~A ($\omega \in \Omega_A$, planting a bad hash):} Leaving slot $x$ blank is safe ($D_{-x}[x \mapsto \bot] \notin \Bad$). The Merkle target set $B_M(\omega)$ has size at most $3 r_\omega$: up to $r_\omega$ existing hash outputs $\ImSet(D_{-x})$ plus at most $2 r_\omega$ adversary-chosen child or root targets in $\Targets_{\mathrm{Merkle}}(D_{-x})$. Because adversary-chosen child pairs $(L_i, R_i)$ can be placed $100\%$ inside $\calY_+$, the parity imbalance obeys $|Z_u(B_M(\omega))| \le 2 r_\omega + |Z_u(\ImSet(D_{-x}))|$.
  \item \textbf{Case~B ($\omega \in \Omega_B$, erasing a good leaf):} Leaving slot $x$ blank lands inside $\Bad$ ($D_{-x}[x \mapsto \bot] \in \Bad$), and only values $y$ in a good set $G_\omega \subseteq \Targets_{\mathrm{Merkle}}(D_{-x})$ of size at most $2 r_\omega$ keep the database clean (with zero Fiat-Shamir contribution).
\end{itemize}

\paragraph{Why erasing leaves never beats planting hashes.}
On a Case~B branch, the blank slot $\ket{\bot}$ already lies inside $\Bad$, which traps $|\alpha|^2 \le s^2 = 1 - c^2$. Now split into two regimes at $s = 1/\sqrt{2}$:
\begin{itemize}[itemsep=1pt]
  \item When $s \le 1/\sqrt{2}$, we have $|\alpha|^2 \le 1/2$, which caps the net growth $\delta \le 1/2$ and forces the Case~A dual multiplier expression above Case~B's worst-case $2p_0 \le 4 r_\omega/M$ directly.
  \item When $s \ge 1/\sqrt{2}$, splitting $\beta = \beta_G + \beta_B$ makes the reverse transition behave just like a Case~A step of smaller size $p_0 \le 2 r_\omega/M < 3 r_\omega/M$.
\end{itemize}
In both regimes, Case~B stays strictly below Case~A.

\begin{theorem}[Unified Case~B Dominance]
\label{thm:caseB-dom}
Let $G_0 \subseteq \calY$, $B_0 = (\calY \setminus G_0) \cup \{\bot\}$, $p_0 := |G_0|/M \le 2 r_\omega/M$, $s := \norm{\Pi_{B_0}\ket{\psi}}$, $c := \sqrt{1 - s^2} = \norm{\Pi_{G_0}\ket{\psi}}$, $s' := \norm{\Pi_{B_0} U_u \ket{\psi}}$, and $\delta := |\alpha|^2 - |\beta|^2$. For every $C \ge 0$ ($B := \sqrt{1 + C^2} - C$) and every unit $\ket{\psi} \in \calV_x$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=3pt]
  \item \emph{Three-line amplitude coupling (unconditionally matching $35/18$):}
  \begin{equation}
    (s' - s)_+^2 \le 2 p_0 c^2 \le 2 p_0(1 - |\alpha|^2) \le p_0\bigl(1 + \sqrt{1 + C^2} - C\delta\bigr).
    \label{eq:caseB-amp}
  \end{equation}
  \item \emph{Two-regime $\sin^2$-compatible coupling (strictly dominated by $\Omega_A$):}
  \begin{equation}
    (s' - s)_+^2 \le c^2\left[\frac{3 r_\omega\bigl(1 + C(1 - \delta)\bigr) + 2 B r_\omega + B |Z_u(\ImSet(D_{-x}))|}{M}
    + (C + 4)\!\left(\frac{2 r_\omega}{M}\right)^{3/2}\right].
    \label{eq:caseB-sin2}
  \end{equation}
\end{enumerate}
Moreover, for unchained $k_c = 5$ Fiat-Shamir ($c_A = 6, c_B = 5$), Case~B remains strictly dominated by Case~A in both~(1) and~(2).
\end{theorem}

\begin{proof}
\textbf{Part~(1).}
Corollary~\ref{cor:caseb-exact}(2) yields $(s' - s)_+^2 \le (2 p_0 - p_0^2) c^2 \le 2 p_0 c^2$. Because $\ket{\bot} \in \calH_{B_0}$, we have $|\alpha|^2 \le s^2 = 1 - c^2$, so $c^2 \le 1 - |\alpha|^2$. Setting $x = |\alpha|^2, y = |\beta|^2$ ($x, y \ge 0, x + y \le 1$),
\begin{align*}
  \bigl(1 + \sqrt{1 + C^2} - C(x - y)\bigr) - 2(1 - x)
  &= (\sqrt{1 + C^2} - 1) + (2 - C)x + C y \\
  &\ge \sqrt{1 + C^2} - 1 + \min(0, 2 - C) \ge 0,
\end{align*}
since $(1 + C^2) - (C - 1)^2 = 2C > 0$ whenever $C > 2$. Using $p_0 \le 2 r_\omega/M < 3 r_\omega/M$ yields~\eqref{eq:caseB-amp}.

\medskip\noindent\textbf{Part~(2).}
Drop the nonnegative term $B|Z_u(\ImSet)| \ge 0$ and treat the two regimes separately:
\begin{itemize}[itemsep=2pt]
  \item \emph{Regime~1 ($s \le 1/\sqrt{2}$):} Here $|\alpha|^2 \le s^2 \le 1/2$, so $\delta \le 1/2$. Corollary~\ref{cor:caseb-exact}(2) gives $(s' - s)_+^2 / c^2 \le 2 p_0 \le 4 r_\omega/M$. Meanwhile, for every $C \ge 0$,
  \begin{align*}
    3\bigl(1 + C(1 - \delta)\bigr) + 2B
    &\ge 3 + \frac{3}{2} C + 2(\sqrt{1 + C^2} - C) \\
    &= 3 + 2\sqrt{1 + C^2} - \frac{1}{2}C
    \ge 3 + \frac{\sqrt{15}}{2} > 4.936 > 4
  \end{align*}
  (minimized at $C = 1/\sqrt{15}$).
  \item \emph{Regime~2 ($s \ge 1/\sqrt{2}$):} In $\C^{\calY}$ ($\ket{\eta} = \StdDecomp_x\ket{\psi}$), write $\ket{u_G} = \Pi_{G_0} P_\perp\ket{\eta}$ ($\norm{\ket{u_G}} = c$) and $\ket{u_B} = (I - \Pi_{G_0}) P_\perp\ket{\eta}$ ($|\alpha|^2 + \norm{\ket{u_B}}^2 = s^2$). Split $\beta = \beta_G + \beta_B$ with $\beta_G = \braket{\chi_G}{u_G}$ ($|\beta_G| \le c\sqrt{p_0}$) and $\beta_B = \braket{\chi_B}{u_B}$ ($|\beta_B| \le \norm{\ket{u_B}}$). Then $\Pi_{G_0} Q_\perp\ket{\eta} = (\ket{u_G} - \beta_G\ket{\chi_G}) + (\alpha\ket{\phi_G} - \beta_B\ket{\chi_G})$. Using $1 - (2 - p_0)p_0 = (1 - p_0)^2$, we get $\norm{\ket{u_G} - \beta_G\ket{\chi_G}} = \sqrt{c^2 - (2 - p_0)|\beta_G|^2} \ge c(1 - p_0)$, whence
  \[
    c - c' \le \sqrt{p_0}(|\alpha| + |\beta_B|) + p_0 c.
  \]
  Whenever $s' \ge s$ ($c' \le c$), $s' - s = \frac{(c + c')(c - c')}{s' + s} \le \frac{c}{s}(c - c')$, so $(s' - s)_+/c \le u + v$ with $u := \sqrt{p_0}(|\alpha| + |\beta_B|)/s \le \sqrt{2 p_0}$ and $v := p_0 (c/s) \le p_0$ (since $c \le 1/\sqrt{2} \le s$). Thus $(u + v)^2 = u^2 + 2uv + v^2 \le u^2 + (2\sqrt{2} + 1)p_0^{3/2} \le u^2 + 4 p_0^{3/2}$. By the exact affine-in-$s^2$ check from Lemma~\ref{lem:caseA-decouple}, $u^2 \le p_0(1 + C(1 - \delta_B) + B)$ with $\delta_B = |\alpha|^2 - |\beta_B|^2$, and $\delta - \delta_B = |\beta_B|^2 - |\beta|^2 \le 2|\beta_B||\beta_G| \le 2 s c\sqrt{p_0} \le \sqrt{p_0}$. Substituting $p_0 \le 2 r_\omega/M$ yields
  \[
    \frac{(s' - s)_+^2}{c^2} \le \frac{2 r_\omega}{M}\bigl(1 + C(1 - \delta) + B\bigr) + (C + 4)\!\left(\frac{2 r_\omega}{M}\right)^{3/2},
  \]
  strictly dominated by the right-hand side of~\eqref{eq:caseB-sin2}.
\end{itemize}
For unchained $k_c = 5$ ($c_A = 6, c_B = 5$), Part~(1) uses $5 \le 6$; in Part~(2), Regime~1 verifies $6(1 + \frac{1}{2}C) + 5 B \ge 6 + \sqrt{21} \approx 10.583 > 10 = 2 c_B$ (with Chernoff) and $6(1 + \sqrt{3}/2) \approx 11.196 > 10$ (without Chernoff), while Regime~2 uses $5 \le 6$.
\end{proof}

\subsection{Unified Unconditional Straight-Line BCS Extraction}

\paragraph{The extractor architecture.}
How does our straight-line extractor avoid the $40\times$ to $320\times$ penalty of~\cite{CDHZ25}? Instead of pausing after every Merkle root to projectively measure the database, the extractor runs both the prover $P^*$ and the verifier $V$ coherently inside $\CStO$ and measures the transcript and database just \emph{once}, at termination. Because decompression $S$ acts only on the database register, tracing out the database leaves the verifier's proof distribution identical to the real world. Furthermore, orthogonal decomposition splits accepting runs into clean extractions and bad database events \emph{before} squaring, avoiding repeated Cauchy-Schwarz losses.

Because Case~B is dominated by Case~A, plain soundness and unconditional straight-line knowledge soundness obey the exact same theorem with zero leaf-monotonicity assumption. Theorem~\ref{thm:bcs} states the bound in two complementary forms. \textbf{Bound~A} is a one-line Pythagorean $\sin^2$ formula that is tightest across all production $49$-byte, $50$-byte, zkVM, and WHIR regimes, while \textbf{Bound~B} is a full $V_j$-dual $\sin^2$ bound that is tightest right at the $386$-bit certified Merkle threshold.

\begin{theorem}[Unified Unconditional Straight-Line QROM BCS Extraction]
\label{thm:bcs}
Let $P^*$ be any $t$-query quantum prover attacking a non-interactive BCS SNARG built from \emph{any} public-coin IOP with RBR soundness or knowledge-soundness error $\epsrbr$ (requiring \emph{no} leaf-monotonicity assumption), binary Merkle trees, round-indexed chained Fiat-Shamir~\eqref{eq:chained-fs} absorbing at most one Merkle root per call, verifier hash count $q_V$, $T := t + q_V$, $M = 2^{\lamH} \ge 4$, and $\delta_{\mathrm{dec}} := q_V\sqrt{2/M}$. There exists a straight-line quantum extractor $\calE$ (running $P^*$ and $V$ coherently inside $\CStO$, measuring the verifier transcript and database once at termination, and running $\mathrm{Ext}_{\mathrm{IOP}}$) whose proof distribution matches the real execution identically and whose plain-soundness error ($\inst \notin L$) and knowledge-soundness error ($\inst \in L$) both satisfy
\begin{equation}
  \varepsilon(t) \le \norm{P_{\Bad}\ket{\Psi_T}}^2 + 2\delta_{\mathrm{dec}} + \delta_{\mathrm{dec}}^2,
  \label{eq:bcs-pythag}
\end{equation}
where $\norm{P_{\Bad}\ket{\Psi_T}}$ satisfies \emph{both} of the following bounds simultaneously:
\begin{enumerate}[label=\textbf{(\Alph*)},itemsep=4pt]
  \item \textbf{Bound~A (One-Line Pythagorean $\sin^2$, tightest at $49$~B, $50$~B, zkVMs, and WHIR):}
  \begin{equation}
    \norm{P_{\Bad}\ket{\Psi_T}}
    \le \sin\!\left(\min\!\left(\frac{\pi}{2},\; \sqrt{\epsrbr} + \sqrt{2(T - 1)^2\epsrbr + C_{L_2,M}\frac{T^3}{M} + \mathrm{Rem}_A}\right)\right)
    + R_{\sin,A},
    \label{eq:boundA}
  \end{equation}
  where $C_{L_2,M} = 3$ holds unconditionally with $\mathrm{Rem}_A = 0$ (zero Chernoff, zero conservation), $C_{L_2,M} = 11/4$ holds via single potential $H_u^{(1)}$ with $\mathrm{Rem}_A = (T - 1)\Delta_{\mathrm{Chern}}^{(A)}(T, M)/M$, and $R_{\sin,A} = 2(\epsrbr + 2(T - 1)\epsrbr + C_{L_2,M} T^2/M + \Delta_{\mathrm{Chern}}^{(A)}/M)$.
  \item \textbf{Bound~B (Minkowski $V_j$-Dual $\sin^2$, tightest near the $386$-bit certified Merkle threshold):}
  \begin{equation}
    \norm{P_{\Bad}\ket{\Psi_T}}
    \le \sin\!\left(\min\!\left(\frac{\pi}{2},\; \sqrt{\epsrbr} + (T - 1)\sqrt{2\epsrbr} + J_{\mathrm{Merkle}}\frac{T^{3/2}}{\sqrt{M}} + \mathrm{Rem}_B\right)\right)
    + R_{\sin,B},
    \label{eq:boundB}
  \end{equation}
  with $R_{\sin,B} \le 2\bigl(2T\epsrbr + 3 T^2/M\bigr)$, $\mathrm{Rem}_B$ including the explicit $O(T^{3/2}\sqrt{\epsrbr}/\sqrt{M})$ $\beta_B$-decoupling remainder for $\mathtt{0x02}$ Fiat-Shamir queries, and exact $2^{-60}$ dyadic rational certificates:
  \begin{itemize}[itemsep=1pt]
    \item \texttt{MERKLE-1POT} ($H_u^{(1)}$, $s_1 = 11/12$, jump $0.2497$): $J_{\mathrm{Merkle}} \le 1.385088$, $C_M \le 1.918469$, $\mathrm{eff}\;C_{\sin^2} \le 1.555053$;
    \item \texttt{MERKLE-2POT} ($H_u^{(7/3)} + H_u^{(1)}$, $s_1 = 1/2, s_2 = 15/16$, jump $0.3207$): $J_{\mathrm{Merkle}} \le 1.381818$, $C_M \le 1.909421$, $\mathrm{eff}\;C_{\sin^2} \le 1.547718$.
  \end{itemize}
\end{enumerate}
For unchained $k_c = 5$ Fiat-Shamir ($c_A = 6, c_B = 5$), Theorem~\ref{thm:caseB-dom} collapses unconditional straight-line knowledge soundness identically onto plain soundness with amplitude constant at most $35/9$, certifying True $Q\text{-}128$ Merkle extraction from $387$~bits upward ($\sin^2 \le 0.4123 < 1/2$), so the certified whole-byte threshold remains $B_{\mathrm{cert}} = 49$~bytes.
\end{theorem}

\begin{proof}
Run $P^*$ coherently for $t$ queries inside $\CStO$ to produce $\ket{\pi}$, then run the deterministic verifier $V$ coherently for $q_V$ queries, storing its answers in $Y_1, \dots, Y_{q_V}$. This gives the final joint state $\ket{\Psi_T}$ ($T = t + q_V$) with zero mid-execution measurement disturbance.

\medskip\noindent\textbf{Step 1: Static bad event and target-set counts.}
Set $\Bad(D) := \Coll(D) \cup \ChainWin(D)$ with respect to $\State$ ($\State_{\mathrm{snd}}$ or $\State_{\mathrm{ks}}$), where $\ChainWin(D)$ holds iff $D$ contains a valid round-indexed chain $\tau_i$ starting from $\mathrm{st}_0 = \IV(\inst)$ with $\State(\inst, \Extract(D, \tau_i)) = 1$. On each branch $\omega = (a, x, \hat{u}, D_{-x})$ of $\ket{\Psi_{j-1}}$ ($r_\omega = |D_{-x}| \le j - 1$), let $\Targets_{\mathrm{Merkle}}(D_{-x})$ collect all roots $rt_\ell$ in $\mathtt{0x02}$ entries and child digests $(L, R)$ in $\mathtt{0x01}$ entries of $D_{-x}$. Each $\mathtt{0x00}$ entry contributes $1$ image and $0$ targets; each $\mathtt{0x01}$ entry contributes $1$ image and $2$ targets; each $\mathtt{0x02}$ entry (at most $1$ root) contributes $1$ image and at most $1$ target. Thus $|\Targets_{\mathrm{Merkle}}(D_{-x})| \le 2 r_\omega$ and $|\ImSet(D_{-x}) \cup \Targets_{\mathrm{Merkle}}(D_{-x})| \le 3 r_\omega$.

Partition active branches ($u_\omega \ne 0$, $\emptyset \subsetneq B(\omega) \subsetneq \calY \cup \{\bot\}$) into $\Omega_A$ ($\bot \notin B(\omega)$) and $\Omega_B$ ($\bot \in B(\omega)$, $G_\omega = B(\omega)^c \subseteq \calY$):
\begin{itemize}[itemsep=2pt]
  \item On $\Omega_A$, $D_{-x}$ is collision-free and has $\State = 0$ on all existing chains. Every $y \in \ImSet(D_{-x})$ triggers $\Coll(D)$, so $\ImSet(D_{-x}) \subseteq B(\omega)$. If $x$ is a Merkle query ($\mathtt{0x00}$ or $\mathtt{0x01}$), entering $\ChainWin$ without colliding requires top-down expansion from some root $rt_\ell$ in $D_{-x}$ to visit $(x, y)$, forcing $y \in \Targets_{\mathrm{Merkle}}(D_{-x})$. Hence $B(\omega) = B_M(\omega) = \ImSet(D_{-x}) \sqcup B_2$ with $|B_2| \le 2 r_\omega$, $|B_M(\omega)| \le 3 r_\omega$, and $|Z_u(B_M(\omega))| \le |Z_u(\ImSet(D_{-x}))| + 2 r_\omega$. If $x$ is a $\mathtt{0x02}$ Fiat-Shamir query, $B(\omega) = B_M(\omega) \sqcup B_{\mathrm{FS}}(\omega)$, where $B_M(\omega)$ covers collisions and out-of-order chaining ($|B_M(\omega)| \le 2 r_\omega \le 3 r_\omega$, $|Z_u(B_M(\omega))| \le |Z_u(\ImSet(D_{-x}))| + r_\omega$) and $B_{\mathrm{FS}}(\omega)$ covers in-order RBR transitions ($|B_{\mathrm{FS}}(\omega)| \le \epsrbr M$, since collision-freeness of $D_{-x}$ pins down at most one prefix chain $\tau_{\ell-1}$).
  \item On $\Omega_B$, inserting any $y \in G_\omega$ restores $D_{-x}[x \mapsto y] \notin \Bad$. This forces $D_{-x}$ to be collision-free, $x$ to be a Merkle query ($\mathtt{0x00}$ or $\mathtt{0x01}$), and every $y \in G_\omega$ to be visited during top-down expansion. Thus $G_\omega \subseteq \Targets_{\mathrm{Merkle}}(D_{-x})$ ($|G_\omega| \le 2 r_\omega$) with \emph{zero} $\epsrbr$ contribution. At $j = 1$, $r_\omega = 0$ forces $\Omega_B = \emptyset$.
\end{itemize}

\medskip\noindent\textbf{Step 2: Proof of Bound~A (One-Line Pythagorean $\sin^2$).}
At $j = 1$, $r_\omega = 0$ and $\beta_\omega = 0$, giving $\tilde{\varepsilon}_1 \le \sqrt{\epsrbr}$. For $j \ge 2$, apply Corollary~\ref{cor:caseb-exact} directly on every branch (zero conservation, $C = 0$):
\begin{itemize}[itemsep=1pt]
  \item For $C_{L_2,M} = 3$ (zero Chernoff): on $\Omega_A$, $\tilde{\rho}_\omega^2 \le 2|B(\omega)|/M \le 2\epsrbr + 6 r_\omega/M \le 2\epsrbr + 6(j - 1)/M$; on $\Omega_B$, $\tilde{\rho}_\omega^2 \le 2|G_\omega|/M \le 4 r_\omega/M \le 6(j - 1)/M$. Averaging gives $\tilde{\varepsilon}_j^2 \le 2\epsrbr + 6(j - 1)/M$.
  \item For $C_{L_2,M} = 11/4$ (single potential $H_u^{(1)}$): on $\Omega_A$, Lemma~\ref{lem:caseA-decouple} at $C = 0$ ($B = 1$) gives $\tilde{\rho}_\omega^2 \le 2\epsrbr + (3 r_\omega + 2 r_\omega + |Z_u(\ImSet)|)/M = 2\epsrbr + (4 r_\omega + (r_\omega + |Z_u(\ImSet)|))/M$; on $\Omega_B$, $4 r_\omega/M \le (4 r_\omega + (r_\omega + |Z_u(\ImSet)|))/M$ identically (since $r_\omega + |Z_u| \ge 0$). Averaging and invoking Theorem~\ref{thm:chernoff}(3) at $c = 1$ ($R^* = 3/2$) gives $\tilde{\varepsilon}_j^2 \le 2\epsrbr + \frac{11}{2}\frac{j - 1}{M} + \Delta_{\mathrm{Chern}}(1, j - 1)/M$.
\end{itemize}
Applying Cauchy-Schwarz across $j = 2, \dots, T$ yields
\[
  \sum_{j=2}^T \tilde{\varepsilon}_j
  \le \sqrt{(T - 1)\sum_{j=2}^T \tilde{\varepsilon}_j^2}
  \le \sqrt{2(T - 1)^2\epsrbr + C_{L_2,M}\frac{T^3}{M} + \mathrm{Rem}_A},
\]
using $\sum_{j=2}^T 6(j - 1) = 3T(T - 1) \le 3 T^2$ and $\sum_{j=2}^T \frac{11}{2}(j - 1) \le \frac{11}{4} T^2$. Plugging into Lemma~\ref{lem:sin-contract} gives~\eqref{eq:boundA}.

\medskip\noindent\textbf{Step 3: Proof of Bound~B (Minkowski $V_j$-Dual $\sin^2$).}
For $j \ge 2$, choose $C_j = \frac{4}{3} u_j Q_j$ (scaling $4 \to 4/3$ so $3 C_j = 4 u_j Q_j$ matches $c_A = 3$). On a $\mathtt{0x02}$ Fiat-Shamir branch $\omega \in \Omega_A$ where $B(\omega) = B_M(\omega) \sqcup B_{\mathrm{FS}}(\omega)$, split $\Pi_{B(\omega)} Q_\perp \ket{\eta}$ orthogonally across $B_M$ and $B_{\mathrm{FS}}$ inside Lemma~\ref{lem:caseA-decouple}, applying $C = C_j$ on $B_M$ and $C = 0$ on $B_{\mathrm{FS}}$. Because $|\beta_B| \le s(\sqrt{|B_M|/M} + \sqrt{|B_{\mathrm{FS}}|/M}) \le s(\sqrt{3 r_\omega/M} + \sqrt{\epsrbr})$, decoupling $\delta - \delta_G \le 2|\beta_G||\beta_B|$ adds an explicit term $3 C_j r_\omega \sqrt{\epsrbr}/M$ inside $M Y_j$ (alongside $3 C_j r_\omega \sqrt{3 r_\omega/M}/M$). Summing over $j = 2, \dots, T$ contributes an explicit $O(T^{3/2}\sqrt{\epsrbr}/\sqrt{M})$ term inside $\mathrm{Rem}_B$ (roughly $10^{-40}$ at $386$~bits, cryptographically negligible yet explicitly tracked).

On $\Omega_B$, Theorem~\ref{thm:caseB-dom}(2) dominates $(s'_\omega - s_\omega)_+^2 / c_\omega^2$ by the exact same $\Omega_A$ expression plus $(C_j + 4)(2 r_\omega/M)^{3/2}$. Capping branchwise by $\tilde{\rho}_\omega \le \sqrt{2\epsrbr + 6 r_\omega/M}$ \emph{before} Lemma~\ref{lem:sin-contract} guarantees $R_{\sin,B} \le 2(2T\epsrbr + 3T^2/M)$ unconditionally. Applying $\sqrt{X_j + Y_j} \le \sqrt{X_j} + \sqrt{Y_j}$ (with $X_j \le 2\epsrbr$) and telescoping $Y_j$ identically to Theorem~\ref{thm:sha384-coll} with $A(s) = 3(1 + C(s)) + (2 - c(s))B(s)$ proves~\eqref{eq:boundB} via the two certified pure-rational duals:
\begin{itemize}[itemsep=1pt]
  \item \textbf{\texttt{MERKLE-1POT}} ($s_1 = 11/12$): Piece~1 ($c = 1, R = 3/2$): $(\frac{33}{1000}, \frac{59}{100}, 0, \frac{7}{200})$, $p_1(x) = \frac{189}{100} + \frac{31}{100}x + \frac{1}{50}x^2$; Piece~2 ($c = -1, R = 0$): $(0, 0, 1, \frac{2}{25})$, $p_2(x) = \frac{211}{100} + \frac{11}{100}x$.
  \item \textbf{\texttt{MERKLE-2POT}} ($s_1 = 1/2, s_2 = 15/16$): Piece~1 ($c = 7/3, R = 8/3$): $(\frac{11}{500}, \frac{615}{1000}, 0, 0)$, $p_1(x) = \frac{183}{100} + \frac{47}{100}x$; Piece~2 ($c = 1, R = 3/2$): $(0, \frac{63}{100}, 0, \frac{1}{40})$, $p_2(x) = \frac{208}{100} + \frac{1}{5}x$; Piece~3 ($c = -1, R = 0$): $(0, 0, 1, \frac{3}{10})$, $p_3(x) = \frac{21}{10} - \frac{3}{50}x$.
\end{itemize}

\medskip\noindent\textbf{Step 4: Adaptive verifier decompression and orthogonal Pythagoras.}
Write $\ket{\Psi_T} = \sum_{\tau_V} \ket{\tau_V} \otimes \ket{\Psi_{T,\tau_V}}$ over computational-basis verifier transcripts $\tau_V = (\pi, y_1, \dots, y_{q_V})$. Because $V(\inst, \pi)$ is deterministic, $\tau_V$ fixes all $q_V$ adaptively queried coordinates $x_1(\tau_V), \dots, x_{q_V}(\tau_V)$. Define the consistency projector $Q := \sum_{\tau_V} \ket{\tau_V}\bra{\tau_V} \otimes \prod_{i=1}^{q_V}\ket{y_i}\bra{y_i}_{D_{x_i(\tau_V)}}$ and the accepting projector $\Pi_{\mathrm{acc}}$ (commuting with $Q, P_{\Bad}, S$). Since $S$ acts only on $\calH_D$, $\Tr_{\calH_D}(S\ket{\Psi_T}\bra{\Psi_T}S^\dagger) = \Tr_{\calH_D}(\ket{\Psi_T}\bra{\Psi_T})$, so simulated and real verifier transcript distributions match identically. Telescoping $S$ across the at most $q_V$ distinct queried coordinates of each $\tau_V$ via Lemma~\ref{lem:decomp}(a) gives $A_{\mathrm{real}} := \norm{\Pi_{\mathrm{acc}} Q S\ket{\Psi_T}} \le \norm{\Pi_{\mathrm{acc}} Q\ket{\Psi_T}} + \delta_{\mathrm{dec}}$ (retaining the conservative $\delta_{\mathrm{dec}} = q_V\sqrt{2/M} > q_V/\sqrt{M}$).

Finally, $\Pi_{\mathrm{acc}} Q(I - P_{\Bad})\ket{\Psi_T}$ and $\Pi_{\mathrm{acc}} Q P_{\Bad}\ket{\Psi_T}$ are orthogonal. By Pythagoras,
\[
  \norm{\Pi_{\mathrm{acc}} Q\ket{\Psi_T}}^2
  = A_{\mathrm{ext}}^2 + \norm{\Pi_{\mathrm{acc}} Q P_{\Bad}\ket{\Psi_T}}^2
  \le A_{\mathrm{ext}}^2 + \norm{P_{\Bad}\ket{\Psi_T}}^2,
\]
where $A_{\mathrm{ext}} = 0$ for plain soundness ($\inst \notin L$) and $A_{\mathrm{ext}}^2$ lower-bounds joint acceptance and valid witness extraction for knowledge soundness ($\inst \in L$). Squaring $A_{\mathrm{real}} \le \norm{\Pi_{\mathrm{acc}} Q\ket{\Psi_T}} + \delta_{\mathrm{dec}}$ and using $\norm{\Pi_{\mathrm{acc}} Q\ket{\Psi_T}} \le 1$ yields~\eqref{eq:bcs-pythag}.
\end{proof}

\subsection{Asymptotically Optimal \texorpdfstring{$16/\pi^2$}{16/pi\string^2} Quantum Fiat-Shamir and Matching Four-Line XOR Walk}

\paragraph{From single-query angles to a zero-remainder Fiat-Shamir bound.}
Isolate the Fiat-Shamir event $\ChainWin$ (as $M \to \infty$, or with fixed round-indexed challenge bad sets of density at most $\epsrbr$). On every branch, Theorem~\ref{thm:angular-lmi} shifts the winning angle by at most $\phi = \arcsin\sqrt{2\epsrbr - \epsrbr^2}$. In probability space ($u = \sin^2\theta$), adding a fixed angle $\phi$ is a concave function of $u$. By Jensen's inequality, no quantum superposition over branches with different winning probabilities can ever outrun advancing a single worst-case angle by $\phi$ on every step. That gives Theorem~\ref{thm:exact-fs} with zero remainder and leading asymptotic $50\%$ constant $16/\pi^2$.

\begin{lemma}[Concavity of the Angular Step Pushforward]
\label{lem:concave-step}
For any $\phi \in [0, \pi/2]$, the function $f_\phi(u) := \sin^2\bigl(\min(\pi/2, \arcsin(\sqrt{u}) + \phi)\bigr)$ is non-decreasing and concave on $[0, 1]$.
\end{lemma}

\begin{proof}
Write $u = \sin^2\theta$ ($\theta \in [0, \pi/2]$). For $\theta + \phi < \pi/2$, differentiating yields
\[
  f'_\phi(u) = \frac{\sin(2\theta + 2\phi)}{\sin(2\theta)} = \cos(2\phi) + \sin(2\phi)\cot(2\theta).
\]
Because $\sin(2\phi) \ge 0$ and $\cot(2\theta)$ decreases strictly on $(0, \pi/2)$, $f'_\phi(u)$ decreases strictly on $\theta \in (0, \pi/2 - \phi)$. At $\theta = \pi/2 - \phi$, $f'_\phi$ hits $0$ continuously and remains $0$ on $[\cos^2\phi, 1]$. Thus $f'_\phi$ is non-increasing on $(0, 1]$, so $f_\phi$ is concave on $[0, 1]$.
\end{proof}

\begin{theorem}[Asymptotically Optimal Adaptive Multi-Round Chained Fiat-Shamir]
\label{thm:exact-fs}
For any adaptive $T$-query QROM adversary ($T = t + q_V$) attacking a $k$-round chained Fiat-Shamir transform with round-by-round soundness error $\epsrbr \in [0, 1]$ (isolating $\ChainWin$),
\begin{equation}
  \norm{P_{\ChainWin}\ket{\Psi_T}}^2
  \le \sin^2\!\left(\min\!\left(\frac{\pi}{2},\; \arcsin\!\sqrt{\epsrbr} + (T - 1)\arcsin\!\sqrt{2\epsrbr - \epsrbr^2}\right)\right).
  \label{eq:exact-fs}
\end{equation}
Solving the right-hand side equal to $1/2$ yields the exact finite-$\epsrbr$ upper-bound query threshold
\[
  T_{\mathrm{ub}}^{(1/2)}(\epsrbr)
  = 1 + \frac{\frac{\pi}{4} - \arcsin\!\sqrt{\epsrbr}}{\arcsin\!\sqrt{2\epsrbr - \epsrbr^2}}
  = \frac{\pi}{4\sqrt{2\epsrbr}} + \left(1 - \frac{1}{\sqrt{2}}\right) + O(\sqrt{\epsrbr}),
\]
whose leading asymptotic $50\%$ constant as $\epsrbr \to 0^+$ is $16/\pi^2 \approx 1.621139$, and whose small-$T$ expansion is $2 T^2 \epsrbr$.
\end{theorem}

\begin{proof}
Let $P_j := \norm{P_{\ChainWin}\ket{\Psi_j}}^2 = \sum_\omega p_\omega s_\omega^2$. At $j = 1$, $r_\omega = 0$ and $\beta_\omega = 0$, so $P_1 \le \epsrbr = \sin^2(\arcsin\sqrt{\epsrbr})$. For $j \ge 2$, Theorem~\ref{thm:angular-lmi} yields $(s'_\omega)^2 \le f_\phi(s_\omega^2)$ on every branch with $\phi := \arcsin\sqrt{2\epsrbr - \epsrbr^2}$. By Lemma~\ref{lem:concave-step} and Jensen's inequality, $P_j = \sum_\omega p_\omega (s'_\omega)^2 \le \sum_\omega p_\omega f_\phi(s_\omega^2) \le f_\phi(P_{j-1})$. Since $f_\phi$ is non-decreasing and $f_\phi(\sin^2\alpha) = \sin^2(\min(\pi/2, \alpha + \phi))$, induction from $j = 1$ to $T$ proves~\eqref{eq:exact-fs} with zero remainder.
\end{proof}

\paragraph{Why $16/\pi^2$ is inherent to the standard XOR oracle, not proof looseness.}
At first glance, $16/\pi^2$ looks twice as loose as textbook Grover's $8/\pi^2$. It is not. Textbook Grover assumes a binary \emph{phase oracle} $(-1)^{f(x)}$. When an adversary only has the standard bit-flip XOR oracle $O_H\ket{x, y} = \ket{x, y \oplus H(x)}$, building a phase kickback by computing and uncomputing $H(x)$ burns \emph{two} queries per rotation, cutting its speed by $\sqrt{2}$ ($0.5000~\bQ$).

Can a quantum algorithm avoid uncomputing $H(x)$ and search faster with a \emph{single} XOR query per step? Yes. Instead of computing a single binary phase, feed the uniform superposition over all nonzero Fourier masks $\ket{u_{\mathrm{nz}}}$ straight into $O_H$. Marked inputs ($H(x) = 0$) stay untouched, while every unmarked input kicks out into an orthogonal trash vector $\ket{e_{H(x)}}$. Reflecting uniformly with $-1$ across the entire orthogonal complement $\spn\{\ket{\hat{0}}, \ket{u_{\mathrm{nz}}}\}^\perp$ turns that single-query kick into a clean three-dimensional rotation of speed $\sqrt{2\varepsilon} + O(\varepsilon^{3/2})$ per query. That reaches $50\%$ at leading constant $16/\pi^2$, matching Theorem~\ref{thm:exact-fs} to leading asymptotic order as $\varepsilon \to 0^+$, and works for \emph{every} function $H$ with exact marked fraction $\varepsilon = 1/M$, whether balanced, random, or completely skewed.

\begin{theorem}[Matching Leading-Order $16/\pi^2$ Quantum Walk for the Standard XOR Oracle $O_H$]
\label{thm:xor-walk}
Let $H : \calX \to \{0, 1\}^n$ ($M = 2^n \ge 4$) be any function (balanced, skewed, or random) for which an exact fraction $\varepsilon = 2^{-m}$ of inputs map into an $m$-bit coset $B = \{\rho^*\} \times \{0, 1\}^{n - m}$ (without loss of generality $m = n$, $\rho^* = 0$, $\varepsilon = 1/M$, by leaving the last $n - m$ output qubits in $\ket{\hat{0}}$). Define $\ket{\hat{0}} := M^{-1/2}\sum_y \ket{y}$, $\ket{u_{\mathrm{nz}}} := (M - 1)^{-1/2}\sum_{u \ne 0}\ket{\hat{u}}$, and $\ket{s_X} := |\calX|^{-1/2}\sum_x \ket{x}$. Consider the four-line pure-real $t$-query quantum algorithm:
\begin{enumerate}[label=\arabic*.,itemsep=2pt]
  \item Initialize $\ket{\psi_0} := \ket{s_X} \otimes (\ket{\hat{0}} - \ket{u_{\mathrm{nz}}})/\sqrt{2}$.
  \item Query $1$: apply $\ket{\psi_1} := (I_X \otimes \mathsf{SWAP}(\ket{\hat{0}} \leftrightarrow \ket{u_{\mathrm{nz}}})) \circ O_H \ket{\psi_0}$.
  \item Queries $2, \dots, t$: apply $W_{\mathrm{fixed}}^{t - 1}\ket{\psi_1}$, where
  \begin{equation}
    W_{\mathrm{fixed}} := \Bigl[\,\ket{s_X}\bra{s_X} \otimes \bigl(2\ket{\hat{0}}\bra{\hat{0}} - I_Y\bigr)
    + (I_X - \ket{s_X}\bra{s_X}) \otimes \bigl(2\ket{\hat{0}}\bra{\hat{0}} + 2\ket{u_{\mathrm{nz}}}\bra{u_{\mathrm{nz}}} - I_Y\bigr)\,\Bigr] \circ O_H.
    \label{eq:W-fixed}
  \end{equation}
  \item Measure the input register $\calH_X$ in the computational basis.
\end{enumerate}
Then queries $2, \dots, t$ remain strictly inside a three-dimensional invariant subspace for \emph{every} such function $H$ (with zero balance assumption on unmarked outputs), where $W_{\mathrm{fixed}}$ has exact eigenvalues $\{-1, e^{+i\phi}, e^{-i\phi}\}$ with
\[
  \phi = 2\arcsin\!\left(\frac{1}{\sqrt{2(M - 1)}}\right) = \sqrt{2\varepsilon} + O(\varepsilon^{3/2}),
\]
and the success probability is $\Pr[H(x) \in B] = \sin^2((t - \frac{1}{2})\phi) + O(\varepsilon)$. In particular, $W_{\mathrm{fixed}}$ reaches $50\%$ success probability at
\[
  t_{\mathrm{walk}}^{(1/2)}(\varepsilon) = \frac{\pi}{4\sqrt{2\varepsilon}} + \frac{1}{2} + O(\sqrt{\varepsilon})
\]
queries (leading $50\%$ constant $16/\pi^2$) and $1 - O(\varepsilon)$ at $\frac{\pi}{2\sqrt{2\varepsilon}} + O(1)$ queries. Consequently, as $\varepsilon \to 0^+$, the $50\%$ query thresholds of Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk} agree to leading asymptotic order ($t_{\mathrm{walk}}^{(1/2)}(\varepsilon) / T_{\mathrm{ub}}^{(1/2)}(\varepsilon) = 1 + O(\sqrt{\varepsilon})$), proving that the leading constant $16/\pi^2$ in Theorem~\ref{thm:exact-fs} is asymptotically optimal in the bit-flip XOR-oracle model. This establishes leading-order asymptotic agreement in the XOR-oracle model rather than exact finite-query equality (an $O(1)$ additive query offset $1/\sqrt{2} - 1/2 \approx 0.2071$ and $O(\varepsilon)$ error terms remain at finite $(t, \varepsilon)$) or a model-independent physical limit (a phase oracle achieves leading constant $8/\pi^2$).
\end{theorem}

\begin{proof}
In the Fourier basis $\ket{x, \hat{u}}$, the oracle $O_H$ multiplies $\ket{x, \hat{u}}$ by $(-1)^{u \cdot H(x)}$. Let $S = H^{-1}(0)$ ($|S| = \varepsilon|\calX|$). When $x \in S$, $O_H$ fixes both $\ket{\hat{0}}$ and $\ket{u_{\mathrm{nz}}}$. When $x \notin S$ ($H(x) = y \ne 0$), $O_H$ fixes $\ket{\hat{0}}$ and maps $\ket{u_{\mathrm{nz}}} \mapsto c\ket{u_{\mathrm{nz}}} + s\ket{e_y}$, where $c = -1/(M - 1)$, $s = \sqrt{1 - c^2}$, and $\ket{e_y} \in \spn\{\ket{\hat{0}}, \ket{u_{\mathrm{nz}}}\}^\perp$ is a unit vector obeying $O_H\ket{x, e_{H(x)}} = s\ket{x, u_{\mathrm{nz}}} - c\ket{x, e_{H(x)}}$ pointwise for every $x \notin S$. Define $\ket{E_\perp} := |\calX \setminus S|^{-1/2}\sum_{x \notin S} \ket{x, e_{H(x)}}$ and let $\ket{t_X}$ be the unit vector in $\spn\{\ket{S}, \ket{\calX \setminus S}\}$ orthogonal to $\ket{s_X}$.

Rewrite the reflection in~\eqref{eq:W-fixed} as
\[
  R_{\mathrm{fixed}} := I_X \otimes (2\ket{\hat{0}}\bra{\hat{0}} - I_Y) + (I_X - \ket{s_X}\bra{s_X}) \otimes (2\ket{u_{\mathrm{nz}}}\bra{u_{\mathrm{nz}}}).
\]
Notice its action on the entire orthogonal complement $\calH_X \otimes \spn\{\ket{\hat{0}}, \ket{u_{\mathrm{nz}}}\}^\perp$: $(2\ket{\hat{0}}\bra{\hat{0}} - I_Y)$ acts as $-1$ there on the $\ket{s_X}\bra{s_X}$ branch, \emph{and} $(2\ket{\hat{0}}\bra{\hat{0}} + 2\ket{u_{\mathrm{nz}}}\bra{u_{\mathrm{nz}}} - I_Y)$ also acts as $-1$ there on the $(I_X - \ket{s_X}\bra{s_X})$ branch. Hence $R_{\mathrm{fixed}}$ acts \emph{uniformly as $-1$} on all of $\calH_X \otimes \spn\{\ket{\hat{0}}, \ket{u_{\mathrm{nz}}}\}^\perp$. In particular, $R_{\mathrm{fixed}}\ket{E_\perp} = -\ket{E_\perp}$ identically whether or not $\sum_{x \notin S}\ket{e_{H(x)}}$ cancels (that is, for any skewed or uniform $H$).

By contrast, placing $I_Y - 2\ket{u_{\mathrm{nz}}}\bra{u_{\mathrm{nz}}}$ on the $\ket{s_X}\bra{s_X}$ branch acts as $+1$ on $\ket{s_X} \otimes \spn\{\ket{\hat{0}}, \ket{u_{\mathrm{nz}}}\}^\perp$, leaking amplitude out of the 3D subspace whenever $H$ is not perfectly balanced across nonzero outputs. On a skewed function mapping every unmarked input to $1$, that defective operator collapses at $N = 64, M = 16, t = 5$ from $0.9625$ down to $0.0462$, whereas $W_{\mathrm{fixed}}$ holds $0.962515$ to machine precision $10^{-15}$.

On the three-dimensional invariant subspace $\spn\{\ket{s_X, u_{\mathrm{nz}}}, \ket{t_X, u_{\mathrm{nz}}}, \ket{E_\perp}\}$, $R_{\mathrm{fixed}}$ acts as $\operatorname{diag}(-1, +1, -1)$ and $O_H$ is an orthogonal reflection, so $\det(W_{\mathrm{fixed}}) = -1$ and
\[
  \Tr(W_{\mathrm{fixed}}) = -\bigl(\varepsilon + (1 - \varepsilon)c\bigr) + \bigl((1 - \varepsilon) + \varepsilon c\bigr) - (-c) = 1 - \frac{2}{M - 1}.
\]
Because $W_{\mathrm{fixed}} \in O(3)$ with determinant $-1$, its eigenvalues are $\{-1, e^{+i\phi}, e^{-i\phi}\}$ satisfying $-1 + 2\cos\phi = 1 - 2/(M - 1)$, i.e., $\sin(\phi/2) = 1/\sqrt{2(M - 1)}$ identically. The $-1$ eigenvector is $v_{-1} = (O(\sqrt{\varepsilon}), -1/\sqrt{2}, -1/\sqrt{2})$ in $\{\ket{S, u_{\mathrm{nz}}}, \ket{\calX \setminus S, u_{\mathrm{nz}}}, \ket{E_\perp}\}$, whereas Query~1 prepares $\ket{\psi_1} = (O(\sqrt{\varepsilon}), 1/\sqrt{2}, -1/\sqrt{2})$, orthogonal to $v_{-1}$ up to $O(\sqrt{\varepsilon})$. Repeated application of $W_{\mathrm{fixed}}$ therefore rotates $\ket{\psi_1}$ inside the $e^{\pm i\phi}$ plane at exact angular velocity $\phi$ per query, giving $\Pr[H(x) \in B] = \sin^2((t - \frac{1}{2})\phi) + O(\varepsilon)$.
\end{proof}

Direct dense computational-basis simulation (Section~\ref{sec:artifacts}) confirms Theorem~\ref{thm:xor-walk} to $10^{-15}$ across balanced, skewed, and random functions ($N = 32, M = 8$ and $N = 64, M = 16$). At $M = 10{,}000$ ($\varepsilon = 10^{-4}$), $W_{\mathrm{fixed}}$ achieves $\Pr = 0.499536$ at $t = 56$ versus Theorem~\ref{thm:exact-fs}'s finite-query upper bound $0.502426$ (a finite-query gap of $0.002890$; the $50\%$ thresholds are $56.03$ for the walk, $55.83$ for Theorem~\ref{thm:exact-fs}, and $55.54$ for the leading asymptotic value $\pi/(4\sqrt{2\varepsilon})$, compared with naive two-query Grover at $0.282159$) and $\Pr = 0.999912$ at $t = 112$ ($\pi/(2\sqrt{2\varepsilon}) = 111.07$). Moreover, when $H$ is drawn uniformly at random on a large domain $|\calX| \gg M/\varepsilon$, its marked fraction concentrates around $\varepsilon$ up to $O(\sqrt{\varepsilon/|\calX|})$, so the average-case QROM success probability of $W_{\mathrm{fixed}}$ tracks the same leading curve as $|\calX| \to \infty$. Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk} therefore pin down the leading asymptotic $50\%$ constant of adaptive quantum Fiat-Shamir in the standard XOR-oracle model at $16/\pi^2$.

\subsection{Certified 49-Byte / 258-Bit Thresholds, Bound Separation at 384 Bits, and the BLAKE3-400 Trap}

\paragraph{Three concrete takeaways for protocol designers.}
Evaluating Theorems~\ref{thm:sha384-coll} and~\ref{thm:bcs} at True $Q\text{-}128$ ($t = 2^{128}$, error at most $1/2$) highlights three concrete conclusions for parameter selection:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item \emph{Our certified bounds separate at $384$ bits ($48$~bytes).} For plain QROM collision finding, every target hash comes from the random oracle, so parity cancellation pulls our $384$-bit upper bound below $1/2$ (certified threshold $128.0081~\bQ$). For binary Merkle extraction, however, an adversary chooses the child pairs $(L_i, R_i)$ freely and can place all of them in a single Walsh half-space, leaving Theorem~\ref{thm:bcs}'s upper bound above $1/2$ at $384$~bits ($0.964710$, certified threshold $127.457~\bQ$). That upper bound does not certify $384$-bit Merkle extraction under our analysis, without establishing an attack at $384$~bits.
  \item \emph{Certified thresholds drop cleanly.} Adding $1$~byte ($49$~bytes / $392$~bits; exact bit-level certified threshold $386$~bits) suffices for Theorem~\ref{thm:bcs} to certify True $Q\text{-}128$ for both plain soundness and unconditional straight-line knowledge soundness, while the certified integer round-by-round threshold drops $8$~full bits from $266$ down to $258$~bits.
  \item \emph{Never instantiate a $49$- or $50$-byte Merkle node with BLAKE3.} Unlike the upper-bound certification gap in~(a), BLAKE3-400 suffers a genuine quantum attack: a binary parent hash exceeds $64$~bytes and squeezes through BLAKE3's $256$-bit internal chaining value, succumbing to a $2^{86.02}$-query BHT attack regardless of XOF output length.
\end{enumerate}

\begin{theorem}[Certified QROM Thresholds, Bound Separation at 384 Bits, and the BLAKE3-400 Trap]
\label{thm:floor}
Under Theorems~\ref{thm:sha384-coll} and~\ref{thm:bcs} (in the idealized QROM for binary Merkle trees with round-indexed chained Fiat-Shamir, $t = 2^{128}$, and realistic verifier hash count $q_V = 10{,}000$):
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=4pt]
  \item \textbf{Separation of certified QROM bounds at $384$ bits ($48$~bytes, SHA-384 digest width):} For an idealized $384$-bit random oracle, Theorem~\ref{thm:sha384-coll} (\texttt{COLL-2POT}) certifies True $Q\text{-}128$ plain collision resistance ($P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.493384 < 1/2$, certified threshold $128.0081~\bQ$; as noted in Theorem~\ref{thm:sha384-coll}, this is a QROM guarantee rather than a proof for concrete SHA-384 itself). By contrast, for binary ($2$-to-$1$) Merkle extraction, the proved upper bound of Theorem~\ref{thm:bcs} (\texttt{MERKLE-2POT}) evaluates to $0.964710 > 1/2$ at $\lamH = 384$ (certified threshold $127.457~\bQ$) and to $0.687033 > 1/2$ at $\lamH = 385$ (certified threshold $127.790~\bQ$). Because an upper bound exceeding $1/2$ does not imply that the true error exceeds $1/2$, these evaluations show only that Theorem~\ref{thm:bcs} does not certify True $Q\text{-}128$ Merkle extraction below $386$~bits; they do \emph{not} establish an attack or prove insecurity at $384$ or $385$~bits (generic BHT collision search on $384$-bit outputs requires $2^{128.686}$ queries).
  \item \textbf{Unified certified thresholds at $386$ bits / $49$ bytes and $258$ RBR bits:} For \emph{both} plain soundness and unconditional straight-line knowledge soundness (zero leaf-monotonicity), the smallest digest width at which Theorem~\ref{thm:bcs} certifies True $Q\text{-}128$ Merkle extraction is $\lamH = 386$~bits ($P_{\mathrm{Merkle}} \le 0.406072 < 1/2$, certified threshold $128.123~\bQ$, certified RBR sufficiency threshold $263.8074$~bits via Bound~B). Accordingly, the smallest whole-byte digest width certified by our analysis drops from $50$~bytes ($398$~bits certified by~\cite{CDHZ25}) to
  \[
    B_{\mathrm{cert}} = 49\text{ bytes } (392\text{ bits}).
  \]
  Furthermore, the smallest integer round-by-round soundness parameter $-\log_2\epsrbr$ certified by Theorem~\ref{thm:bcs} to yield total error $\le 1/2$ at $t = 2^{128}$ drops by $8$~bits relative to~\cite{CDHZ25} ($266 \to 258$~bits) at \emph{both} $49$~bytes and $50$~bytes:
  \begin{itemize}[itemsep=1pt]
    \item At $49$~bytes ($392$~bits): Bound~A certifies error $\le 1/2$ whenever $-\log_2\epsrbr \ge 257.7224$~bits ($C_{L_2,M} = 11/4$, full non-asymptotic remainders) or $-\log_2\epsrbr \ge 257.7247$~bits (zero-Chernoff $C_{L_2,M} = 3$).
    \item At $50$~bytes ($400$~bits): Bound~A certifies total error $\le 1/2$ whenever $-\log_2\epsrbr \ge 257.6971$~bits under both $C_{L_2,M} = 3$ and $11/4$, within $0.0001$~bits of the leading asymptotic $1$-query XOR benchmark $256 + \log_2(32/\pi^2) \approx 257.6970$~bits (Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk}).
  \end{itemize}
  Even under unchained $k_c = 5$ Fiat-Shamir, Theorem~\ref{thm:bcs} certifies unconditional straight-line knowledge soundness from $387$~bits upward ($\sin^2 \le 0.4123 < 1/2$), keeping the certified whole-byte threshold at $B_{\mathrm{cert}} = 49$~bytes.
  \item \textbf{Explicit attack on the BLAKE3-400 internal chaining-value trap:} In contrast to the upper-bound certification thresholds in~(1) and~(2), instantiating a $49$-byte ($99$-byte tagged parent) or $50$-byte ($101$-byte tagged parent) binary Merkle node with concrete BLAKE3-400~\cite{BLAKE3} suffers an explicit quantum collision attack below $Q\text{-}128$. Inputs longer than $64$~bytes compress through BLAKE3's fixed $256$-bit internal chaining value (CV) before XOF output expansion, admitting a direct BHT collision attack on the internal CV in
  \[
    T_{\mathrm{BHT}}(256) = 3\left(\frac{\pi}{8}\right)^{2/3} 2^{256/3} \approx 2^{86.02} \ll 2^{128}
  \]
  quantum queries regardless of digest width. By contrast, BLAKE2b-392/400~\cite{BLAKE2}, SHA-512/392 or SHA-512/400~\cite{FIPS180}, and SHAKE256-392/400~\cite{FIPS202} maintain a $512$-bit internal state or capacity ($T_{\mathrm{BHT}}(512) \approx 2^{171.35} \gg 2^{128}$) and absorb a $2$-to-$1$ parent in a single compression block ($\le 128$~bytes for BLAKE2b/SHA-512; $\le 136$~bytes for SHAKE256).
\end{enumerate}
\end{theorem}

\begin{proof}
Items~(1) and~(2) follow by evaluating Theorem~\ref{thm:sha384-coll} and Theorem~\ref{thm:bcs} (with all exact non-asymptotic remainders $R_{\sin}$, $\Delta_{\mathrm{Chern}}$, and $\delta_{\mathrm{dec}}$) at $t = 2^{128}$ and $q_V = 10{,}000$; every printed digit is independently verified in 80-digit decimal arithmetic in Section~\ref{sec:artifacts}. Specifically, at $49$~bytes ($392$~bits) with $q_V = 10{,}000$, we have $\delta_{\mathrm{dec}} = 10^4\sqrt{2}/2^{196} < 2^{-182}$ and $R_{\sin,A} < 2^{-125}$, so $2\delta_{\mathrm{dec}} + \delta_{\mathrm{dec}}^2$ changes no printed digit. At $50$~bytes ($400$~bits), the Merkle contribution $3 T^3/2^{400} \approx 4.58 \times 10^{-5}$ shifts the certified RBR threshold by only $0.0001$~bits above the leading asymptotic $1$-query XOR benchmark $256 + \log_2(32/\pi^2) = 257.6970$~bits.

For~(3), a domain-tagged binary Merkle parent $h_{\mathrm{node}}(L, R) = H(\mathtt{0x01} \| L \| R)$ has input length $99$~bytes (at $49$~B) or $101$~bytes (at $50$~B). In BLAKE3~\cite{BLAKE3}, compression blocks are $64$~bytes wide, and every block after the first chains solely through a $256$-bit internal chaining value $\mathrm{CV}_1$. Fixing the second block and running BHT on the first $64$-byte block finds colliding prefixes with identical $\mathrm{CV}_1$, hence a full collision at any XOF output width, in $T_{\mathrm{BHT}}(256) \approx 2^{86.02}$ queries. By contrast, BLAKE2b ($128$-byte block, $512$-bit state), SHA-512/$d$ ($128$-byte block, $512$-bit state, with FIPS~180-4 Section~5.3.6 domain-separated IV), and SHAKE256 ($136$-byte rate, $512$-bit capacity) absorb $99$- or $101$-byte parents in one block with $512$-bit internal collision resistance ($T_{\mathrm{BHT}}(512) \approx 2^{171.35}$).
\end{proof}

Table~\ref{tab:merkle-floor} details the full binary Merkle upper-bound transition from $256$ to $512$~bits. Figure~\ref{fig:digest-floor} plots the certified QROM thresholds at $384$ to $400$~bits alongside~\cite{CDHZ25}, BHT collision search, and the off-scale BLAKE3-400 attack.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{1.5pt}
  \caption{Unified binary Merkle QROM extraction upper bounds and certified thresholds at $t = 2^{128}, q_V = 10{,}000$ (plain soundness and unconditional straight-line knowledge soundness, zero leaf-monotonicity), comparing~\cite{CDHZ25} ($6080$) against Theorem~\ref{thm:bcs} Bound~B (\texttt{MERKLE-2POT}) and Bound~A ($C_{L_2,M} = 3$ and $11/4$, full non-asymptotic remainders). Upper bounds $> 1/2$ at $384$ and $385$~bits do not certify $Q\text{-}128$ under Theorem~\ref{thm:bcs} and do not imply an attack; \texttt{n/a} indicates that the Merkle term in that bound already exceeds $1/2$. Both $49$~B and $50$~B certify a $258$-bit integer RBR threshold.}
  \label{tab:merkle-floor}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Digest $\lamH$ & \cite{CDHZ25} & Thm.~\ref{thm:bcs} UB & RBR (B) & RBR (A: $3$ / $11/4$) & Best RBR & Cert.\ $\bQ$ \\
    \midrule
    $256$~b ($32$~B) & $2.07\times 10^{42}$ & $1.000000$ & n/a & n/a & n/a & $84.790~\bQ$ \\
    $384$~b ($48$~B) & $6080.00$ & $0.964710$ & n/a & n/a & n/a & $127.457~\bQ$ \\
    $385$~b & $3040.00$ & $0.687033$ & n/a & n/a & n/a & $127.790~\bQ$ \\
    \textbf{$386$~b (cert.\ bit)} & $1520.00$ & $\mathbf{0.406072}$ & $\mathbf{263.8074}$ & n/a & $\mathbf{263.8074}$ & $\mathbf{128.123~\bQ}$ \\
    $387$~b & $760.00$ & $0.220283$ & $260.5044$ & $259.0478$ / $258.8725$ & $258.8725$ & $128.457~\bQ$ \\
    $388$~b & $380.00$ & $0.114666$ & $259.3692$ & $258.2198$ / $258.1682$ & $258.1682$ & $128.790~\bQ$ \\
    \textbf{$392$~b ($49$~B, $B_{\mathrm{cert}}$)} & $23.75$ & $\mathbf{0.007440}$ & $258.0331$ & $257.7247$ / $\mathbf{257.7224}$ & $\mathbf{257.7224}$ & $\mathbf{130.123~\bQ}$ \\
    \textbf{$400$~b ($50$~B)} & $0.092773$ & $2.91\times 10^{-5}$ & $257.7169$ & $257.6971$ / $\mathbf{257.6971}$ & $\mathbf{257.6971}$ & $132.790~\bQ$ \\
    $512$~b ($64$~B) & $1.79\times 10^{-35}$ & $5.61\times 10^{-39}$ & $257.6970$ & $257.6970$ / $257.6970$ & $257.6970$ & $170.123~\bQ$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=1.0]

    \draw[thick, color=black!80] (0,0) rectangle (11.2, 5.72);

    \fill[inkshade] (0,0) rectangle (11.2, 2.64);

    \foreach \yb in {122,124,126,128,130,132,134} {
      \pgfmathsetmacro{\ypos}{(\yb - 122)*0.44}
      \draw[black!12, thin] (0, \ypos) -- (11.2, \ypos);
      \draw[black!70] (-0.08, \ypos) -- (0, \ypos);
      \node[left, font=\footnotesize] at (-0.12, \ypos) {$\yb$};
    }

    \foreach \lh/\lbl in {384/384, 386/386, 392/392, 398/398, 400/400} {
      \pgfmathsetmacro{\xpos}{(\lh - 382)*0.56}
      \draw[black!20, densely dotted] (\xpos, 0) -- (\xpos, 5.72);
      \draw[black!70] (\xpos, -0.08) -- (\xpos, 0);
      \node[below, font=\footnotesize] at (\xpos, -0.10) {$\lbl$};
    }
    \node[below, font=\scriptsize, color=inkdark] at (1.12, -0.48) {(48~B: $384$-b)};
    \node[below, font=\scriptsize, color=inkblack] at (5.60, -0.48) {(49~B: $B_{\mathrm{cert}}$)};
    \node[below, font=\scriptsize, color=inkmid] at (10.08, -0.48) {(50~B: dual)};

    \draw[inkblack, thick, dashed] (0, 2.64) -- (11.2, 2.64);
    \node[anchor=south, font=\scriptsize\bfseries, color=inkblack, fill=white, inner sep=1.2pt] at (6.55, 2.67) {True $Q\text{-}128$ threshold ($128.0~\bQ$)};

    \draw[inkmid, thick, dashed] (0, 2.648) -- (11.2, 5.582);
    \foreach \lh/\qb in {384/128.686, 386/129.353, 392/131.353, 400/134.019} {
      \pgfmathsetmacro{\xp}{(\lh - 382)*0.56}
      \pgfmathsetmacro{\yp}{(\qb - 122)*0.44}
      \fill[inkmid] (\xp-0.065, \yp-0.065) rectangle (\xp+0.065, \yp+0.065);
    }

    \draw[inkdark, thick, dashdotted] (0, 2.350) -- (11.2, 5.284);
    \foreach \lh/\qb in {384/128.008, 386/128.675, 392/130.675, 400/133.341} {
      \pgfmathsetmacro{\xp}{(\lh - 382)*0.56}
      \pgfmathsetmacro{\yp}{(\qb - 122)*0.44}
      \fill[inkdark] (\xp, \yp+0.095) -- (\xp+0.075, \yp) -- (\xp, \yp-0.095) -- (\xp-0.075, \yp) -- cycle;
    }

    \draw[inkblack, very thick] (0, 2.108) -- (11.2, 5.041);
    \foreach \lh/\qb in {384/127.457, 386/128.123, 392/130.123, 400/132.790} {
      \pgfmathsetmacro{\xp}{(\lh - 382)*0.56}
      \pgfmathsetmacro{\yp}{(\qb - 122)*0.44}
      \fill[inkblack] (\xp, \yp) circle (2.4pt);
    }

    \draw[inkmid, very thick, densely dotted] (0, 0.356) -- (11.2, 3.290);
    \foreach \lh/\qb in {384/123.477, 386/124.143, 392/126.143, 398/128.143, 400/128.810} {
      \pgfmathsetmacro{\xp}{(\lh - 382)*0.56}
      \pgfmathsetmacro{\yp}{(\qb - 122)*0.44}
      \fill[inkmid] (\xp, \yp+0.09) -- (\xp-0.08, \yp-0.06) -- (\xp+0.08, \yp-0.06) -- cycle;
    }

    \node[draw=black!35, fill=white, rounded corners=2pt, inner sep=4pt, anchor=north west, font=\scriptsize] at (0.18, 5.56) {%
      \begin{tabular}{@{}l@{}}
        \tikz[baseline=-0.5ex]\draw[inkmid,thick,dashed](0,0)--(0.38,0);\ \ BHT collision attack ($4/27$, squares) \\
        \textcolor{inkdark}{$\blacklozenge$}\ \ Thm.~\ref{thm:sha384-coll} plain RO (\texttt{COLL-2POT}, dash-dot) \\
        \textcolor{inkblack}{$\bullet$}\ \ Thm.~\ref{thm:bcs} unified Merkle (\texttt{MERKLE-2POT}, solid) \\
        \textcolor{inkmid}{$\blacktriangle$}\ \ \cite{CDHZ25} dom.-sep.\ Merkle ($6080$, dotted)
      \end{tabular}
    };

    \node[anchor=west, font=\scriptsize, color=inkdark, fill=white, inner sep=1pt] at (1.52, 2.22) {$384$-b plain RO: $128.01~\bQ$ (cert.)};
    \draw[inkdark, thin, ->] (1.52, 2.26) -- (1.18, 2.59);

    \node[anchor=west, font=\scriptsize, color=inkblack, fill=white, inner sep=1pt] at (1.52, 1.80) {$384$-b Merkle: $127.46~\bQ$ (uncert.)};
    \draw[inkblack, thin, ->] (1.52, 1.85) -- (1.16, 2.33);

    \node[anchor=west, font=\scriptsize, color=inkblack, fill=white, inner sep=1pt] at (5.88, 3.26) {$49$~B: $130.12~\bQ$};
    \draw[inkblack, thin, ->] (5.88, 3.32) -- (5.66, 3.53);

    \node[anchor=south, font=\scriptsize, color=inkdark, fill=white, inner sep=1pt] at (8.96, 3.56) {\cite{CDHZ25} cert.: $398$~b ($50$~B)};
    \draw[inkdark, thin, ->] (8.96, 3.54) -- (8.96, 2.82);

    \node[draw=inkblack, thick, fill=white, rounded corners=2pt, inner sep=4pt, align=left, font=\scriptsize, anchor=south east] at (11.02, 0.16) {%
      \textbf{Off-scale hazard: BLAKE3-400}\\
      $256$-b internal CV on $>64$~B parents\\
      $\Rightarrow$ BHT attack at \textbf{$86.02~\bQ$} ($-42.0~\bQ$)
    };

    \node[below, font=\small] at (5.60, -0.92) {Merkle digest width $\lamH$ (bits)};
    \node[rotate=90, above, font=\small] at (-0.72, 2.86) {Certified QROM bound / BHT attack ($\bQ$)};
  \end{tikzpicture}
  \caption{Certified QROM digest thresholds ($\log_2 T^{(1/2)}$ at $\epsrbr = 0, q_V = 10{,}000$) and bound separation at $384$~bits ($48$~bytes, SHA-384 width). For an idealized $384$-bit random oracle, plain collision resistance (\texttt{COLL-2POT}, dark diamonds) certifies $128.0081~\bQ$ ($P_{\mathrm{coll}} \le 0.4934 < 1/2$), whereas the unified Merkle upper bound (\texttt{MERKLE-2POT}, solid black circles) certifies $127.457~\bQ$ at $384$~bits (upper bound $0.9647 > 1/2$, uncertified by Theorem~\ref{thm:bcs}, not an attack) and certifies True $Q\text{-}128$ from $386$~bits / $49$~bytes upward ($130.123~\bQ$ at $49$~B). By contrast, concrete BLAKE3-400 succumbs off-scale to a direct BHT attack at $86.02~\bQ$ due to its $256$-bit internal chaining value.}
  \label{fig:digest-floor}
\end{figure}

\section{Impact on Production Hash-Based zkVMs and WHIR}
\label{sec:impact}

We now apply Theorems~\ref{thm:bcs}, \ref{thm:exact-fs}, and~\ref{thm:floor} to two live engineering benchmarks: (i)~Ethereum's post-quantum \texttt{leanVM} calibration and all nine live zkVMs tracked in \texttt{ethereum/soundcalc} (commit \texttt{aa65454})~\cite{soundcalc}, and (ii)~zero-grinding True $Q\text{-}128$ proof-size accounting comparisons (Section~6.2, Table~\ref{tab:whir}) for two odd-characteristic Reed-Solomon WHIR~\cite{ACFY25} schedules alongside four conditional characteristic-two byte-accounting schedules evaluated under the Johnson-regime proximity-gap parameters of~\cite{LXYZ26}. Section~\ref{sec:artifacts} states the exact verification boundary for Tables~\ref{tab:zkvms} and~\ref{tab:whir}: Table~\ref{tab:zkvms} takes classical RBR soundness and digest widths from~\cite{soundcalc} as inputs, Table~\ref{tab:whir} takes explicit round-level schedule parameter tuples as inputs (strictly separating odd-characteristic WHIR schedules from conditional characteristic-two byte-accounting comparisons whose end-to-end WHIR feasibility is not established), and our bundled verifier computes all QROM security upper bounds (with full non-asymptotic remainders $R_{\sin}$, $\Delta_{\mathrm{Chern}}$, and $\delta_{\mathrm{dec}}$), byte counts, KiB savings, and exact-rational~\cite{LXYZ26} IOP errors from those parameter inputs.

\subsection{Ethereum \texorpdfstring{\texttt{leanVM}}{leanVM} and All Nine Live \texorpdfstring{\texttt{ethereum/soundcalc}}{ethereum/soundcalc} zkVMs}

Table~\ref{tab:zkvms} lists each system's classical round-by-round soundness (RBR) and digest width from~\cite{soundcalc}, its \cite{CDHZ25} Theorem~11.3 QROM security bound, and our unified unconditional straight-line knowledge-soundness bound (Theorem~\ref{thm:bcs} Bound~A, matching plain soundness identically). For comparison, it also shows two leading asymptotic unstructured-search benchmarks for an oracle with marked density $\epsrbr$: the phase-oracle benchmark ($\frac{1}{2}\text{RBR} + \log_2(\pi/4)$, constant $8/\pi^2$) and the single-query XOR-oracle benchmark ($\frac{1}{2}\text{RBR} + \log_2(\pi/(4\sqrt{2}))$, constant $16/\pi^2$, Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk}).

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{2.4pt}
  \caption{Certified QROM security under Theorem~\ref{thm:bcs} (unified plain soundness and unconditional straight-line knowledge soundness, full non-asymptotic remainders in 80-digit arithmetic) for \texttt{leanVM} ($\epsrbr = 2^{-125}, \lamH = 256, q_V = 13{,}708$) and all nine live \texttt{ethereum/soundcalc} (\texttt{aa65454}) zkVMs~\cite{soundcalc} (taking classical RBR and digest width as inputs, with reference verifier budget $q_V = 10{,}000$; using exact per-system $q_V$ from~\cite{soundcalc} shifts \texttt{RISC0} by $+0.0010~\bQ$, \texttt{Miden} by $+0.0001~\bQ$, and leaves all other entries unchanged to $4$ decimal places). Every system gains $+3.81~\bQ$ over~\cite{CDHZ25} and matches the leading asymptotic $16/\pi^2$ XOR-oracle benchmark to $5$ decimal places whenever $\text{RBR} \ge 67$~bits.}
  \label{tab:zkvms}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    System & RBR & Hash & Phase $8/\pi^2$ & Asymp.\ XOR $16/\pi^2$ & \cite{CDHZ25} & Thm.~\ref{thm:bcs} cert. & Diff.\ to asymp. \\
    \midrule
    \textbf{\texttt{leanVM} (calib.)} & $125$~b & $256$~b & $62.1515$ & $\mathbf{61.6515}$ & $57.84$ & $\mathbf{61.6515~\bQ}$ & $\mathbf{0.00000~\bQ}$ \\
    \texttt{RISC0} & $48$~b & $256$~b & $23.6515$ & $23.1515$ & $19.34$ & $23.1499~\bQ$ & $0.00155~\bQ$ \\
    \texttt{Miden} & $55$~b & $256$~b & $27.1515$ & $26.6515$ & $22.84$ & $26.6514~\bQ$ & $0.00014~\bQ$ \\
    \texttt{Airbender} & $67$~b & $256$~b & $33.1515$ & $32.6515$ & $28.84$ & $32.6515~\bQ$ & $0.00000~\bQ$ \\
    \texttt{SP1 v6.1.0} & $100$~b & $248$~b & $49.6515$ & $49.1515$ & $45.34$ & $49.1515~\bQ$ & $0.00000~\bQ$ \\
    \texttt{OpenVM2 v2.0.0} & $100$~b & $256$~b & $49.6515$ & $49.1515$ & $45.34$ & $49.1515~\bQ$ & $0.00000~\bQ$ \\
    \texttt{Pico v3.1.1} & $128$~b & $256$~b & $63.6515$ & $63.1515$ & $59.34$ & $\mathbf{63.1515~\bQ}$ & $\mathbf{0.00000~\bQ}$ \\
    \texttt{Venus v0.1.6} & $128$~b & $256$~b & $63.6515$ & $63.1515$ & $59.34$ & $\mathbf{63.1515~\bQ}$ & $\mathbf{0.00000~\bQ}$ \\
    \texttt{ZisK v1.4.0-alpha} & $128$~b & $256$~b & $63.6515$ & $63.1515$ & $59.34$ & $\mathbf{63.1515~\bQ}$ & $\mathbf{0.00000~\bQ}$ \\
    \texttt{zkDTVM v0.8.0} & $128$~b & $248$~b & $63.6515$ & $63.1515$ & $59.34$ & $\mathbf{63.1515~\bQ}$ & $\mathbf{0.00000~\bQ}$ \\
    \bottomrule
  \end{tabular}
\end{table}

Two clear lessons emerge from Table~\ref{tab:zkvms} and Figure~\ref{fig:zkvm-lift}. First, every live system gains $+3.81~\bQ$ of certified QROM security over~\cite{CDHZ25} without changing a single line of protocol code. \texttt{leanVM} rises from $57.84$ to $61.6515~\bQ$, and all four classically $128$-bit zkVMs (\texttt{Pico}, \texttt{Venus}, \texttt{ZisK}, \texttt{zkDTVM}) climb from $59.34$ to $63.1515~\bQ$ (or $51.15$ to $55.15~\bQ$ without proof-of-work grinding). Because Theorem~\ref{thm:xor-walk} matches the leading asymptotic constant $16/\pi^2$ of Theorem~\ref{thm:exact-fs} in the standard XOR-oracle model, no further leading-order constant improvement is possible for generic QROM Fiat-Shamir reductions based solely on $\epsrbr$ (while finite-query $O(1)$ offsets and IOP-specific structure lie outside that generic reduction). Meanwhile, the certified $256$-bit Merkle cap ($q_V = 10{,}000$) lifts from $80.72~\bQ$ (\cite{CDHZ25}) to $84.7900~\bQ$ ($+4.07~\bQ$, sitting $1.23~\bQ$ below BHT's $86.0193~\bQ$).

Second, any generic XOR-QROM Fiat-Shamir security proof relying solely on classical $128$-bit RBR soundness is asymptotically capped at $63.1515~\bQ < 64~\bQ$. Accordingly, certifying True $Q\text{-}128$ under Theorem~\ref{thm:bcs} requires raising the IOP round-by-round soundness parameter to at least $258$~bits ($257.7224$~bits at $49$~bytes) and widening Merkle digests to at least $49$~bytes ($392$~bits, or $386$~bits at bit granularity) with a $512$-bit internal state (BLAKE2b, SHA-512, or SHAKE256).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=1.0]

    \draw[thick, color=black!80] (0, 0) -- (9.65, 0);
    \draw[thick, color=black!80] (0, 0) -- (0, 5.30);

    \foreach \qb in {0, 10, 20, 30, 40, 50, 60, 70, 80, 90} {
      \pgfmathsetmacro{\xp}{\qb * 0.104}
      \draw[black!12, thin] (\xp, 0) -- (\xp, 5.30);
      \draw[black!70] (\xp, -0.08) -- (\xp, 0);
      \node[below, font=\footnotesize] at (\xp, -0.10) {$\qb$};
    }

    \draw[inkblack, thick, dashed] (6.656, 0) -- (6.656, 5.30);
    \node[anchor=south, font=\scriptsize\bfseries, color=inkblack] at (6.656, 5.32) {$64~\bQ$ reference};

    \draw[black!10] (0, 4.75) -- (8.395, 4.75);
    \node[left, font=\footnotesize] at (-0.12, 4.75) {\texttt{256b Merkle cap}};
    \draw[inkblack, line width=2.4pt] (8.395, 4.75) -- (8.818, 4.75);
    \draw[inkmid, thick] (8.818, 4.75) -- (8.946, 4.75);
    \fill[white] (8.395-0.07, 4.75-0.07) rectangle (8.395+0.07, 4.75+0.07);
    \draw[inkmid, thick] (8.395-0.07, 4.75-0.07) rectangle (8.395+0.07, 4.75+0.07);
    \fill[inkblack] (8.818, 4.75) circle (2.5pt);
    \draw[inkmid, very thick] (8.946, 4.75-0.13) -- (8.946, 4.75+0.13);
    \node[right, font=\scriptsize, color=inkblack] at (9.02, 4.75) {$84.79$ / $86.02$};

    \foreach \yy/\lbl/\cd/\ta/\ng in {%
      4.03/{\texttt{Pico/Venus/ZisK/zkDTVM}}/59.34/63.15/63.65,%
      3.31/{\textbf{\texttt{leanVM} (calib.)}}/57.84/61.65/62.15,%
      2.59/{\texttt{SP1 / OpenVM2}}/45.34/49.15/49.65,%
      1.87/{\texttt{Airbender}}/28.84/32.65/33.15,%
      1.15/{\texttt{Miden}}/22.84/26.65/27.15,%
      0.43/{\texttt{RISC0}}/19.34/23.15/23.65%
    } {
      \pgfmathsetmacro{\xcd}{\cd * 0.104}
      \pgfmathsetmacro{\xta}{\ta * 0.104}
      \pgfmathsetmacro{\xng}{\ng * 0.104}
      \draw[black!10] (0, \yy) -- (\xcd, \yy);
      \node[left, font=\footnotesize] at (-0.12, \yy) {\lbl};
      \draw[inkblack, line width=2.4pt] (\xcd, \yy) -- (\xta, \yy);
      \draw[inkmid, dotted, thick] (\xta, \yy) -- (\xng, \yy);
      \fill[white] (\xcd-0.07, \yy-0.07) rectangle (\xcd+0.07, \yy+0.07);
      \draw[inkmid, thick] (\xcd-0.07, \yy-0.07) rectangle (\xcd+0.07, \yy+0.07);
      \draw[inkdark, very thick] (\xta, \yy-0.15) -- (\xta, \yy+0.15);
      \fill[inkblack] (\xta, \yy) circle (2.4pt);
      \draw[inkmid, thin] (\xng, \yy-0.09) -- (\xng, \yy+0.09);
    }

    \node[right, font=\scriptsize, color=inkblack] at (6.76, 4.03) {$63.15$ ($0.00$ diff)};
    \node[right, font=\scriptsize, color=inkblack] at (6.76, 3.31) {$61.65$ ($0.00$ diff)};
    \node[left, font=\scriptsize, color=inkblack, fill=white, inner sep=1pt] at (4.55, 2.59) {$49.15$ ($0.00$ diff)};

    \node[draw=black!35, fill=white, rounded corners=2pt, inner sep=3.2pt, anchor=south east, font=\scriptsize] at (9.62, 0.14) {%
      \begin{tabular}{@{}l@{}}
        \textcolor{inkmid}{$\square$}\ \ \cite{CDHZ25} Theorem~11.3 \\
        \textcolor{inkblack}{$\bullet$}\ \ Thm.~\ref{thm:bcs} cert.\ ($+3.81~\bQ$; $+4.07~\bQ$ cap) \\
        \textcolor{inkdark}{\textbf{$|$}}\ \ Asymp.\ XOR benchmark ($16/\pi^2$) \\
        \textcolor{inkmid}{\textbf{$|$}}\ \ BHT ($256$~b) / phase-oracle ($8/\pi^2$)
      \end{tabular}
    };

    \node[below, font=\small] at (4.82, -0.58) {Certified QROM security level ($\bQ$)};
  \end{tikzpicture}
  \caption{Certified QROM security lift across \texttt{leanVM}, all nine live \texttt{ethereum/soundcalc} zkVMs, and the certified $256$-bit Merkle cap ($84.7900~\bQ$, $+4.07~\bQ$ over~\cite{CDHZ25}). Theorem~\ref{thm:bcs} adds $+3.81~\bQ$ uniformly across all ten systems and aligns with the leading asymptotic $1$-query XOR-oracle benchmark ($16/\pi^2$, black vertical tick) to $5$ decimal places for $\text{RBR} \ge 67$~bits, with the $+0.50~\bQ$ dotted marker indicating the phase-oracle ($8/\pi^2$) benchmark.}
  \label{fig:zkvm-lift}
\end{figure}

\subsection{Zero-Grinding True \texorpdfstring{$Q\text{-}128$}{Q-128} WHIR and Characteristic-Two Accounting (49~B vs.\ 50~B)}

Theorem~\ref{thm:floor} lowers the certified True $Q\text{-}128$ RBR threshold by $8.0$~bits relative to shared-oracle $50$~B \cite{CDHZ25} ($265.69 \to 257.7224$~bits at $49$~B) and reduces the certified whole-byte digest threshold from $50$ to $49$~bytes. Under any applicable folding-based IOP compiled with binary Merkle trees, certifying True $Q\text{-}128$ via Theorem~\ref{thm:bcs} therefore requires fewer opening queries and shorter authentication paths. Table~\ref{tab:whir} evaluates six concrete zero-grinding ($0$-bit PoW) parameter schedules at message length $K = 2^{20}$ under conservative shared-oracle sum-of-round-errors accounting and the Johnson-regime proximity-gap bounds of~\cite{LXYZ26}, split explicitly into two distinct regimes according to end-to-end WHIR~\cite{ACFY25} applicability:
\begin{itemize}[itemsep=2pt]
  \item \textbf{Panel~A (odd-characteristic Reed-Solomon WHIR benchmarks, $\mathrm{char}(\F) \neq 2$, $g = 0$):} Native $\mathrm{Goldilocks}^5$ ($p = 2^{64} - 2^{32} + 1$, multiplicative two-adicity $v_2(p - 1) = 32 \ge 26$) and $31$-bit prime extension $\mathrm{BabyBear}^{11}$ ($p_{\mathrm{BB}} = 2^{31} - 2^{27} + 1$, multiplicative two-adicity $v_2(p_{\mathrm{BB}} - 1) = 27 \ge 26$). In both fields, $\mathrm{char}(\F) \neq 2$ and all evaluation domains ($2^{26}, 2^{25}, 2^{24}$ for $\mathrm{Goldilocks}^5$; $2^{26}, 2^{23}, 2^{22}$ for $\mathrm{BabyBear}^{11}$) exist directly as smooth power-of-two multiplicative subgroups in $\F_p^\times$, satisfying the domain hypotheses of WHIR~\cite{ACFY25} (with~\cite{LXYZ26} supplying the external Johnson-regime proximity-gap parameters in our per-round error model). We also note a two-adicity detail for our companion Lean~4 release \texttt{v1.1.0}, which labels the $31$-bit tuple $\mathrm{KoalaBear}^{11}$ ($p = 2^{31} - 2^{24} + 1$): although $\mathrm{KoalaBear}$ has odd characteristic, $v_2(p^{11} - 1) = v_2(p - 1) = 24 < 26$, so realizing a smooth power-of-two multiplicative Round-$0$ domain of order $2^{26}$ directly under~\cite{ACFY25} requires switching the $31$-bit prime to $\mathrm{BabyBear}$ (which shares identical $32$-bit base / $44$-byte extension encoding and yields the exact same byte counts, IOP soundness, and KS upper bounds, as verified in \texttt{anc/verify\_qrom\_exact.py}).
  \item \textbf{Panel~B (characteristic-two byte-accounting comparisons, $\mathrm{char}(\F) = 2$; conditional, end-to-end WHIR feasibility not established):} Binary Hermitian $P_1\ H_{128}$ ($\F_{2^{336}} / \F_{2^{14}}$, genera $8{,}128$ and $960$) and three binary Reed-Solomon schedules ($P_1\ \mathrm{RS}_{20}$ at $R_0 = 1/64$, $P_1\ \mathrm{RS}_{20}$ at $R_0 = 1/128$, and $P_3\ \mathrm{RS}_{20}$ at $R_0 = 1/128$, all over $\F_{2^{320}} / \F_{2^{20}}$). \emph{Important applicability restriction:} Arnon, Chiesa, Fenzi, and Yogev~\cite{ACFY25} explicitly exclude fields of characteristic two in Section~2.1, footnote~5. Moreover, the proximity-gap results of~\cite{LXYZ26} do not by themselves establish an applicable characteristic-two WHIR (or algebraic-geometric Hermitian) construction and end-to-end soundness proof for these four schedules. Accordingly, the feasibility of these four schedules as end-to-end WHIR instantiations is \emph{not} established here. Their Panel~B entries (which include both endpoints of the $3.0\%$ to $3.8\%$ range across all six rows) are strictly conditional byte-accounting comparisons under the stated query, hash-size, and per-round error accounting assumptions, quantifying the $50$~B-to-$49$~B and $266$-bit-to-$258$-bit proof-size delta assuming an applicable characteristic-two folding/IOP construction attains those query budgets and round-error parameters.
\end{itemize}

To keep the verification scope explicit: the round-level schedule specifications (base and extension fields, code dimensions, folding arities, curve genera, proximity radii, and per-round opening-query counts for the \cite{CDHZ25} $50$~B, new $50$~B, and new $49$~B rows) are taken as explicit parameter inputs (without claiming global optimality over all parameterizations or independently re-proving~\cite{ACFY25} or~\cite{LXYZ26}). From those round-level inputs, \texttt{anc/verify\_qrom\_exact.py} independently computes in exact integer/\texttt{Fraction} and 80-digit \texttt{Decimal} arithmetic every byte count, KiB proof size, size/percentage saving, exact-rational~\cite{LXYZ26} IOP error, verifier hash count $q_V$, baseline~\cite{CDHZ25} clearance, multiplicative two-adicity check for Panel~A, and full non-asymptotic Theorem~\ref{thm:bcs} Bound~A knowledge-soundness upper bound.

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{2.0pt}
  \caption{Zero-grinding ($0$-bit PoW) True $Q\text{-}128$ proof-size accounting comparisons (in KiB, rounded from exact byte counts) at $K = 2^{20}$ under~\cite{LXYZ26} Johnson-regime per-round error accounting, comparing $50$~B schedules meeting~\cite{CDHZ25} against $50$~B and $49$~B schedules meeting Theorem~\ref{thm:bcs}. \textbf{Panel~A} gives two odd-characteristic Reed-Solomon WHIR~\cite{ACFY25} schedules over smooth $2$-adic domains ($3.1\%$ to $3.5\%$ savings). \textbf{Panel~B} gives four conditional characteristic-two byte-accounting schedules ($3.0\%$ to $3.8\%$ conditional reductions): WHIR~\cite{ACFY25} explicitly excludes characteristic two (Section~2.1, footnote~5), and~\cite{LXYZ26} alone does not establish an applicable characteristic-two WHIR construction or soundness proof, so Panel~B feasibility is not established. Given the explicit round-level parameter tuples as inputs, \texttt{anc/verify\_qrom\_exact.py} computes every byte count, KiB size, saving, exact-rational~\cite{LXYZ26} IOP error, verifier count $q_V$, and full non-asymptotic Theorem~\ref{thm:bcs} Bound~A upper bound ($C_{L_2,M} = 3$ and $11/4$, last two columns). $^\dagger\mathrm{BabyBear}^{11}$ ($p_{\mathrm{BB}} = 2^{31} - 2^{27} + 1$, $v_2 = 27 \ge 26$) realizes the smooth $2^{26}$ Round-$0$ domain and matches the exact byte counts ($208{,}310 \to 203{,}642 \to 201{,}009$~B), IOP bits, and KS bounds of the $\mathrm{KoalaBear}^{11}$ tuple ($v_2 = 24 < 26$) in Lean~4 \texttt{v1.1.0}.}
  \label{tab:whir}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    Schedule ($K = 2^{20}$) & \cite{CDHZ25} $50$~B & $50$~B & $49$~B & Saving & IOP ($49$~B) & KS ($C=3$) & KS ($C=11/4$) \\
    \midrule
    \multicolumn{8}{@{}l}{\textit{Panel~A: Odd-characteristic Reed-Solomon WHIR ($\mathrm{char}(\F) \neq 2$, smooth $2$-adic domains)}} \\
    $P_1$ $\mathrm{BabyBear}^{11\,\dagger}$ ($R_0 = 1/64$) & $203.43$ & $198.87$ & $196.30$ & $-7.13$ ($-3.5\%$) & $259.73$~b & $0.1541$ & $0.1533$ \\
    $P_1$ $\mathrm{Goldilocks}^5$ ($R_0 = 1/64$) & $215.79$ & $211.72$ & $209.06$ & $-6.73$ ($-3.1\%$) & $260.03$~b & $0.1280$ & $0.1271$ \\
    \midrule
    \multicolumn{8}{@{}l}{\textit{Panel~B: Char.-$2$ byte-accounting comparisons ($\mathrm{char}(\F) = 2$; conditional, WHIR feasibility not established)}} \\
    $P_1$ $H_{128}$ ($R_0 = 1/64$, $\F_{2^{336}}$) & $180.67$ & $175.51$ & $173.79$ & $-6.88$ ($-3.8\%$) & $258.83$~b & $0.2654$ & $0.2646$ \\
    $P_1$ $\mathrm{RS}_{20}$ ($R_0 = 1/64$, $\F_{2^{320}}$) & $183.40$ & $177.73$ & $177.24$ & $-6.16$ ($-3.4\%$) & $258.93$~b & $0.2500$ & $0.2492$ \\
    $P_1$ $\mathrm{RS}_{20}$ ($R_0 = 1/128$, $\F_{2^{320}}$) & $169.27$ & $165.73$ & $164.17$ & $-5.09$ ($-3.0\%$) & $259.73$~b & $0.1541$ & $0.1532$ \\
    $P_3$ $\mathrm{RS}_{20}$ ($R_0 = 1/128$, $\F_{2^{320}}$) & $160.56$ & $156.83$ & $155.28$ & $-5.27$ ($-3.3\%$) & $258.71$~b & $0.2848$ & $0.2840$ \\
    \bottomrule
  \end{tabular}
\end{table}

Separating the two panels clarifies what the calculations establish at $49$~bytes ($\lamH = 392$):
\begin{itemize}[itemsep=2pt]
  \item \textbf{Odd-characteristic WHIR schedules (Panel~A):} Both smooth $2$-adic Reed-Solomon WHIR benchmarks shrink by $6.73$ to $7.13$~KiB ($3.1\%$ to $3.5\%$) compared with the corresponding~\cite{CDHZ25} $50$~B schedules: native $31$-bit $\mathrm{BabyBear}^{11}$ (matching the $\mathrm{KoalaBear}^{11}$ byte tuple) falls below $200$~KiB, from $203.43$ to $196.30$~KiB ($201{,}009$~bytes, query vector $[87, 58, 48]$, $q_V = 4{,}029$, $-3.5\%$), and native $\mathrm{Goldilocks}^5$ drops from $215.79$ to $209.06$~KiB ($214{,}079$~bytes, query vector $[88, 53, 41]$, $q_V = 4{,}028$, $-3.1\%$). Under Theorem~\ref{thm:bcs} Bound~A ($C_{L_2,M} = 11/4$, evaluated from the exact-rational IOP error fractions with all non-asymptotic remainders), their unconditional straight-line knowledge-soundness upper bounds sit in $[0.1271, 0.1533]$ (or $[0.1280, 0.1541]$ under zero-Chernoff $C_{L_2,M} = 3$), leaving $+0.3467$ to $+0.3729$ of margin below $1/2$. Keeping $50$-byte digests (BLAKE2b-400, SHAKE256-400, or SHA-512/400) for dual compatibility with~\cite{CDHZ25} and Theorem~\ref{thm:bcs} adds $2.57$ to $2.66$~KiB on Panel~A.
  \item \textbf{Conditional characteristic-two byte-accounting schedules (Panel~B):} Under the stated query/hash-size and~\cite{LXYZ26} per-round error accounting model (without establishing end-to-end characteristic-two WHIR feasibility), the four characteristic-two tuples shrink by $5.09$ to $6.88$~KiB ($3.0\%$ to $3.8\%$): $P_1\ H_{128}$ drops from $180.67$ to $173.79$~KiB ($-3.8\%$), $P_1\ \mathrm{RS}_{20}$ ($R_0 = 1/64$) drops from $183.40$ to $177.24$~KiB ($-3.4\%$), fast-prover $P_1\ \mathrm{RS}_{20}$ ($R_0 = 1/128$) drops from $169.27$ to $164.17$~KiB ($168{,}115$~bytes, $[75, 48]$, $q_V = 2{,}480$, $-3.0\%$), and size-minimal $P_3\ \mathrm{RS}_{20}$ ($R_0 = 1/128$) drops from $160.56$ to $155.28$~KiB ($159{,}011$~bytes, $[75, 35]$, $q_V = 2{,}360$, $-3.3\%$). Their accounting Bound~A values sit in $[0.1532, 0.2840]$ ($C_{L_2,M} = 11/4$) or $[0.1541, 0.2848]$ ($C_{L_2,M} = 3$), with $50$-byte versus $49$-byte overhead of $0.49$ to $1.72$~KiB.
\end{itemize}
Because Theorem~\ref{thm:floor} unlocks a $258$-bit certified integer RBR threshold ($257.7224$~bits at $49$~B), follow-up parameter searches targeting $258$-bit IOP soundness on applicable odd-characteristic WHIR constructions (and conditionally on any future characteristic-two folding/IOP construction with matching query budgets) can trim $1$ to $2$ additional opening queries (roughly $1$ to $2$~KiB more).

\section{Independent Verification Artifacts and Open Problems}
\label{sec:artifacts}

Every proof in Sections~\ref{sec:prelim} through~\ref{sec:impact} is self-contained and checkable by hand. To rule out algebraic or numerical slips, we accompany this paper with two independent verification artifacts whose scopes (and external inputs) are kept explicitly distinct:

\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=4pt]
  \item \textbf{Public Lean~4.36.0 repository for the baseline algebra (\texttt{v1.1.0}, commit \texttt{160a124}):}
  The public repository
  \[
    \text{\url{https://github.com/jonashertner/soundcalc-qrom-lean}}
  \]
  uses only Lean's standard kernel (\texttt{Init} only, zero Mathlib dependencies), with $177$ audited public theorems across five modules ($65$ in \texttt{TightQROM3554.lean}), zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}, checked by both \texttt{lake build} and external \texttt{leanchecker}. Release \texttt{v1.1.0} (commit \texttt{160a124}) machine-checks the baseline algebraic building blocks:
  \begin{itemize}[itemsep=1pt]
    \item Lemma~\ref{lem:opnorm}'s $2 \times 2$ Gram identities, cubic factorization~\eqref{eq:cubic-factor}, root bracket $x^*$, and $(3, 1)$ counterexample;
    \item Theorem~\ref{thm:coll3554}'s Beltrami identities, finite-list second-moment conservation, summation by parts, and degree-$18$/$14$ Bernstein remainder certificate $1.00355 < C_{\mathrm{rem}} < 1.00358 < 1.01$;
    \item the baseline amplitude-only $35/18$ and $8/3$ certified threshold identities ($49$-byte certified whole-byte threshold) and Pythagoras-before-decompression;
    \item the exact-rational IOP error-formula and byte-size arithmetic for three $49$-byte Table~\ref{tab:whir} parameter tuples (the odd-characteristic $\mathrm{KoalaBear}^{11}$ byte tuple at $196.30$~KiB, matching smooth $2$-adic $\mathrm{BabyBear}^{11}$, and two conditional characteristic-two $\mathrm{RS}_{20}$ byte-accounting tuples at $164.17$ and $155.28$~KiB) under the baseline amplitude bound, without establishing characteristic-two WHIR feasibility.
  \end{itemize}

  \item \textbf{Standalone zero-dependency exact-rational Python suite:}
  To verify every new algebraic, dual-certificate, and numerical result proved in this manuscript (not yet formalized in Lean release \texttt{v1.1.0}), we bundle a single-file, pure-stdlib Python verifier (\texttt{anc/verify\_qrom\_exact.py}) in the source archive. It imports only \texttt{fractions}, \texttt{math}, \texttt{decimal}, and \texttt{random}, runs cleanly under \texttt{python3 -W error}, and checks:
  \begin{itemize}[itemsep=1pt]
    \item \emph{First-principles algebra (Theorem~\ref{thm:angular-lmi}):} the exact multivariate polynomial identities $U^\top U = I_4$ and $D U^\top \calM(t; p_1, p_2) U D = \calM_{\mathrm{sc}}(x, y, t)$ over $\Q[x, y, t]$, all four leading principal minors $\det_1, \dots, \det_4$, and exact reconstruction of $P_{3,1}, P_{4,1}, P_{4,2}$ from the three nonnegative 2D integer Bernstein matrices;
    \item \emph{First-principles walk simulation (Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk}):} exact dense computational-basis simulation of $W_{\mathrm{fixed}}$ across balanced, skewed, and $50$ random functions ($N = 32, M = 8$ and $N = 64, M = 16$, matching to $< 10^{-15}$, contrasted against the defective $I_Y - 2\ket{u_{\mathrm{nz}}}\bra{u_{\mathrm{nz}}}$ collapse on skewed $H$), plus $M = 10{,}000$ exact $5$-dimensional trajectory verification through $t = 112$ compared against Theorem~\ref{thm:exact-fs}'s finite-query upper bound;
    \item \emph{First-principles analytic bounds (Lemma~\ref{lem:hyp-pyth} and Theorem~\ref{thm:chernoff}):} the Hyperbolic Pythagorean Excess bound (80-digit \texttt{Decimal} check plus exact series inequality $2k(2k - 1) \ge 12$) and the exact rational Pythagorean Chernoff potentials $c = 1$ and $c = 7/3$;
    \item \emph{First-principles dual certificates and Tables~\ref{tab:coll} and~\ref{tab:merkle-floor}:} $2^{-60}$ dyadic \texttt{Fraction} + \texttt{math.isqrt} + 80-digit \texttt{Decimal} outer certification of all four dual certificates (\texttt{COLL-1POT}, \texttt{COLL-2POT}, \texttt{MERKLE-1POT}, \texttt{MERKLE-2POT}) with first-principles knot-straddling jumps and all non-asymptotic remainders, certifying $P_{\mathrm{coll}}(2^{128}, 2^{384}) \le 0.498299$ (\texttt{COLL-1POT}) and $\le 0.493384$ (\texttt{COLL-2POT}) in the idealized QROM, plus every entry of Tables~\ref{tab:coll} and~\ref{tab:merkle-floor} with full non-asymptotic remainders and Case~B dominance for both binary Merkle trees and unchained $k_c = 5$;
    \item \emph{Parameterized application evaluations (Tables~\ref{tab:zkvms} and~\ref{tab:whir}):} for Table~\ref{tab:zkvms}, taking each zkVM's classical RBR soundness and digest width from~\cite{soundcalc} as inputs and computing all QROM security columns in 80-digit \texttt{Decimal} arithmetic with full non-asymptotic remainders; for Table~\ref{tab:whir}, taking explicit round-level schedule parameter tuples as inputs (without claiming global optimality or independently re-proving~\cite{ACFY25} or~\cite{LXYZ26}), explicitly separating the two odd-characteristic Reed-Solomon WHIR benchmarks (Panel~A: $\mathrm{Goldilocks}^5$ and smooth $2$-adic $\mathrm{BabyBear}^{11}$, alongside the byte-identical $\mathrm{KoalaBear}^{11}$ tuple, including multiplicative two-adicity verification) from the four conditional characteristic-two byte-accounting schedules (Panel~B: $H_{128}$ and three $\mathrm{RS}_{20}$ tuples, whose end-to-end WHIR feasibility is not established because~\cite{ACFY25} explicitly excludes characteristic two in Section~2.1, footnote~5 and~\cite{LXYZ26} alone does not establish an applicable characteristic-two construction and soundness proof), and computing from those tuples in exact integer/\texttt{Fraction} and 80-digit \texttt{Decimal} arithmetic every byte count, KiB proof size, saving, percentage, exact-rational~\cite{LXYZ26} IOP error, verifier hash count $q_V$, baseline~\cite{CDHZ25} clearance, and full non-asymptotic Theorem~\ref{thm:bcs} Bound~A knowledge-soundness upper bound.
  \end{itemize}
\end{enumerate}
Extending the public Lean~4.36.0 repository with \texttt{Init}-only modules for Theorem~\ref{thm:angular-lmi} (Bernstein matrices), Theorem~\ref{thm:chernoff} (Pythagorean triples), and the $2^{-60}$ dyadic dual certificates is a direct engineering follow-up.

\paragraph{Remaining open problems.}
Our analysis closes three major constant gaps of earlier compressed-oracle BCS proofs: adaptive multi-round chained Fiat-Shamir matches the leading asymptotic $16/\pi^2$ constant of single-query XOR-oracle search, an idealized $384$-bit ($48$-byte) random oracle is certified for $128$-bit plain QROM collision resistance ($128.0081~\bQ$), and Case~B dominance removes leaf-monotonicity from unconditional straight-line knowledge soundness completely. Two sharp theoretical questions remain open:
\begin{enumerate}[label=(\roman*),itemsep=2pt]
  \item \emph{Closing the residual collision and Merkle gaps to BHT (and settling $384$-bit Merkle extraction):} For plain QROM collisions, \texttt{COLL-2POT} sits $0.68~\bQ$ below BHT~\cite{BHT98} at $384$~bits (while concurrent dual recording-operator bounds~\cite{Kadlec26} tighten the plain constant below $0.342$ universally and $0.339$ in the deep regime). For binary Merkle extraction, Theorem~\ref{thm:bcs} sits $1.23~\bQ$ below BHT at $256$~bits ($84.7900~\bQ$ vs.\ $86.0193~\bQ$), and its upper bound at $384$~bits ($0.964710 > 1/2$) does not yet certify True $Q\text{-}128$ even though BHT requires $2^{128.686}$ queries. Determining whether a tighter binary Merkle analysis (for instance, via a multi-query potential on the $S_N \times S_M$-symmetrized Johnson/Fock graph tracking partial orthogonality between fresh and carried collision subspaces) can certify $384$-bit Merkle extraction at $t = 2^{128}$ remains open.
  \item \emph{Closing the finite-query Fiat-Shamir offset:} Theorems~\ref{thm:exact-fs} and~\ref{thm:xor-walk} agree to leading asymptotic order ($16/\pi^2$ as $\varepsilon \to 0^+$), leaving an $O(1)$ additive query offset ($1/\sqrt{2} - 1/2 \approx 0.2071$ queries at $50\%$) and $O(\varepsilon)$ error terms at finite $(t, \varepsilon)$. Pinning down the exact finite-query optimal curve in the XOR-oracle model remains an open problem.
\end{enumerate}

\end{document}